\documentclass[11pt,reqno,a4paper]{amsart}

\usepackage[a4paper,margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{array}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linktoc=page,
  linkcolor={blue!32!black},
  citecolor={teal!52!black},
  urlcolor={blue!55!black}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks
\theoremstyle{plain}
\newtheorem*{introCrystal}{Theorem A}
\newtheorem*{introClassical}{Theorem B}
\newtheorem*{introSplitting}{Theorem C}
\newtheorem*{introLocalization}{Theorem D}

\newcommand{\wt}{\operatorname{wt}}
\newcommand{\hwt}{\operatorname{hwt}}
\newcommand{\Th}{\mathcal B_\theta^+}
\newcommand{\nullcr}{\mathbf 0}

\newcommand{\nplus}{\mathfrak n^+}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{\mathcal U}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\g}{\mathfrak g}
\newcommand{\hc}{\mathfrak h}
\newcommand{\res}{\operatorname{res}}
\newcommand{\nil}{\mathfrak n}
\newcommand{\LL}{\mathfrak l}
\newcommand{\am}{\mathfrak a}
\newcommand{\tc}{\mathfrak t}
\newcommand{\Tr}{\mathsf T}
\newcommand{\Waf}{W_{\mathrm{aff}}}
\newcommand{\co}{\operatorname{co}}
\newcommand{\affref}{\mathsf r}

\hypersetup{pdftitle={Cluster Realization of Tensor Products of Crystals},pdfauthor={JiaRui Fei},bookmarksdepth=2}
\definecolor{quiverLeft}{RGB}{178,46,51}
\definecolor{quiverSeam}{RGB}{122,55,156}
\definecolor{quiverRight}{RGB}{36,88,160}
\definecolor{quiverBoundary}{RGB}{0,111,66}
\tikzset{
  crystal quiver/.style={font=\small, line width=.5pt},
  q vertex/.style={circle, draw, fill=white, minimum size=5.7mm, inner sep=1.2pt},
  q frozen/.style={rectangle, draw, fill=white, minimum size=5.7mm, inner sep=1.2pt},
  q left/.style={q vertex, fill=red!28},
  q seam/.style={q vertex, fill=quiverSeam!32, double, double distance=.75pt},
  q right/.style={q vertex, fill=blue!22},
  q left frozen/.style={q frozen, fill=quiverLeft!31},
  q right frozen/.style={q frozen, fill=quiverRight!33},
  q arrows/.style={-{Stealth[length=1.7mm,width=1.15mm]}, shorten <=.55pt, shorten >=.65pt},
  q left edge/.style={q arrows, draw=quiverLeft},
  q joint edge/.style={q arrows, draw=quiverSeam},
  q right edge/.style={q arrows, draw=quiverRight},
  q boundary edge/.style={q arrows, draw=quiverBoundary}
}

\begin{document}

\title[Cluster realization of crystal tensor products]{Cluster Realization of Tensor Products of Crystals}
\author{JiaRui Fei}
\address{School of Mathematical Sciences, Shanghai Jiao Tong University, China}
\email{jiarui@sjtu.edu.cn}
\thanks{The author was supported in part by the National Natural Science Foundation of China (No. 12571038).}
\date{}

\begin{abstract}
We realize the crystal tensor product rule by gluing two skew-symmetrizable ice seeds along selected frozen vertices. We assume that both seeds admit reddening sequences, that each frozen vertex can be made a source, and that the selected colors have exact sink--source pairs with matching Cartan and symmetrizing data. The glued seed admits a reddening sequence. An integral shear identifies its regular theta crystal with the tensor product in the selected colors. Both constructions are associative. We characterize the pure tensors in the glued upper cluster algebra by frozen orders on the left and lower string lengths on the right.

In finite Cartan type a unipotent substitution identifies the glued upper cluster algebra with the tensor product of the factor algebras. On the regular middle algebras it gives a normalized perfect basis for the diagonal action, triangular with respect to the partial sums of the factor weights. In affine type a common sequence of maximal raises takes the surviving frozen variables to monomials in one cluster. A mixed Casimir identity lets us split each of these monomials in the same cluster, with one factor for each tensor position. In the tensor product localized at the selected left variables, the nilpotence conditions for the intrinsic raises characterize the glued upper algebra precisely when one newly mutable variable per affine component is prime in that algebra.

We also prove that freezing and inverting any subset of a cluster gives the corresponding localization of the upper cluster algebra for every skew-symmetrizable ice seed of geometric type in characteristic zero.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section*{Introduction}

A perfect basis records the leading action of each raising operator by an arrow of a crystal. Given two such bases, the tensor product rule determines the arrows on pairs of crystal elements. Which vectors in the tensor product realize these arrows for the diagonal action?

For regular theta bases we realize the arrows by boundary operators on a single seed. In finite Cartan type this seed also supplies a basis of the tensor product of the two algebras.

\Needspace{10\baselineskip}
Consider the first-column functions $(a,b,c)\) and $(A,B,C)\) on two copies of $\mathrm{SL}_3/U\), where $U\) is upper unitriangular. The diagonal raising derivations act by $D_1b=a\), $D_2c=b\), $D_1B=A\) and $D_2C=B\), and each kills the other four functions. In particular,
\[ D_1(b\otimes A)=a\otimes A=D_1(a\otimes B). \]
Both tensors have upper string length one. In a normalized perfect basis distinct vectors of length one have distinct images (Section~\ref{sec:boundary}). The pure tensors therefore fail the perfect-basis condition. The difference $b\otimes A-a\otimes B$
is killed by both derivations. Its two terms have the same total weight, and $b\otimes A\) has the higher weight in the right factor.

We obtain this difference from a single exchange. In general we glue the seeds underlying the perfect bases of~\cite[\S7]{FeiTheta}. Each regular theta function of the glued seed determines a pair of crystal elements, one in each factor. In finite type the tensor product of their theta functions gives the leading term with respect to the weight on the right. In affine type the crystal isomorphism persists even when the two Lie actions satisfy different identities.

\subsection*{The tensor product seed}

We work in characteristic zero. Let $\Sigma_1,\Sigma_2\) be skew-symmetrizable ice seeds admitting reddening sequences. A frozen vertex is a \emph{sink} or a \emph{source} in a chart if all arrows between it and mutable vertices point toward it or away from it, respectively. We assume that each frozen vertex has a reachable source chart. A sink and a source in possibly different charts of the same seed form an \emph{exact pair} if their boundary derivations and their commutator form an $\mathfrak{sl}_2\)-triple~\cite[\S4.1 and Theorem~6.5]{FeiTheta}. The source is the \emph{exact source partner} of the sink. The two vertices may coincide.

Choose a common set $J\) of frozen vertices, called \emph{colors}, with exact partners in both factors. We require matching symmetrizing integers and a common boundary Cartan matrix $C_J\) on $J\). The partners may lie outside $J\). For each $i\in J\) we make the left vertex mutable and keep the right vertex frozen. The new exchange row couples the left raising derivation to the right lowering derivation in color $i\) (Section~\ref{sec:seed-attachment}). We call the resulting seed $\Sigma_{12}^J\) the \emph{$\tau\)-amalgamation}. The name refers to the $\tau\)-exact pairs of boundary representations in~\cite[\S4]{FeiI}, whose counterparts for seeds are the exact pairs above~\cite[\S4]{FeiTheta}.

Mutations at the original mutable vertices give the \emph{paired charts}, one for each pair of factor charts. In the right chart let $H_i\) be the linear form taking the exponent vector of each variable to its lower $i\)-string length. For an integral tropical point of the glued seed, write $t_i\) for its coordinate at the newly mutable vertex of color $i\) and $y\) for the vector of right coordinates. Our \emph{tropical tensor factorization map} $\Phi_J\) leaves $y\) and the unselected left coordinates unchanged and recovers the selected left coordinates by
$x_i=t_i+H_i(y)$ for $i\in J$.
The shear commutes with changes of paired chart (Lemma~\ref{lem:transport}).

The \emph{upper cluster algebra} $\U(\Sigma)\) is the intersection of the chart rings, Laurent in the mutable variables and polynomial in the frozen ones. A \emph{regular theta function} has a finite principal lift and belongs to $\U(\Sigma)\) after specialization. Write $\Th(\Sigma)\) for the set of integral tropical points indexing regular theta functions and $\operatorname{Mid}(\Sigma)\) for the \emph{regular middle algebra} spanned by these functions. In a source chart the corresponding frozen coordinate gives the order at the frozen divisor. Requiring it to be nonnegative gives the \emph{source inequality}~\cite[Lemma~3.6]{FeiTheta}.

\begin{introCrystal}[Theorems~\ref{thm:recognition} and~\ref{thm:gluing-all}]
The mutable matrix of $\Sigma_{12}^J\) admits a reddening sequence. The integral points satisfying the frozen source inequalities index precisely its regular theta functions. The shear induces a strict isomorphism of crystals in the colors $J\),
\[ \Phi_J:\Th(\Sigma_{12}^J)\xrightarrow{\sim}\Th(\Sigma_1)\otimes\Th(\Sigma_2). \]
\end{introCrystal}

Two choices of paired chart explain the theorem. In a pair of $i\)-sink charts the new mutable coordinate is
\[ t_i=\rho_i(x)-\lambda_i(y), \]
the upper string length on the left minus the lower string length on the right. Raising acts on the left when $t_i>0\) and on the right when $t_i\leq 0\). In the flag example, $b\) has upper length one and $A\) has lower length one in color $1\). At equality the rule tests $A\), which cannot be raised. Thus the pair of crystal elements corresponding to $b\) and $A\) is highest in this color even though $D_1(b\otimes A)\ne0\).

In a left $i\)-source chart and a source chart for the right partner of $i\), mutation at the new vertex replaces the right partner coordinate by the minimum of the two source coordinates. Thus one glued inequality imposes both factor inequalities. Both calculations precede the proof of reddening.

The \emph{degree} $g(H)\) of a cluster monomial $H\) is the tropical point given by its exponents in a chart containing it. To prove reddening we seek $H\) with $\Phi_J(g(H))=(0,y)\), where zero is the crystal unit on the left. In a suitable chart the mutable coordinates of $g(H)\) are nonpositive. Reversing the factors relates the submatrix on the zero coordinates to a gluing along fewer colors (Proposition~\ref{prop:aff-red}). Reddening in turn gives a stronger lifting property. For any cluster on the right, a single glued cluster represents all its monomials with the unit on the left (Corollary~\ref{cor:lift-cluster}).

\subsection*{The algebraic comparison and the coupled theta basis}

Use the shear to identify the function field of the glued seed with that of the product. Which pure tensors belong to the glued algebra in these coordinates? For each selected color, the left frozen order must be at least the right lower string length. These inequalities suffice in every type. When both factors are regular theta functions, their product is then a single glued theta function (Theorem~\ref{thm:pure-tensors} and Proposition~\ref{prop:pure-theta}).

Let $D_i^{(a)}\) denote the raising derivation of factor $a\), and let $h_i^{(2)}\) act on a weight vector of the second factor by its $i\)th coroot coordinate. If $x_i\) is the selected left frozen variable in color $i\), the intrinsic raising derivation at the right vertex of the glued seed becomes
\[ Z_i=D_i^{(1)}+D_i^{(2)}-\frac{D_i^{(1)}x_i}{x_i}h_i^{(2)}. \]
For finite $C_J\) a unique element of the negative unipotent subgroup over the left fraction field conjugates the diagonal raises to the $Z_i\). We prove regularity at the apparent poles $x_i=0\) by freezing the new vertices and testing lowest weight vectors.

The \emph{right $J\)-weight} is the weight on the second factor, restricted
to the simple coroots in $J\). A weight is strictly lower if it is obtained
by subtracting a nonempty sum of simple roots of $J\), with repetitions allowed. Superscripts
$1,2,J\) on theta functions denote the two factors and the amalgamation.

\begin{introClassical}[Theorems~\ref{thm:partial-affine-tensor} and~\ref{thm:filtered-rsk}, Proposition~\ref{prop:coupled-perfect}]
Suppose $C_J\) has finite type. There is an algebra isomorphism
\[ P_J:\U(\Sigma_1)\otimes\U(\Sigma_2)\xrightarrow{\sim}\U(\Sigma_{12}^J) \]
intertwining the diagonal raising derivations with the intrinsic derivations in $J\). It restricts to an isomorphism from $\operatorname{Mid}(\Sigma_1)\otimes\operatorname{Mid}(\Sigma_2)\) onto $\operatorname{Mid}(\Sigma_{12}^J)\). The inverse images of the regular theta functions form a normalized perfect basis of this tensor product for the diagonal action in $J\). If $\Phi_J(g)=(x,y)\), then
\[ P_J^{-1}\vartheta_g^J =\vartheta_x^1\otimes\vartheta_y^2 +\text{terms of strictly lower right $J\)-weight}. \]
\end{introClassical}

We call $P_J\) the \emph{algebraic tensor factorization map} and the inverse images of the regular glued theta functions the \emph{coupled theta basis}. In the flag example the exchange variable $r'\) satisfies $P_J^{-1}(r')=b\otimes A-a\otimes B\) (Section~\ref{sec:flags}). Although this expansion has a minus sign, multiplication in the coupled basis has the nonnegative structure constants of the glued theta basis.

The associated graded algebra for the right-weight filtration is the tensor product of the factor algebras. We recover the kernels in the tensor multiplicity theorem of Parthasarathy, Ranga Rao and Varadarajan~\cite[Theorem~2.1]{PRV} and give a basis of diagonal highest vectors indexed by tropical points satisfying piecewise-linear conditions (Corollaries~\ref{cor:coupled-highest} and~\ref{tensor:highest-weight-fiber}). Section~\ref{sec:examples} computes a two-dimensional multiplicity space for $\mathrm{SL}_3\) and compares five- and six-color gluings of $\operatorname{Gr}(2,6)\) and $\operatorname{Gr}(3,6)\).

\subsection*{Iteration and affine gluing}

A partial gluing can destroy an exact pair at an unselected vertex. Every frozen vertex still has a reachable source chart, and each selected vertex has an exact partner. Thus we may iterate Theorem~A along the same colors in any order of association. The reference matrix is a sum of contributions from adjacent factors, and the inverse shear only couples consecutive positions (Theorem~\ref{assoc:seed-strict}). A direct cluster isomorphism of an interval that fixes the selected colors extends to the whole list and acts as the identity on the other tensor positions.

For $C_J\) of finite type, a cocycle identity for the unipotent substitutions makes the coupled theta basis independent of parenthesization (Theorem~\ref{whole:algebraic-associators}). The basis is triangular simultaneously for the partial sums of weights at all cuts. We compute the Henriques--Kamnitzer commutor and interval reversals~\cite{HeK} in seed coordinates. For nonempty $J\), no fixed mutation sequence with relabeling realizes a reversal of two or more factors on the entire regular theta crystal. An algebra map cannot realize it on all regular theta functions either, even up to scalars (Proposition~\ref{prop:reversal-obstruction}).

A \emph{maximal raise} applies the raising operator in one color as many times as possible. Suppose the iterated shear sends the degree of a cluster monomial $H\) to $(b_1,\ldots,b_m)\). We say that $H\) \emph{splits} if $H=H_1\cdots H_m\) in one cluster and the shear sends the degree of $H_a\) to the tuple with $b_a\) in position $a\) and the unit elsewhere. We call the $H_a\) the \emph{pure factors} of this splitting.

\begin{introSplitting}[Theorem~\ref{thm:gluing-all}]
For any ordered list of factors as in Theorem~A, a single finite word of maximal raises splits every monomial in the surviving frozen variables belonging to affine components of $C_J\). All pure factors of the raised variables belong to one cluster.
\end{introSplitting}

In finite type we start with a lowest element on the right and raise it while keeping the left entry equal to the unit. In a level-zero affine component, every lowest element is isolated. To prove Theorem~C we pass to the underlying finite root system. Over the field of constants of the loop action, each frozen variable generates a finite-dimensional module. We organize its iterated derivatives as coordinates in the product of the weight spaces of an integrable highest-weight module.

The Poisson brackets of the coordinates cancel in pairs, giving a mixed Casimir identity (Proposition~\ref{prop:mixed-casimir}). In finite type the identity yields the unipotent substitution. In affine type it selects one Weyl group element for all frozen variables of a component. For each variable, its leading extremal coefficient divides every coefficient at the largest finite weight, and the quotients are regular loop invariants. This gives the pure factors needed to reduce reddening to the finite components. The argument works in twisted and untwisted types without any finiteness assumption on degree fibers.

Omitting one color in each affine component leaves a finite-type matrix. The substitution then transports the entire diagonal action, including the omitted generators (Proposition~\ref{prop:partial-affine-generator}). In each omitted color some coupled basis element has diagonal string length one greater than the upper length of the corresponding crystal element (Proposition~\ref{prop:coupled-perfect}). For a full affine gluing even a linear intertwiner can fail to exist (Example~\ref{ex:gr24-classical-obstruction}).

\subsection*{Freezing and localization}

The regularity argument for Theorem~B uses the following result for arbitrary skew-symmetrizable ice seeds of geometric type in characteristic zero. In a chart $p\), freeze a subset $A\) of the mutable vertices. Write $\Sigma_A^{\rm pol}\) and $\Sigma_A\) for the seeds with the new frozen variables polynomial and invertible, respectively, and $s_A=\prod_{a\in A}x_a\).

\begin{introLocalization}[Theorem~\ref{th:freeze}]
The algebra $\U(\Sigma_A^{\rm pol})\) consists precisely of the elements of $\U(\Sigma)\) with nonnegative orders at $x_a=0\) in $p\) for every $a\in A\). In particular,
\[ \U(\Sigma_A)=\U(\Sigma)[s_A^{-1}]. \]
\end{introLocalization}

Freezing removes charts from the intersection defining the upper algebra. A pole on an omitted cluster torus would yield a nonzero grading bounded above by the orders at that pole. The enough $g\)-pairs theorem of Cao and Li~\cite{CaoLiPairs} then forces a coordinate on that torus to have positive order. The proof requires neither reddening nor a rank hypothesis.

For a gluing, write $A_J=\U(\Sigma_{12}^J)\) and $s=\prod_{j\in J}x_j\). The shear identifies $A_J[s^{-1}]\) with $\U(\Sigma_1)[s^{-1}]\otimes\U(\Sigma_2)\). Let $\mathcal N_J\) consist of the elements there killed by some power of each $Z_i\), $i\in J\). We prove
\[ A_J=\mathcal N_J \quad\Longleftrightarrow\quad \text{one chosen $x_i\) per affine component is prime in $A_J\)}. \]
Thus equality always holds in finite type. In general we recover $A_J\) from $\mathcal N_J\) by finitely many indispensable divisorial inequalities. In the chart of Theorem~C they can be read from exchange binomials and the Laurent expansions of two variables per affine component (Theorem~\ref{thm:missing-divisors} and Corollary~\ref{cor:boundary-primality}).

\subsection*{Relation to earlier work}

Berenstein and Kazhdan developed tensor products of geometric and unipotent crystals~\cite{BK}. We use their convention for deciding which factor to raise at equality. Berenstein and Zelevinsky described tensor multiplicities by positive parametrizations~\cite{BZTensor}. Here the parameters are tropical coordinates in a glued seed, and the corresponding theta functions give explicit highest vectors. Baumann, Gaussent and Littelmann obtained a related triangularity in partial sums of weights for Mirkovi\'c--Vilonen bases~\cite[\S5]{BGL}. Our argument uses the theta functions of Gross, Hacking, Keel and Kontsevich~\cite{GHKK} and the boundary crystals of~\cite{FeiTheta}. Qin's freezing operation~\cite{QinFreezing} separates the two scattering diagrams at each cut and gives the leading tensor. For the quantum counterpart in finite type and the comparison of upper global bases, see Fei and Liu~\cite[Theorem~4.1]{FeiLiu}.

\section{Frozen divisors and boundary strings}\label{sec:boundary}

\subsection*{Seeds and tropical coordinates}
We work over a field $\Bbbk\) of characteristic zero. An \emph{ice seed} has a finite vertex set $V=U\sqcup F\), algebraically independent variables $x_j\) for $j\in V\), and an integral exchange matrix. The vertices of $U\) are mutable and those of $F\) are frozen. We use a square completion $B=(b_{ij})_{i,j\in V}\) with positive \emph{symmetrizing integers} $d_i\) satisfying $b_{ij}d_j=-b_{ji}d_i\). Entries between frozen vertices do not affect the exchanges. In our \emph{row convention}, row $k\) determines the exchange at $k\in U\). Writing $[a]_+=\max(a,0)\), mutation replaces $x_k\) by $x'_k\) according to
\[ x_kx'_k=\prod_{j\in V}x_j^{[b_{kj}]_+}+\prod_{j\in V}x_j^{[-b_{kj}]_+}. \]
Matrix mutation reverses the signs in row and column $k\) and adds $[b_{ik}]_+[b_{kj}]_+-[-b_{ik}]_+[-b_{kj}]_+\) to $b_{ij}\) for $i,j\ne k\)~\cite{FZ}. A \emph{chart} is the coordinate system of a seed reached by mutation. An arrow $i\to j\) denotes $b_{ij}>0\). Mutation sequences are read from left to right. A \emph{cluster monomial} is a monomial in the variables of one chart with nonnegative exponents, except when we explicitly allow negative powers of inverted frozen variables.

The \emph{chart ring} is polynomial in the designated frozen variables and Laurent in all other variables. The \emph{upper cluster algebra} $\mathcal U(\Sigma)\) of a seed $\Sigma\) is the intersection of its chart rings in their common function field. Unless we specify otherwise, we take the chart ring to be polynomial in every frozen variable.

For \emph{principal coefficients} we use the column convention. We write the extended matrix as $-B_{U,V}^{\mathsf T}\), with mutable part $-B_{U,U}^{\mathsf T}\), and append an identity matrix below it with rows indexed by the auxiliary variables $t_u\), $u\in U\). At any chart the submatrix in these rows is the \emph{$c\)-matrix}, and its columns are the \emph{$c\)-vectors}. A \emph{reddening sequence} is a mutation sequence whose terminal $c\)-matrix is a negative permutation matrix.

An \emph{integral tropical point} is a collection of vectors in $\Z^V\), one in each chart, related by tropical mutation. In a fixed chart we identify the point with its coordinate vector $g\). Write $e_j\) for the standard basis vector at $j\). Under mutation at $k\) the coordinates change by
\begin{equation}\label{eq:tropical} g'_k=-g_k,\qquad g'_j=g_j+[b_{kj}]_+g_k-b_{kj}[g_k]_+\quad(j\ne k). \end{equation}
The \emph{degree} $g(Z)\) of a cluster monomial $Z\) is the tropical point whose coordinates in a chart containing $Z\) are its exponents. In any chart $a\) we write $g_a(Z)\) for its coordinate vector, the extended $g\)-vector of $Z\), and call its restriction to $U\) the \emph{mutable degree}. We compute the \emph{codegree} $\co_a(Z)\) with the opposite exchange matrix $-B\). Changing $B\) to $-B\) interchanges the two terms of each exchange and preserves the cluster variables. Negation interchanges their tropical mutation rules, and translation by a vector supported on $F\) commutes with both rules.

\subsection*{Theta functions and frozen orders}
We use the theta functions of Gross, Hacking, Keel and Kontsevich~\cite{GHKK}. In a fixed chart we extend $g\) by zero at the auxiliary variables $t_u\). The theta function for this extended point is the \emph{principal lift} $\widehat\vartheta_g\). Writing $x^v=\prod_{j\in V}x_j^{v_j}\) and similarly for $t^n\), we have~\cite[\S1]{FeiTheta}
\[ \widehat\vartheta_g=\sum_{n\in\mathbb N^U} c_n t^n x^{\,g-\sum_{u\in U}n_uB_{u,V}},\qquad c_0=1,\quad c_n\in\mathbb Z_{\ge0}. \]
Here $\mathbb N\) includes zero and $B_{u,V}\) denotes the entire row at $u\). We call the lift \emph{finite} if this series is a Laurent polynomial. A reddening sequence for the mutable matrix ensures finiteness for every integral tropical point~\cite[\S1]{FeiTheta}. For a finite lift, setting the $t_u\) equal to one gives the theta function $\vartheta_g\). In particular, $\vartheta_{g(Z)}=Z\) for every cluster monomial $Z\), and $\vartheta_{g+e_f}=x_f\vartheta_g\) for $f\in F\).

We call $g\) and $\vartheta_g\) \emph{regular} if the lift is finite and $\vartheta_g\in\U(\Sigma)\). Write $\Th(\Sigma)\) for the set of regular integral tropical points. The corresponding theta functions form a basis of the \emph{regular middle algebra} $\operatorname{Mid}(\Sigma)\), the intersection of $\U(\Sigma)\) with the span of all finite theta functions. This follows from valuative independence after specialization~\cite[Lemma~1.1 and Remark~1.2]{FeiTheta}.

The \emph{frozen order} at $f\in F\) is the valuation along $x_f=0\). Each exchange polynomial has a nonzero reduction modulo $x_f\), since at least one of its terms is independent of $x_f\). Thus mutation and its inverse identify the local rings at the generic points of this divisor. In particular, the frozen order is independent of the chart~\cite[Lemma~1.1]{FeiTheta}. A function Laurent in every chart belongs to $\U(\Sigma)\) precisely when its orders at all polynomial frozen variables are nonnegative.

A frozen vertex $f\) is a \emph{source} in a chart if $b_{fu}\ge0\) for all $u\in U\), and a \emph{sink} if $b_{fu}\le0\) for all $u\in U\). In an $f\)-source chart, $b_{uf}\le0\), so every term of the principal lift has $x_f\)-exponent at least $g_f\). The term with $n=0\) attains this bound and survives specialization by positivity. Thus the frozen order $\nu_f(g)\) of a finite theta function is $g_f\) in this chart. In an $f\)-sink chart the same argument gives $g_f\) as the \emph{greatest} $x_f\)-exponent. These two extremal exponents govern regularity and raising, respectively.

\subsection*{Exact pairs and the tensor convention}
We use frozen vertices as crystal colors. In an $i\)-sink chart and an $f\)-source chart, respectively, the \emph{boundary monomials} and \emph{boundary derivations} are
\[ M_i=\prod_{u\in U}x_u^{-b_{iu}},\qquad D_i=M_i\frac{\partial}{\partial x_i},\qquad M_f^\star=\prod_{u\in U}x_u^{b_{fu}},\qquad D_f^\star=M_f^\star\frac{\partial}{\partial x_f}. \]
Each monomial and derivation is independent of the choice of its chart. The derivations preserve the upper cluster algebra and are locally nilpotent there when the corresponding frozen variable is polynomial~\cite[Lemma~2.1, Corollary~2.3 and Theorem~2.4]{FeiTheta}.

Suppose both charts are reachable and write $m_i\) for the exponent vector of $M_i\) in the sink chart, extended by zero on $F\). The ordered pair $(i,f)\) is \emph{exact} if $g(M_f^\star)=e_i+e_f-m_i\) in that chart~\cite[\S4.1]{FeiTheta}. Equivalently, in every chart $a\),
\[ g_a(M_f^\star)+\co_a(M_i)=e_i+e_f. \]
Indeed, $\co(M_i)=m_i\) in the sink chart, and the two tropical rules preserve this identity because its right side is supported on frozen vertices. Exactness is also equivalent to $D_i,D_f^\star,[D_i,D_f^\star]\) forming an $\mathfrak{sl}_2\)-triple~\cite[Theorem~6.5]{FeiTheta}. We call $f\) the \emph{exact source partner} of $i\). A color can be its own partner.

For frozen vertices with reachable sink charts, the \emph{boundary Cartan matrix} $C=(c_{ij})\) has $c_{ii}=2\) and $c_{ij}=-\deg_{x_i}M_j\) for $i\ne j\), the negative of the greatest $x_i\)-exponent in an $i\)-sink chart. Thus $g(M_j)_i=-c_{ij}\) there for $i\ne j\). We have $d_i c_{ij}=d_j c_{ji}\)~\cite[\S2.3]{FeiTheta}. On a set of colors with exact partners, the partner map $\sigma\) is well defined and injective, $d_{\sigma(i)}=d_i\), and the source Cartan matrix, computed in the opposite pattern and reindexed by $\sigma\), equals $C\)~\cite[Proposition~4.2 and Theorem~6.8]{FeiTheta}.

In an $i\)-sink chart the \emph{raising operator} $r_i\) sends $g\) to $g+m_i-e_i\) if $g_i>0\), and to $\nullcr\) otherwise. Here $\nullcr\) denotes an undefined operation. If the seed admits a reddening sequence, these shifts preserve regularity whenever defined. For colors with exact partners, they and their partial inverses $l_i\), the \emph{lowering operators}, give the crystal on $\Th(\Sigma)\)~\cite[Theorem~7.2 and Corollary~7.7]{FeiTheta}.

The \emph{upper and lower string lengths} $\rho_i(g)\) and $\lambda_i(g)\) count the available raising and lowering steps. In an $i\)-sink chart, $\rho_i(g)=g_i\) is the greatest exponent of $x_i\) in $\vartheta_g\). In a $\sigma(i)\)-source chart, $\lambda_i(g)\) is the greatest exponent of $x_{\sigma(i)}\) in $\vartheta_g\). For a cluster monomial $Z\) we abbreviate $\rho_i(g(Z))\) and $\lambda_i(g(Z))\) to $\rho_i(Z)\) and $\lambda_i(Z)\). For a frozen variable $x_j\) the lengths are $\delta_{ij}\) and $\delta_{\sigma(i),j}\), where $\delta\) is the Kronecker delta. The \emph{coroot weight} $\wt_i=\lambda_i-\rho_i\) is linear in each chart and vanishes on every mutable exchange row~\cite[Theorem~6.8 and Corollary~7.7]{FeiTheta}. We specify weights by simple coroot coordinates, taking classical weights modulo the null root in affine type.

We write $1\) for the crystal element corresponding to the constant function $\vartheta_0=1\). This \emph{unit} is the zero tropical point. All its string lengths vanish. We use the tensor convention of Berenstein and Kazhdan~\cite[Definition~5.6 and Remark~5.7]{BK}. Thus our $x\otimes y\) corresponds to $y\otimes x\) in Kashiwara's convention. For crystal elements $x,y\), set $t=\rho_i(x)-\lambda_i(y)\). The upper length of $x\otimes y\) is $\rho_i(y)+[t]_+\), its lower length is $\lambda_i(x)+[-t]_+\), and its weight is the sum of the factor weights. Raising acts on $x\) for $t>0\) and on $y\) for $t\le0\). Lowering acts on $x\) for $t\ge0\) and on $y\) for $t<0\).

A \emph{strict crystal isomorphism} is a bijection preserving these operations, including their undefined values, as well as weights and string lengths.

For a locally nilpotent operator $D\), the \emph{string length} of a nonzero vector $b\) is the largest $n\) with $D^nb\ne0\). A weight basis is \emph{normalized perfect} for $D\) if there is an injective assignment $b\mapsto b'\) on the basis vectors of positive length such that, for $b\) of length $n\), the vector $b'\) has length $n-1\) and $Db-nb'\) is a linear combination of basis vectors of length at most $n-2\)~\cite[\S7]{FeiTheta}. For $n=1\) the error term vanishes, so distinct vectors of length one have distinct images under $D\).

\section{Gluing along a common set of colors}\label{sec:construction}

Let $\Sigma_1,\Sigma_2\) be ice seeds on $V_a=U_a\sqcup F_a\), with mutable sets $U_a\) and polynomial frozen variables at $F_a\). We assume that each factor admits a reddening sequence and that each of its frozen vertices has a reachable source chart. Let $I_a\subseteq F_a\) consist of the colors with a reachable sink chart and an exact source partner. Write $\sigma_a:I_a\to F_a\) for the partner map and $C^a\) for the Cartan matrix on $I_a\).

Choose a set $J\) with injections into $I_1\) and $I_2\), and identify each color with its images. We require that the two principal Cartan submatrices on $J\) agree and that corresponding vertices have the same symmetrizing integer. Write $C_J=(c_{ij})_{i,j\in J}\) for the common matrix. We allow partners outside $J\) and choose the charts separately for each color.

We sometimes specify a larger common subsystem $I\supseteq J\) with the same matching conditions and exact partners in both factors. We call the gluing \emph{full} when $J=F_1=F_2\). Every component of $C^a\) has finite or affine type~\cite[Theorem~6.8 and Corollary~6.11]{FeiTheta}. The same holds on $J\). In fact, every proper principal submatrix of a connected affine Cartan matrix has finite type, since its symmetrization is the restriction of a positive semidefinite form whose radical is spanned by a strictly positive vector. Thus a partial gluing that omits one \emph{marked color} from each affine component of $I\) and selects all remaining colors has finite-type matrix $C_J\).

We first construct the seed and prove the tensor rule independently of reddening for the gluing. Section~\ref{sec:joined-reddening} reduces reddening to the existence of a particular cluster monomial and completes the finite-type case. The affine case is proved in Section~\ref{sec:finiteness}. Section~\ref{sec:localization} can be read independently of the gluing construction.

\subsection{The exchange matrix and its change of coordinates}\label{sec:seed-attachment}

Label the selected left vertices $s_j\) for $j\in J\), the other left frozen vertices $p_r\) for $r\in F_1\setminus J\), and the right frozen vertices $f_i\) for $i\in F_2\). The \emph{$\tau\)-amalgamation} $\Sigma_{12}^J\) makes $S_J=\{s_j:j\in J\}\) mutable and keeps the right frozen vertices. Its mutable and frozen sets are
\[ U_1\sqcup S_J\sqcup U_2,\qquad \{p_r:r\in F_1\setminus J\}\sqcup\{f_i:i\in F_2\}, \]
respectively. We call a chart \emph{paired} if it is obtained from the reference chart by mutations in $U_1\sqcup U_2\) alone.

We use superscripts $1,2\) to distinguish the factor boundary monomials and their exponents. For $i\in I_2\), set $N_i=M_{\sigma_2(i)}^{2,\star}\), the right source monomial paired with $M_i^2\).

Fix a right chart. For $i\in I_2\), define an integral linear form $H_i\) by $H_i(e_a)=\lambda_i(x_a)\) on its variables. Thus $H_i(e_a)\) is the greatest exponent of $x_{\sigma_2(i)}\) in the expansion of $x_a\) in a $\sigma_2(i)\)-source chart. Since greatest exponents add under multiplication, $H_i(g(Z))=\lambda_i(Z)\) for every monomial $Z\) in the given chart. We abbreviate $H_i(e_a)\) to $H_i(a)\) and write $\langle y,H_i\rangle=H_i(y)\).

In particular $H_i(e_{f_j})=\delta_{\sigma_2(i),j}\). In a $\sigma_2(i)\)-source chart, $H_i\) is the coordinate functional at $f_{\sigma_2(i)}\). In an $i\)-sink chart the upper length is the coordinate at $f_i\), so $H_i=e_{f_i}^*+\wt_i^2\) on the basis vectors and hence on the whole lattice. Here $e_{f_i}^*\) extracts the $f_i\)-coordinate and $\wt_i^2\) is the right coroot weight. Consequently in an $i\)-sink chart we have $H_i(y)=\lambda_i(y)\) for every $y\in\Th(\Sigma_2)\), even when $\vartheta_y\) is not a monomial in that chart.

Write $B^a\) for the factor matrices and $B\) for the glued matrix. For a vertex $v\) and a set $W\) of vertices, write $B_{v,W}\) for the entries of row $v\) in the columns indexed by $W\). In the rows indexed by $U_1\), the entries at left vertices are those of $B^1\). In the rows indexed by $U_2\), the entries at right vertices are those of $B^2\). Set the entries between $U_1\) and $V_2\), and between $U_2\) and the $p_r\), to zero. For $i,j\in J\) and $r\in F_1\setminus J\), the remaining entries with a mutable index are determined by
\begin{equation}\label{eq:attachment}
 \begin{aligned}
 B_{s_i,U_1}&=B^1_{i,U_1},&
 B_{s_i,V_2}&=e_{f_{\sigma_2(i)}}-g(N_i),\\
 b_{s_i,s_j}&=-g(M_i^1)_j+\langle g(N_i),H_j\rangle,&
 b_{s_i,p_r}&=-g(M_i^1)_r.
 \end{aligned}
\end{equation}
Each vertex keeps its original symmetrizing integer. Skew-symmetrizability determines the entries in the transposed positions. In the reference chart we set the entries between frozen vertices to zero.

For an exponent vector $\ell\) in a paired chart of the glued seed, write $p=\ell|_{U_1}\), $t_j=\ell_{s_j}\) for $j\in J\), and $y=\ell|_{V_2}\). Define the tensor factorization map $\Phi_J(\ell)=(x,y)\) by the integral shear
\begin{equation}\label{eq:shear} x_{U_1}=p,\qquad x_r=\ell_{p_r}\ (r\in F_1\setminus J),\qquad x_j=t_j+\langle y,H_j\rangle\ (j\in J). \end{equation}
For the full gluing we take $I=J\) and write $\Phi=\Phi_J\). For any $J\), the inverse shear subtracts $\langle y,H_j\rangle\) from $x_j\) at each selected vertex and leaves the other coordinates unchanged. If a tropical point is given in another chart, we first transport its coordinates to a paired chart. Lemma~\ref{lem:transport} shows that the pair of tropical points obtained in this way is independent of the paired chart chosen.

The induced field identification fixes the left variables and sends the glued variable at a right vertex $v\) to $x_{2,v}\prod_{j\in J}x_{1,j}^{H_j(e_v)}\), where $x_{a,v}\) is the variable at $v\) in factor $a\).

The same covectors $H_j\) enter both the exchange matrix and the shear. The reason is homogeneity. In a right exchange, the powers of each left variable $x_{1,j}\) introduced by the field identification must agree in the two terms. This determines the entries at $s_j\) in the right mutable rows. We check homogeneity first and then use it to verify the formula for the entries between two newly mutable vertices.

\begin{lemma}\label{lem:transport}
The matrix in~\eqref{eq:attachment} is integral and skew-symmetrizable. Mutating a factor at an original mutable vertex and then gluing gives the same entries with a mutable index as mutating the glued seed at that vertex. The shear $\Phi_J\) commutes with these tropical mutations, and the induced field identification commutes with the ordinary exchanges.
\end{lemma}

\begin{proof}
For any cluster monomial $P\), negating~\eqref{eq:tropical} shows that $-g(P)\) transforms as a frozen exchange row under mutation at an original mutable vertex. The same holds after adding a fixed vector supported on frozen vertices. In particular, for any frozen $i\) with a reachable sink chart, $B_{i,V}+g(M_i)\) is constant and supported on $F\), as we see by starting in an $i\)-sink chart~\cite[Lemma~2.1]{FeiTheta}. Thus $-g(M_i^1)_{U_1}=B^1_{i,U_1}\). For later use, skew-symmetrizability and evaluation in a $j\)-sink chart give
\[ d_jg(M_i)_j+d_ig(M_j)_i=-d_jc_{ji}\qquad(i\ne j) \]
whenever both sink charts are reachable. Indeed the left side is invariant, and in the $j\)-sink chart its second summand vanishes.

The same mutation rule for $e_{f_{\sigma_2(i)}}-g(N_i)\) gives the required transformations of $B_{s_i,V_2}\). In a right $\sigma_2(i)\)-source chart, $B_{s_i,U_2}=-B^2_{f_{\sigma_2(i)},U_2}\). Since $d_{\sigma_2(i)}=d_i\), the entries $b_{k,s_i}\) for $k\in U_2\) are integral in that chart and hence in every paired chart by mutation.

Fix $j\in J\). Give $s_j\) degree one, the other vertices of $S_J\) degree zero, and the right variable at $a\) degree $H_j(a)\). Start in the right $\sigma_2(j)\)-source chart. In this chart $b_{k,s_j}=-b_{k,f_{\sigma_2(j)}}\) for $k\in U_2\), so the right exchange relations are homogeneous. For mutation at $k\in U_2\), write $S_\pm=\sum_{a\in V_2}[\pm b_{ka}]_+H_j(a)\). Homogeneity gives $b_{k,s_j}=S_--S_+\), and the mutated variable has degree
\[ H'_j(k)=-H_j(k)+[b_{k,s_j}]_++S_+=-H_j(k)+\max(S_+,S_-). \]
Positivity prevents cancellation of the highest powers of the partner variable in the exchange polynomial. Its degree in that variable is therefore $\max(S_+,S_-)\), so $H'_j\) satisfies the same recurrence. Substitution in the mutated rows shows that they annihilate the transformed grading. Induction now gives homogeneity in every right chart. Substituting the recurrence in~\eqref{eq:tropical} yields
\[ t'_j+\langle y',H'_j\rangle=t_j+\langle y,H_j\rangle. \]
A mutation in $U_1\) changes $t_j\) by the same amount as the left coordinate $x_j\). The coordinates at $p_r\) transform as in the left factor and are fixed under right mutations. This proves compatibility of~\eqref{eq:shear} with tropical mutation. For an ordinary right exchange, the field identification contributes the same left monomial to both terms of the exchange polynomial. Cancelling it recovers the right exchange relation. The left exchanges are unchanged.

For $r\in F_1\setminus J\), the row calculation with $-g(M_i^1)\) gives the left mutation rule for $b_{s_i,p_r}\), and mutations at $U_2\) leave this entry fixed. In a left $i\)-sink chart it vanishes because $M_i^1\) is a mutable monomial there. The entry $b_{p_r,s_i}\) also vanishes in this chart and remains integral under mutation. It remains to check the entries within $S_J\). Under mutation at $k\in U_1\), the change in $-g(M_i^1)_j\) is the required exchange correction, since $-g(M_i^1)_{U_1}=B^1_{i,U_1}\). Under mutation at $k\in U_2\), let $n=g(N_i)_k\) and $b=b_{k,s_j}\). By~\eqref{eq:tropical} and homogeneity, the change in $\langle g(N_i),H_j\rangle\) is
\[ -n[b]_+ +[n]_+b=[-n]_+[b]_+-[n]_+[-b]_+. \]
Since $b_{s_i,k}=-n\), this is again the matrix mutation rule. Skew-symmetrizability at the original mutable vertices makes these changes preserve the skew-symmetrizing relations within $S_J\). It therefore suffices to verify the symmetrizing relation for each pair $s_i,s_j\) in one paired chart.

Choose a left $j\)-sink chart and a right $\sigma_2(j)\)-source chart. A monomial in mutable cluster variables is a unit at the generic point of every frozen divisor in a chart containing it, so its frozen orders vanish in every chart. In the right source chart this gives $g(N_i)_{f_{\sigma_2(j)}}=0\) and $\langle g(N_i),H_j\rangle=0\). For $i\ne j\) the other pairing is $\langle g(N_j),H_i\rangle=\lambda_i(N_j)=-c_{ij}\). The first equality holds because $N_j\) is a monomial in this chart and greatest exponents are additive on products. The second follows from the source Cartan matrix on $\sigma_2(J)\), which is $C_J\) after reindexing by $\sigma_2\)~\cite[Theorem~6.8]{FeiTheta}. In the left chart $g(M_j^1)_i=0\) and $g(M_i^1)_j=-c_{ji}\). Thus $b_{s_i,s_j}=c_{ji}\) and $b_{s_j,s_i}=-c_{ij}\), as required by $d_jc_{ji}=d_ic_{ij}\). For $i=j\), both terms defining $b_{s_i,s_i}\) vanish.
\end{proof}

\subsection{Two charts for each color}

We first work in one factor and write $N_i=M_{\sigma(i)}^\star\). The mixed string-length identities of~\cite[Lemma~6.7]{FeiTheta} give
\begin{equation}\label{eq:mixed} \lambda_j(M_i)=\delta_{ij}+\delta_{\sigma(j),i},\qquad \rho_i(N_j)=\delta_{ij}+\delta_{i,\sigma(j)} . \end{equation}

Fix $i\in J\). First choose an $i\)-sink chart in each factor. For the second pair choose an $i\)-source chart on the left and a $\sigma_2(i)\)-source chart on the right. Write $m_j^{a,\star}\) for the exponent vector of the source monomial at $j\) in a $j\)-source chart of factor $a\). In the chosen left source chart let $a_{ri}=g(M_i^1)_r\) for $r\in F_1\setminus J\). This integer is nonnegative, since the term of exponent $g(M_i^1)\) survives specialization and $M_i^1\) is regular at $r\).

\begin{lemma}\label{lem:charts}
The exchange row at $s_i\) in each pair of charts is as follows.
\[
\begin{array}{c|cccc}
 & U_1 & S_J & (p_r)_{r\in F_1\setminus J} & V_2\\ \hline
 \text{two sinks}&-m_i^1&0&0&m_i^2-e_{f_i}\\
 \text{two sources}&m_i^{1,\star}&0&(-a_{ri})_{r\in F_1\setminus J}&e_{f_{\sigma_2(i)}}-m_{\sigma_2(i)}^{2,\star}.
\end{array}
\]
In the paired sink charts, mutation at $s_i\) makes $f_i\) a sink. In the paired source charts, mutation at $s_i\) makes $f_{\sigma_2(i)}\) a source. In each case the boundary monomial is the new variable at $s_i\).
\end{lemma}

\begin{proof}
In the paired $i\)-sink charts, exactness in the right factor gives $g(N_i)=e_{f_i}+e_{f_{\sigma_2(i)}}-m_i^2\). Since $M_i^2\) is a monomial here, $\langle m_i^2,H_j\rangle=\lambda_j(M_i^2)\). Equation~\eqref{eq:mixed} now gives $\langle g(N_i),H_j\rangle=0\), and the left monomial has no frozen exponent. Thus the entries from $s_i\) to $S_J\) vanish. Moreover the entry at $f_i\) from any $s_j\) equals $\delta_{i,\sigma_2(j)}-\rho_i(N_j)=-\delta_{ij}\).

In the left $i\)-source chart, $g(M_j^1)_i=0\) for every $j\in I_1\), since $M_j^1\) has frozen order zero at $i\). The invariant sum in the proof of Lemma~\ref{lem:transport} gives $g(M_i^1)_j=-c^1_{ji}\) for $j\in I_1\setminus\{i\}\). This also gives $a_{ri}=-c^1_{ri}\) for $r\in I_1\setminus J\).

In the right $\sigma_2(i)\)-source chart, $N_i\) is a monomial, so $\langle g(N_i),H_j\rangle=\lambda_j(N_i)\). By the source Cartan matrix this equals $-c_{ji}\) for $j\ne i\) and zero for $j=i\). Hence the two terms in $b_{s_i,s_j}\) cancel. Since every $N_j\) has order zero at $f_{\sigma_2(i)}\), the entry from $s_j\) to that vertex is $\delta_{ij}\).

In either pair of charts the indicated right frozen vertex is adjacent to just one vertex of $S_J\), namely $s_i\). The entry in its row at $s_i\) is $1\) in the sink case and $-1\) in the source case, since the two symmetrizing integers agree. Thus the mutation correction on $U_2\) is $m_i^2\) in the first case and $-m_{\sigma_2(i)}^{2,\star}\) in the second. It cancels the original entries there and leaves the zero entries on $U_1\) unchanged. Only the reversed unit entry at $s_i\) remains on mutable columns, as claimed.
\end{proof}

The \emph{source inequality} at a frozen vertex $v\) requires its coordinate in a $v\)-source chart to be nonnegative. This coordinate is independent of the source chart even when finiteness of the theta series is unknown. Indeed, the variables in the support of $M_v^\star\) belong to every such chart~\cite[Lemma~2.1 applied to the opposite seed]{FeiTheta}. Two such charts are connected by mutations avoiding those variables~\cite[Theorem~5.8]{QinFreezing}. At each step the mutated vertex is not adjacent to $v\), so the exchange row at $v\) and its tropical coordinate stay fixed. The same argument in sink charts shows that the shift $m_v-e_v\) commutes with every mutation along the path, since the shift vanishes at the mutated vertex.

\begin{theorem}[The tensor rule]\label{thm:recognition}
Every frozen vertex of $\Sigma_{12}^J\) has a reachable source chart. The shear $\Phi_J\) identifies the integral tropical points satisfying the frozen source inequalities with $\Th(\Sigma_1)\otimes\Th(\Sigma_2)\). Under this identification, the boundary operators at $f_i\), $i\in J\), obey the tensor product rule and have Cartan matrix $C_J\). For $j=\sigma_1(i)\), the exact partner of $f_i\) is $f_{\sigma_2(j)}\) if $j\in J\) and $p_j\) otherwise. In a full gluing the partner permutation is therefore $\sigma_2\circ\sigma_1\).

If the glued seed admits a reddening sequence, the points satisfying the source inequalities are precisely $\Th(\Sigma_{12}^J)\).
\end{theorem}

\begin{proof}
Write $\nu_v^J(\ell)\) for the coordinate of $\ell\) in a glued $v\)-source chart and $\nu_i^a\) for the analogous coordinate in factor $a\). Let $(x,y)=\Phi_J(\ell)\). Fix $i\in J\) and write $f=f_{\sigma_2(i)}\). In the paired source charts of Lemma~\ref{lem:charts}, the two factor source coordinates are $x_i=t_i+y_f\) and $y_f\). Mutation at $s_i\) makes $f\) a source and changes its coordinate to $y_f+\min(t_i,0)\) by~\eqref{eq:tropical}. Thus
\begin{equation}\label{eq:min-order} \nu_f^J(\ell)=\min\{\nu_i^1(x),\nu_f^2(y)\},\qquad f=f_{\sigma_2(i)},\quad i\in J. \end{equation}
For $r\in F_1\setminus J\), each left boundary monomial $M_i^1\) has order zero at $r\). In a left $r\)-source chart this gives $g(M_i^1)_r=0\). Thus $p_r\) remains a source. For $k\in F_2\setminus\sigma_2(J)\), in a right $k\)-source chart the order of each $N_i\) at $k\) is zero and $b_{s_i,f_k}=0\), so $f_k\) remains a source. Lemma~\ref{lem:transport} now gives the remaining source coordinates in every reference chart,
\begin{equation}\label{eq:marked-tensor-orders} \nu_{p_r}^J(\ell)=\nu_r^1(x)\quad(r\in F_1\setminus J),\qquad \nu_{f_k}^J(\ell)=\nu_k^2(y)\quad(k\in F_2\setminus\sigma_2(J)). \end{equation}
Equations~\eqref{eq:min-order} and~\eqref{eq:marked-tensor-orders} account for every frozen source coordinate of the two factors. Nonnegativity on the glued seed is therefore equivalent to the two sets of factor inequalities, which characterize regularity because the factors admit reddening. The integral inverse of~\eqref{eq:shear} gives the bijection.

Next consider the crystal operators. For $i\in J\), work in the two sink charts. The definition of $H_i\) gives $t_i=\rho_i(x)-\lambda_i(y)\). The glued $f_i\)-coordinate after mutation at $s_i\) is $y_i+[t_i]_+\). We check that the raising shift stays in the set defined by the source inequalities whenever this coordinate is positive. In the mutated chart the shift is $e_{s_i}-e_{f_i}\). By~\eqref{eq:tropical}, the increments before the mutation are
\[ z_L=m_i^1-e_{s_i}\quad(t_i>0),\qquad z_R=m_i^2-e_{s_i}-e_{f_i}\quad(t_i\leq0). \]
Indeed, the inverse mutation formula compares $-t_i\) with $1-t_i\). For $t_i>0\) both are nonpositive, and for $t_i\leq0\) both are nonnegative. With $v_i^a=m_i^a-e_i\) denoting the factor raising shifts, $\Phi_J z_L=(v_i^1,0)\). By~\eqref{eq:mixed}, $\langle v_i^2,H_j\rangle=\delta_{ij}\) in this chart, so $\Phi_J z_R=(0,v_i^2)\).

If $t_i>0\), then $\rho_i(x)>\lambda_i(y)\ge0\), so the left step exists. If $t_i\le0\), the glued coordinate is positive precisely when $y_i=\rho_i(y)>0\), so the right step exists exactly in that case. In both cases the resulting pair is regular, hence its preimage satisfies the source inequalities. Each step decreases the glued sink coordinate by one. Thus $y_i+[t_i]_+\) counts the available steps, independently of theta finiteness for the glued seed. Taking partial inverses gives lowering on the left at $t_i\ge0\) and on the right at $t_i<0\).

To identify the exact partner of $f_i\), set $j=\sigma_1(i)\). If $j\in J\), let $v=f_{\sigma_2(j)}\). The source monomial at $v\) is the variable obtained by mutating $s_j\) in the paired source charts. Before mutation its degree is
\[ [B_{s_j,V}]_+-e_{s_j}=m_j^{1,\star}-e_{s_j}+e_v, \]
where $V\) is the glued vertex set and the positive part is taken entrywise. The entries $-a_{rj}\) are nonpositive. The shear therefore gives $(m_j^{1,\star},e_v)\). In the paired $i\)-sink charts, left exactness changes this pair to $(e_i+e_j-m_i^1,e_v)\), with inverse image $e_{s_i}+e_v-m_i^1\).

If $j\notin J\), let $v=p_j\). Its source monomial is the original left source monomial. The same degree $e_{s_i}+e_v-m_i^1\) in the paired $i\)-sink charts now follows directly from left exactness. In either case mutation at $s_i\) takes this degree to $e_{f_i}+e_v-e_{s_i}\). The new variable at $s_i\) is the glued sink monomial by Lemma~\ref{lem:charts}, which proves exactness.

We now compute the Cartan entries and coroot weights in the selected colors. For $j\in J\), let $u_j=\sum_{k\in J}\delta_{\sigma_2(k),j}e_k\) in the left lattice. The shear sends $e_{f_j}\) to $(u_j,e_j)\). For every $i\in J\) we have $\rho_i(u_j)=\delta_{\sigma_2(i),j}\). Indeed, the upper $i\)-string length of a left frozen variable is one at $i\) and zero at all other vertices. For $i=j\) this equals the right lower length of $e_j\). Raising $u_j\otimes e_j\) therefore acts on the right, and the glued sink monomial corresponds to $u_j\otimes g(M_j^2)\). For $i\ne j\), equation~\eqref{eq:mixed} gives $\lambda_i(M_j^2)=\delta_{\sigma_2(i),j}\). The upper $i\)-string length of this tensor is therefore $\rho_i(M_j^2)=-c_{ij}\), as required for $C_J\). Subtracting the two string lengths gives the crystal weight
\[ \lambda_i(x)+[-t_i]_+-\rho_i(y)-[t_i]_+ =\lambda_i(x)-\rho_i(y)-t_i =\wt_i^1(x)+\wt_i^2(y). \]
This sum defines a compatible grading by Proposition~\ref{prop:grading}.

Finally, if the glued seed admits a reddening sequence, every principal theta series is finite. The frozen-order criterion identifies the lattice points in~\eqref{eq:min-order} and~\eqref{eq:marked-tensor-orders} with the regular tropical points. In this case exactness identifies the crystal weights with the intrinsic coroot gradings~\cite[Corollary~7.7]{FeiTheta}.
\end{proof}

In particular, even before proving reddening, the tensor rule applies to every cluster monomial, since its theta function is finite and regular. We use this observation to prove reddening in Theorem~\ref{thm:gluing-all}.

\subsection{The mutable matrix and reddening}\label{sec:joined-reddening}

To prove reddening we will construct a cluster monomial whose left tensor entry is the unit. Reversing the factors will identify the submatrix on the zero coordinates of its mutable degree with a link in the reversed gluing. We first explain the symmetry of the mutable matrix. For a factor chart $t\), complete the matrix on the selected frozen vertices by
\[ K_{ij}(t)=-g_t(M_i)_j-\tfrac12 c_{ji}\quad(i\ne j),\qquad K_{ii}(t)=0. \]
The entries of each completion may be half-integral. To amalgamate the completed seeds in the sense of Fock and Goncharov, we identify the selected frozen vertices and add the entries on the identified indices~\cite{FGAmalgamation}.

A bar on a degree or codegree denotes restriction to mutable coordinates. We write $a\rightsquigarrow b\) when a reddening sequence from $a\), followed by a relabeling, gives $b\) with terminal $c\)-matrix $-I\). This is a \emph{normalized Donaldson--Thomas transformation} of the mutable pattern.

Write $G\) for the matrix of mutable degrees as columns, $C\) for the $c\)-matrix and $D=\operatorname{diag}(d_u)_{u\in U}\). By sign coherence of the $c\)-vectors~\cite[Corollary~5.5]{GHKK}, tropical duality gives $G^{\mathsf T}DC=D\)~\cite[Theorem~1.2]{NZ}. Before relabeling, if $C=-P_\pi\) for a permutation matrix $P_\pi\), then $G=-D^{-1}P_\pi D\). Each column of $G\) has a single negative entry, which must be $-1\) by unimodularity. Hence $G=-P_\pi\) and $P_\pi^{\mathsf T}DP_\pi=D\). After relabeling, $G=C=-I\), and the mutable exchange matrix agrees with the initial one by the principal-coefficient mutation identities~\cite{NZ}. If the mutable pattern admits reddening, every chart has a successor by mutation invariance~\cite[Proposition~5.6]{CGYBongartz}. Since the initial and terminal mutable matrices agree, applying the inverse sequence, including the inverse relabeling, to the given chart produces a predecessor.

For $a\rightsquigarrow b\) and every cluster monomial $P\),
\begin{equation}\label{eq:normalized-swap}
 \bar g_a(P)=-\overline{\co}_b(P).
\end{equation}
Indeed, mutate $a\) and $b\) in parallel at $k\). With principal coefficients based at $a\), the positive exchange term in the column convention at $b\) contains no principal coefficient because $C=-I\). In our row convention the replacement variable therefore has mutable degree $e_k-\sum_{j\in U}[-b_{kj}]_+e_j\) relative to $a\). Formula~\eqref{eq:tropical} takes this degree to $-e_k\) relative to the mutated chart of $a\) and fixes the other $-e_j\). Thus the new pair is normalized by tropical duality. Continue in parallel until the second chart contains $P\). There~\eqref{eq:normalized-swap} holds because the mutable degree matrix is $-I\). The identity transports back since negation interchanges the two tropical rules. See also~\cite[Proposition~3.3.12]{QinBases}.

A cluster monomial of nonnegative mutable degree in a chart belongs to that chart. Indeed, lift its mutable factors to principal coefficients based there. Their product has the same $g\)-vector as an initial monomial and equals it by~\cite[Theorem~3.2]{CaoLiPairs}. The separation formula~\cite[Corollary~6.3]{FZ} gives the same mutable monomial in the original pattern. The frozen exponents are its frozen orders.

\begin{lemma}\label{lem:symmetric-join}
Complete the two factors in charts $t_1,t_2\) by $K\), identify the vertices of each color in $J\), and add the two contributions on identified indices. For $t_2\rightsquigarrow v_2\) the resulting matrix on $U_1\sqcup J\sqcup U_2\) is the mutable matrix of $\Sigma_{12}^J\) in the paired chart $(t_1,v_2)\).
\end{lemma}

\begin{proof}
By the proof of Lemma~\ref{lem:transport}, the $K_{ij}\) obey matrix mutation at the original mutable vertices. The invariant sum $d_jg_t(M_i)_j+d_ig_t(M_j)_i=-d_jc_{ji}\) gives $d_jK_{ij}=-d_iK_{ji}\).

Work in the right factor and write $b_a(t)=B^2_{a,U_2}(t)\) for a frozen vertex $a\). Lemma~\ref{lem:transport} applied to the original and opposite patterns gives
\[ -\bar g_t(M_i^2)=b_i(t),\qquad \overline{\co}_t(N_i)=b_{\sigma_2(i)}(t). \]
The chart-independent form of exactness in Section~\ref{sec:boundary} gives $g_t(N_i)+\co_t(M_i^2)=e_i+e_{\sigma_2(i)}\). Hence
\[ -\bar g_{v_2}(N_i)=\overline{\co}_{v_2}(M_i^2)=-\bar g_{t_2}(M_i^2)=b_i(t_2) \]
by~\eqref{eq:normalized-swap}. This proves agreement in the columns indexed by $U_2\). The entries at $U_1\) agree by~\eqref{eq:attachment}.

To compare the entries $b_{s_i,s_j}\) for a fixed $j\), move $t_1,t_2\) to $j\)-sink charts, mutating $v_2\) in parallel with $t_2\). Now $\bar g_{v_2}(N_j)=\bar g_{t_2}(M_j^2)\ge0\), so $N_j\) is a monomial in $v_2\). Its frozen orders are zero. Thus $b_{\sigma_2(j)}(v_2)=\overline{\co}_{v_2}(N_j)\ge0\), making $v_2\) a $\sigma_2(j)\)-source chart. For $i\ne j\) each factor contributes $K_{ij}=c_{ji}/2\), and Lemma~\ref{lem:transport} gives $c_{ji}\) in the glued chart. Along the return path the correction to $b_{s_i,s_j}\) depends only on entries in the row and column of the mutated vertex, which already agree.
\end{proof}

\subsubsection*{Cluster cones and links}
A \emph{cluster cone} is the nonnegative span of the mutable degrees of one cluster relative to a fixed chart. The rows of $G\) are sign-coherent, meaning that each row is entrywise nonnegative or entrywise nonpositive~\cite[Corollary~4.7 and Theorem~4.8]{CaoLiPairs}. Since $G^{-1}=D^{-1}C^{\mathsf T}D\), row $i\) of $G^{-1}\) has the signs and support of column $i\) of $C\), so it too is sign-coherent~\cite[Theorem~1.2]{NZ}.

A matrix admits reddening precisely when a cluster cone contains a strictly negative vector $v\). Indeed, $G^{-1}v\ge0\) implies $G^{-1}\le0\) and $G^{-1}v>0\). Then $v=G(G^{-1}v)\) gives $G\le0\). The nonnegative integral matrices $-G\) and $-G^{-1}\) are inverses, hence permutation matrices. Duality and primitivity give $C=G\). The converse follows from the same duality.

We need the following simultaneous form of projection. Fix an initial chart $p\) with mutable set $U\) and use principal coefficients based at $p\). Write $G_t\) for the degree matrix of a chart $t\) in this pattern. For $S\subseteq U\), the enough $g\)-pairs theorem~\cite[Definition~4.5, Proposition~4.6 and Theorem~4.8]{CaoLiPairs} gives a chart $q\) reached from $p\) by mutations in $S\) alone and a nonnegative integral matrix $Q\) such that
\begin{equation}\label{eq:enough-projection}
 (G_t)_{S,U}=(G_q)_{S,S}\,Q,\qquad \operatorname{rank}Q=|S|.
\end{equation}
Indeed, one chart $q\) works for all cluster monomials in $t\). Applying the projection to the individual variables gives the columns of $Q\). Its rank is $|S|\) since the rows of $G_t\) are independent. Degree mutation identifies $(G_q)_{S,S}\) with the degree matrix for the principal submatrix on $S\). Thus projection sends the entire cone of $t\) into one cone of the restricted pattern. In particular, projecting a strictly negative vector proves that reddening passes to principal submatrices.

\begin{lemma}\label{lem:negative-face-reddening}
Suppose a cluster cone contains an integral vector $w\le0\), and the principal submatrix on the zero coordinates of $w\) admits reddening. Then the whole matrix admits reddening.
\end{lemma}
\begin{proof}
Let $S=\{k:w_k<0\}\) and let $U\) be its complement. By unimodularity we can choose a cluster monomial of mutable degree $w\). Let $P\) be the set of mutable variables occurring in it. Apply a reddening sequence on $U\) alone, reaching a chart $t\). Each mutation fixes $w\) by~\eqref{eq:tropical}. Take the \emph{Bongartz completion} of $P\) relative to $t\), the cluster containing $P\) whose $c\)-vectors outside $P\) are nonnegative~\cite[Definition~4.9 and Theorem~4.15]{CGYBongartz}. Write $G\) for its degree matrix relative to $t\). Then $G^{-1}w\) is positive on $P\) and zero elsewhere. By sign coherence each row of $G^{-1}\) indexed by $P\) is nonpositive and has a negative entry on $S\). The other rows are nonnegative by the completion property and vanish on $S\).

Choose a tropical point with coordinates $-K\) on $S\) and $-1\) on $U\) in the initial chart. In $t\) its coordinates on $U\) are all $1\), since the restricted terminal degree matrix is a negative permutation matrix. Its coordinates on $S\) are $-K\) plus constants independent of $K\) by~\eqref{eq:tropical}. For sufficiently large $K\), every row of $G^{-1}\) pairs positively with the coordinates in $t\). Thus the point lies in the cone of the completion cluster, and all its mutable coordinates in the initial chart are strictly negative.
\end{proof}

The \emph{mutable support} of a cluster monomial $h\) is the set of mutable variables occurring in it with positive exponent. The \emph{link} of $h\) is the mutation class of the mutable matrix obtained by freezing this support in a chart containing $h\). It is well defined by connectivity of the clusters containing a given compatible set~\cite[Theorem~6.2]{CaoLiPairs}. A monomial in frozen variables alone has the original mutation class as its link.

A \emph{maximal raise} applies $r_i\) as many times as possible in one color $i\). For a cluster monomial $h\), let $l\) be its greatest $x_i\)-exponent in an $i\)-sink chart. The last nonzero divided derivative $D_i^{(l)}h=D_i^lh/l!\) is a cluster monomial. In fact, all monomials in the original cluster go to monomials of a single cluster, even without reddening~\cite[Theorem~11.3]{FeiTheta}.

To see that this derivative realizes the maximal raise, lift $h\) to principal coefficients based at the sink chart. The term of auxiliary degree zero has maximal $x_i\)-exponent $l\). The divided derivative keeps exactly the terms of that exponent and shifts their degrees by $l(m_i-e_i)\). The derivative is a cluster monomial also in the principal extension. Its term of auxiliary degree zero therefore gives its degree on the original variables, namely $g(h)+l(m_i-e_i)\). Specialization to one preserves the greatest exponent by positivity, and forgetting auxiliary coordinates commutes with tropical mutation. Thus the lengths agree at each step of a word of maximal raises on $h\) and on its lift. The divided Leibniz rule gives multiplicativity on monomials in a common cluster. The opposite pattern gives the corresponding statement for maximal source derivatives.

\begin{lemma}\label{lem:aff-links}
Suppose the link of $h\) admits reddening. In any chart $t\), the principal submatrix on the indices $k\) with $\bar g_t(h)_k\le0\) admits reddening. In particular, the link of every maximal raise of $h\) admits reddening.
\end{lemma}
\begin{proof}
Let $P\) be the mutable support of $h\). Orient each edge of the exchange graph from the chart where the corresponding $c\)-vector relative to $t\) is nonnegative. By~\cite[Theorem~5.4 and Corollary~5.5]{CGYBongartz}, the subgraph on clusters containing $P\) is the oriented exchange graph of the link based at the Bongartz completion. Reddening of the link gives a sink in this subgraph. At that cluster the $c\)-vectors outside $P\) are nonpositive relative to $t\), so the corresponding rows of $G^{-1}\) are nonpositive and nonzero. Since $G^{-1}\bar g_t(h)\) is positive on $P\) and zero elsewhere,
\[ G^{-1}\bigl(N\bar g_t(h)-\mathbf 1\bigr)>0 \qquad(N\gg0), \]
where $\mathbf 1\) is the all-ones vector. By~\eqref{eq:enough-projection}, projection onto the indices where $\bar g_t(h)_k\le0\) gives a strictly negative vector in a cluster cone for that principal submatrix.

Let $h'\) be the maximal raise in color $i\), of length $l\). There is an $i\)-sink chart $t\) containing $h'\) in which $M_i\) is still a monomial~\cite[Theorem~11.3]{FeiTheta}. In this chart $\bar g_t(h')=\bar g_t(h)+l\bar g_t(M_i)\). Thus the mutable support of $h'\) contains every index where $\bar g_t(h)\) is positive. Its link is represented by a principal submatrix of the matrix in the first assertion.
\end{proof}

\subsubsection*{Reduction to the right factor}
Write $X,Y\) for the factors, $Z=X\star_J Y\) for their gluing, and $x_{A,i}\) for the frozen variable of color $i\) in a factor $A\). We say that a cluster monomial $H\) of $Z\) \emph{represents} $b\otimes c\) if $\Phi_J(g(H))=(b,c)\). In particular, $H\) represents $1\otimes g(y)\) for a cluster monomial $y\) of $Y\) precisely when $\Phi_J(g(H))=(0,g(y))\).

\begin{proposition}\label{prop:aff-red}
Let $\varnothing\ne D\subseteq J\), write $\sigma=\sigma_Y\), and obtain $y\) from $\prod_{d\in D}x_{Y,\sigma(d)}\) by a word of maximal raises in $J\cap\sigma(J)\), possibly empty. Suppose a cluster monomial $H\) of $Z\) represents $1\otimes g(y)\). If $Y\star_{J\setminus D}X\) admits reddening, then so does $Z\).
\end{proposition}
\begin{proof}
\emph{The negative degree.}
Choose a chart $w\) of $Y\) containing $y\), and let $r\) and $n\) be its vectors of mutable and frozen exponents there. Choose predecessors $t\rightsquigarrow v\rightsquigarrow w\) in $Y\) and a pair $\ell\rightsquigarrow\ell'\) in $X\). In the paired chart $(\ell,v)\) we claim that the mutable degree of $H\), in the order $U_X,S_J,U_Y\), is
\[ \bigl(0,(-n_{\sigma(i)})_{i\in J},-r\bigr). \]
Let $u_k,z_k\) be the variables at mutable position $k\) in $v,w\), respectively. Write $g_v(z_k)=-e_k+\eta_k\) with $\eta_k\) supported on the frozen vertices. In every chart $a\),
\[ g_a(z_k)+\co_a(u_k)=\eta_k . \]
This holds in $v\), and the opposite tropical rules preserve a sum supported on frozen vertices. In a $\sigma(i)\)-source chart the $\sigma(i)\)-coordinate of $g_a(z_k)\) is zero, since the mutable variable $z_k\) has frozen order zero. In the opposite pattern the same vertex is a sink. Hence the $\sigma(i)\)-coordinate of $\co_a(u_k)\) is the greatest exponent of $x_{Y,\sigma(i)}\) in $u_k\), namely $H_i^v(e_k)\), where the superscript indicates the chart defining $H_i\). We obtain
\[ H_i^v(g_v(z_k))=-H_i^v(e_k)+(\eta_k)_{\sigma(i)}=0. \]
Only the frozen factors of $y\) contribute to $H_i^v(g_v(y))\), giving $n_{\sigma(i)}\). The claim follows from~\eqref{eq:shear}.

\emph{Reversing the factors.}
By Lemma~\ref{lem:symmetric-join}, the chart $(t,\ell')\) of $Y\star_J X\) and the chart $(\ell,v)\) of $Z\) have the same mutable matrix after interchanging the original mutable sets and fixing $S_J\). Both are sums of the completed matrices in $\ell,t\). For the frozen rows of $Y\) on the mutable columns, two applications of~\eqref{eq:normalized-swap} and exactness give
\[
\begin{aligned}
 b_i(t)&=-\bar g_t(M_i^Y)=\overline{\co}_v(M_i^Y)\\
       &=-\bar g_v(N_i^Y)=\overline{\co}_w(N_i^Y)=b_{\sigma(i)}(w),\qquad i\in J ,
\end{aligned}
\]
where $N_i^Y\) is the source monomial at $\sigma(i)\). This is the \emph{relative Donaldson--Thomas square} of~\cite[\S8.2]{FeiTheta}, restricted to the selected rows. Only the rows indexed by $J\) in $t\) and by $\sigma(J)\) in $w\) are compared.

Thus the matrices on $U_Y\sqcup J\) in $t\) and on $U_Y\sqcup\sigma(J)\) in $w\) agree on all entries with a mutable index after fixing $U_Y\) and sending $i\) to $\sigma(i)\). Indeed, normalization identifies the mutable submatrices, and the frozen columns agree because $d_i=d_{\sigma(i)}\). These equalities persist under matching mutable mutations. Formula~\eqref{eq:tropical} on these coordinates involves no other frozen coordinate.

Starting at $\prod_{d\in D}x_{Y,d}\) in $t\), apply the word for $y\) with every letter $a\) replaced by $\sigma^{-1}(a)\). The condition $a\in J\cap\sigma(J)\) ensures that both letters are selected, even when $\sigma(J)\ne J\). At each step move to matching sink charts, apply the maximal shift and return. The sink coordinates and boundary monomials agree under the matching, so the lengths and projected degrees agree throughout. The resulting cluster monomial has mutable degree $r\) in $t\) and frozen coordinates $n_{\sigma(i)}\) at $i\in J\). Since $r\ge0\), it belongs to $t\) by the coefficient separation argument above.

\emph{Identifying the link.}
Now work in $Y\star_J X\). The starting monomial is $\prod_{d\in D}x_{s_d}\). Its link is represented by the mutable matrix of $Y\star_{J\setminus D}X\), since deleting the vertices $s_d\) in~\eqref{eq:attachment} simply restricts the gluing set. By Theorem~\ref{thm:recognition}, each maximal raise in the relabeled word acts only on the left, since the right entry is the unit. The hypothesis and Lemma~\ref{lem:aff-links} therefore imply reddening of the final link.

In the chart $(t,\ell')\) this last monomial has mutable exponents $r\) on $U_Y\), $n_{\sigma(i)}\) at $s_i\), and zero on $U_X\). Indeed, left variables are unchanged in paired charts. Its support consists precisely of the indices where the mutable degree of $H\) in $(\ell,v)\) is negative. Since the two mutable matrices agree under reversal, the submatrix on the zero coordinates of that degree represents the final link. Lemma~\ref{lem:negative-face-reddening} proves reddening of $Z\).
\end{proof}

\begin{proposition}\label{thm:finite-gluing-reddening}
If $C_J\) has finite type, the mutable matrix of $X\star_J Y\) admits a reddening sequence.
\end{proposition}
\begin{proof}
We induct on $|J|\) for all ordered pairs of factors. For $J=\varnothing\) we concatenate the reddening sequences of the two factors. Otherwise choose $d\in J\) so that $f=\sigma_Y(d)\) lies outside $J\) if possible. If no such choice exists, then $\sigma_Y(J)=J\) by injectivity, and we take any $d\in J\).

The component of $g(x_{Y,f})\) in the colors $J\) is a finite highest-weight crystal~\cite[Corollaries~7.5 and~7.7]{FeiTheta}. Starting at $g(x_{Y,f})\), successive maximal raises reach its highest element, and successive maximal lowerings reach its lowest. Indeed, each nontrivial step strictly changes the weight in the indicated direction, and both extrema are unique. These elements are $g(y)\) and $g(z)\), respectively, for cluster monomials $y,z\) by~\cite[Lemma~7.4 and Theorem~11.3]{FeiTheta}, using the partner source derivations for the lowerings.

In a chart containing $z\) we have $H_i(g(z))=\lambda_i(z)=0\) for all $i\in J\). Thus the monomial with the exponents of $z\) on the right and zero exponents on the left represents $1\otimes g(z)\) in the paired chart. Apply a word of maximal raises taking $g(z)\) to $g(y)\). Each step acts on the right by Theorem~\ref{thm:recognition} and preserves cluster monomials by~\cite[Theorem~11.3]{FeiTheta}. The resulting monomial represents $1\otimes g(y)\).

It remains to check the word condition in Proposition~\ref{prop:aff-red}. The relevant word starts at $x_{Y,f}\). If $f\notin J\), every upper length in $J\) vanishes there, so $y=x_{Y,f}\) and we use the empty word. Otherwise $\sigma_Y(J)=J\), so every letter of the word belongs to $J\cap\sigma_Y(J)\). In both cases induction gives reddening of $Y\star_{J\setminus\{d\}}X\), and the proposition with $D=\{d\}\) proves the result.
\end{proof}

When $J\) is obtained by omitting one color from each affine component of a larger common system $I\), the shear therefore identifies $\Th(\Sigma_{12}^J)\) with $\Th(\Sigma_1)\otimes\Th(\Sigma_2)\) in the colors $J\). The inverse shear transports the remaining crystal arrows from $I\setminus J\). Section~\ref{sec:classical-tensor} distinguishes these arrows from the intrinsic boundary operators.
\subsection{Gradings of the glued seed}\label{sec:gradings}

The \emph{exchange grading group} of a seed on $V\) with mutable set $U\) is $G=\mathbb Z^V/\sum_{u\in U}\mathbb Z B_{u,V}\). A grading of the variables by an abelian group makes every exchange homogeneous precisely when it factors through $G\). Mutation identifies the two grading groups by assigning the new variable the common degree of the exchange terms minus the degree of the old variable.

Write $G_a\) for the exchange grading group of factor $a\) and $G_{12}^J\) for that of the glued seed. In $G_a\) let $\gamma_i^a\) be the class of the raising shift $g(M_i^a)-e_i\). Write $E_1,E_2,E_{12}\) for the matrices of mutable rows of the factors and their gluing, respectively. Define $\gamma_J:\mathbb Q^J\to(G_1\oplus G_2)\otimes\mathbb Q\) by $\gamma_J(e_i)=(-\gamma_i^1,\gamma_i^2)\).

\begin{proposition}\label{prop:grading}
The shear induces an isomorphism
\[ G_{12}^J\ \simeq\ (G_1\oplus G_2)\big/\big\langle(-\gamma_i^1,\gamma_i^2):i\in J\big\rangle. \]
Thus a pair of gradings with values in the same abelian group descends to the glued seed exactly when the two raising shifts in each glued color have the same degree. In particular, for every $k\) in a common subsystem $I\supseteq J\), the sum of the two $k\)th coroot gradings descends.

Moreover, $\ker\gamma_J\subseteq\ker C_J\) and
\begin{equation}\label{eq:joined-exchange-rank} \operatorname{rank}E_{12}=\operatorname{rank}E_1+\operatorname{rank}E_2+|J|-\dim\ker\gamma_J. \end{equation}
\end{proposition}

\begin{proof}
The shear sends the exchange rows at $U_1\) to the corresponding left factor rows, extended by zero on the right. The analogous statement for $U_2\) follows from the homogeneity calculation of Lemma~\ref{lem:transport}. The quotient by the rows at $U_1\sqcup U_2\) is therefore $G_1\oplus G_2\). It remains to determine the relations from the rows at $S_J\).

Under the shear the row at $s_i\) becomes
\[ \bigl(e_i-g(M_i^1),\,e_{f_{\sigma_2(i)}}-g(N_i)\bigr). \]
Indeed, the terms involving $H_j(g(N_i))\) cancel in~\eqref{eq:attachment}, and $H_j(e_{f_{\sigma_2(i)}})=\delta_{ij}\). In a right $i\)-sink chart, exactness identifies the right component with $m_i^2-e_i\). A cluster monomial is homogeneous, and its tropical degree represents the same grading class in every chart. The row at $s_i\) therefore gives the relation $(-\gamma_i^1,\gamma_i^2)\).

Over $\mathbb Q\), the span of the rows at $S_J\) modulo those at $U_1\sqcup U_2\) has dimension $|J|-\dim\ker\gamma_J\), giving~\eqref{eq:joined-exchange-rank}. The $k\)th coroot takes value $c_{ki}\) on the raising shift in either factor. The sum of the coroot gradings therefore descends, and evaluation on the right component of $\gamma_J\) for all $k\in J\) gives the matrix $C_J\).
\end{proof}

If $C_J\) has finite type, the $|J|\) rows at $S_J\) are independent modulo the rows at $U_1\sqcup U_2\). For $C_J\) of connected affine type let $a=(a_i)_{i\in J}\) denote the primitive positive integer generator of $\ker C_J\). The vertices of $S_J\) contribute $|J|-1\) independent rows precisely when $\sum_i a_i\gamma_i^1\) and $\sum_i a_i\gamma_i^2\) both vanish in the respective rational grading groups. Otherwise they contribute $|J|\).

\subsection{The right boundary after gluing}\label{sec:right-boundary}

We now examine the right colors that had exact partners before gluing. In this subsection $C^2\) is indexed by $I_2\), which may properly contain $J\).

\begin{proposition}\label{prop:right-boundary-cartan}
The frozen vertices $f_i\), $i\in I_2\), have reachable sink charts. Their raising operators have Cartan matrix $C^2\). For $i\in I_2\setminus J\), raising acts on the right factor alone under $\Phi_J\). For such $i\), the vertex $f_i\) has an exact source partner in the glued seed if and only if $c^2_{ki}=0\) for every $k\in J\). When it exists, the partner is $f_{\sigma_2(i)}\).
\end{proposition}

\begin{proof}
For $i\in I_2\setminus J\), choose a right $i\)-sink chart and any left chart. By~\eqref{eq:attachment} and~\eqref{eq:mixed}, the entry from $s_k\) to $f_i\) is $\delta_{\sigma_2(k),i}-\rho_i(N_k)=0\) for every $k\in J\). Thus $f_i\) is a sink with boundary monomial $M_i^2\) in the original right mutable variables. Its upper length at $\Phi_J^{-1}(x,y)\) is $\rho_i^2(y)\). The raising operator shifts the right degree by $m_i^2-e_i\) and fixes $x\), since $H_k(m_i^2)=\lambda_k^2(M_i^2)=H_k(e_i)\) by~\eqref{eq:mixed}.

For $j\in F_2\) let $u_j=e_k\) on the left if $j=\sigma_2(k)\) for $k\in J\), and $u_j=0\) otherwise. The shear takes the degree of the frozen variable at $f_j\) to $(u_j,e_j)\). For $j\in I_2\), raising once in color $j\) gives the glued sink monomial, whose degree maps to $(u_j,g(M_j^2))\). For $j\in J\) this follows from the tie in the tensor rule of Theorem~\ref{thm:recognition}, and for $j\notin J\) from the preceding paragraph. Fix $i\ne j\). If $i\in J\), then $\rho_i^1(u_j)=\delta_{\sigma_2(i),j}=\lambda_i^2(M_j^2)\), so the upper $i\)-length of this monomial is $\rho_i^2(M_j^2)\) by the tensor rule. If $i\notin J\), the same upper length follows directly from the right sink chart. It equals $-c^2_{ij}\) in both cases.

To test exactness at $f_i\) for $i\in I_2\setminus J\), work in a paired chart with a right $i\)-sink. A candidate partner $v\) must have source monomial of degree $e_{f_i}+e_v-m_i^2\). After the shear the required right component is $e_i-m_i^2\) plus the right component of $e_v\). For $v=p_r\) the actual right component is zero, since the source monomial uses only left variables. For $v=f_q\) with $q\in\sigma_2(J)\) it is $e_q\) by the source calculation in the proof of Theorem~\ref{thm:recognition}. In each case it differs from the required component by the nonzero vector $e_i-m_i^2\).

For $v=f_q\) with $q\notin\sigma_2(J)\), the source monomial is the original right source monomial, since all entries from $S_J\) to $f_q\) vanish in a right $q\)-source chart. Equality of the right components is now exactly the condition that $q\) be the partner of $i\) in the right factor. Thus $q=\sigma_2(i)\) by uniqueness~\cite[Proposition~4.2]{FeiTheta}. Conversely, this choice lies outside $\sigma_2(J)\) by injectivity and gives the required right component.

For this $q\) we have $u_q=0\), and the left components of $e_{f_i}\) and the glued sink monomial agree. Thus the required left component is zero. In the right $q\)-source chart the actual left component is
\[ \sum_{k\in J}\lambda_k^2(N_i)e_k=-\sum_{k\in J}c^2_{ki}e_k \]
by the source Cartan matrix. It vanishes precisely under the stated condition.
\end{proof}

The same calculation describes the left colors $r\in I_1\setminus J\) with $c^1_{rj}=0\) for every $j\in J\). In a left $r\)-sink chart, the entry from $s_j\) to $p_r\) is $-g(M_j^1)_r=c^1_{rj}=0\). Thus $p_r\) remains a sink with its original monomial, and its raising shift acts on the left alone. The Cartan entries among these left colors are those of $C^1\). Their entries with the right colors are all zero. Indeed, for $i\in J\) the left monomial has upper $i\)-length $-c^1_{ir}=0\), and for $i\in I_2\setminus J\) raising acts on its trivial right component. Conversely, the upper $r\)-length of $u_i\) is zero for every $i\in I_2\).

For the partner of $p_r\), set $j=\sigma_1(r)\). If $j\notin J\), the source monomial at $p_j\) is the original left one. If $j\in J\), take $v=f_{\sigma_2(j)}\). By the proof of Theorem~\ref{thm:recognition}, the source monomial at $v\) has image $(g(M_j^{1,\star}),e_v)\) under the shear. In a left $r\)-sink chart, exactness gives $g(M_j^{1,\star})=e_r+e_j-m_r^1\), and the inverse shear subtracts $e_j\) from this left component. The glued degree is therefore $e_{p_r}+e_v-m_r^1\), proving exactness in this case as well.

In particular an unselected right color in $I_2\) adjacent to $J\) loses its exact partner. The selected pairs and the source charts required for the next gluing persist.

\subsection{Localization under freezing}\label{sec:localization}

Fix a chart $p\) of an arbitrary ice seed $\Sigma\) as in Section~\ref{sec:boundary}. For $A\subseteq U\), let $\Sigma_A^{\rm pol}\) be the seed obtained by freezing $A\) in $p\) and keeping the new frozen variables polynomial. Write $\Sigma_A\) for the same seed with those variables inverted. The original frozen variables retain their prescribed status. Write $s_A=\prod_{a\in A}x_a\) and let $\nu_{a,p}\) denote order at $x_a=0\) in the coordinates of $p\).

\begin{theorem}[Freezing and localization]\label{th:freeze}
For every $A\subseteq U\) we have
\begin{align*}
 \U(\Sigma_A^{\rm pol})&=\{f\in\U(\Sigma):\nu_{a,p}(f)\ge0\text{ for all }a\in A\},\\
 \U(\Sigma_A)&=\U(\Sigma)[s_A^{-1}].
\end{align*}
\end{theorem}

For exchange matrices of full row rank, see Fei~\cite[Lemma~2.4 and Remark~2.5]{FeiProj} for one vertex and Fei and Weyman~\cite[Proposition~1.3]{FeiWeyman} for an arbitrary subset. Fei also records a Noetherian variant with coprimality in codimension one. In the full-rank case one can localize the finite intersection in the upper bound theorem~\cite[Corollary~1.9]{BFZ}. See also~\cite[Lemma~3.4]{Muller} for the case in which the cluster algebra after freezing equals its upper cluster algebra and~\cite[\S6]{QinFreezing} for freezing operators on bases.

The main assertion is the inclusion $\U(\Sigma_A^{\rm pol})\subseteq\U(\Sigma)\). We test for poles on the \emph{cluster tori}, obtained by inverting every variable in a chart. A pole would give a grading bounded above by the orders of the cluster variables. Auxiliary coefficients at $A\) force this grading to vanish on $A\), and induction makes it nonnegative elsewhere. The projection~\eqref{eq:enough-projection} will then contradict the vanishing of the orders on the torus defining the pole.

\smallskip
\noindent\emph{Orders under mutation.}
We call the normalized order $v\) at a prime divisor on a cluster torus a \emph{torus order}. Its valuation ring is a localization of the upper cluster algebra, since inverting the chart variables gives the full Laurent ring. In any chart write $w_j=v(x_j)\). By the Laurent phenomenon, $w\ge0\) and $w_j=0\) for $j\in F\). Write $B_i\) for row $i\) of the full square matrix and set $D=\operatorname{diag}(d_j)\) and $p_k=x^{[B_k]_+}+x^{[-B_k]_+}\). For a mutation at $k\) choose a sign $\sigma\) with $\sigma B_kw\le0\). Let $P\) be the identity with row $k\) replaced by $-e_k^{\mathsf T}+[\sigma B_k]_+\) and let $L=DP^{\mathsf T}D^{-1}\). For $i\ne k\) we have $L_{ik}=[-\sigma b_{ik}]_+\). Thus
\[ P^2=L^2=1,\qquad B'=LBP,\qquad w'=Pw+h_k e_k, \]
where $h_k=v(p_k)-\min\{[B_k]_+w,[-B_k]_+w\}\ge0\). We say that $k\) has a \emph{cancellation} if $h_k>0\).

\begin{lemma}[Cancellation]\label{lem:cancel}
Every cancellation has $h_k=1\). The rows at the cancelling indices are nonzero and mutually proportional, so these indices are pairwise nonadjacent. If $z=Bw\ne0\), then for each cancelling $i\) there is a nonzero rational number $c_i\) with $Be_i=c_i z\).
\end{lemma}
\begin{proof}
Consider the logarithmic forms
\[ \Omega=\bigwedge_{j\in V}d\log x_j,\qquad \omega=\tfrac12\sum_{i,j\in V}(D^{-1}B)_{ij}\,d\log x_i\wedge d\log x_j. \]
At the generic point of the divisor, $\Omega\) has order zero and $\omega\) is regular. Indeed this holds on the torus defining $v\), and under mutation $\Omega\) changes sign while $\omega\) is invariant. To verify this, write $\xi=(d\log x_j)_j\). Then $\xi'=P\xi+c e_k(B_k\xi)\) for a rational function $c\). The last term does not affect the determinant since $b_{kk}=0\). In the two-form it contributes a multiple of $(B_k\xi)\wedge(B_k\xi)\), and $P^{\mathsf T}D^{-1}B'P=D^{-1}B\).

Let $\pi\) be a uniformizer in the local ring $T\) of the divisor and write $x_j=\pi^{w_j}a_j\) with $a_j\) units. Denote the residue field by $\Bbbk(v)\). For rational rows $m\) with $mw=0\), the map
\[ m\longmapsto\sum_j m_j\,d\log\bar a_j\quad\text{in }\Omega^1_{\Bbbk(v)/\Bbbk} \]
has kernel of dimension at most one over $\mathbb Q\). In fact, for a kernel row, $m\xi\) belongs to $T\,d\pi+\pi\Omega^1_{T/\Bbbk}\), the kernel of reduction to residue differentials. Extend two independent kernel rows, if they exist, to a basis of $w^\perp\), adjoining one more row if $w\ne0\). In the corresponding wedge only the additional row can contribute a pole, a multiple of $d\pi/\pi\). With that term both kernel rows must contribute factors of $\pi\), and with regular terms at least one must. This contradicts the order of $\Omega\).

At a cancellation, $B_kw=0\) and $x^{B_k}\) has residue $-1\), so $B_k\) is a nonzero kernel row. Since $v(1+x^{B_k})=h_k\), the form $B_k\xi\) belongs to $\pi^{h_k-1}T\,d\pi+\pi^{h_k}\Omega^1_{T/\Bbbk}\). Including this row in the basis forces the wedge to have order at least $h_k-1\). Hence $h_k=1\).

By regularity of $\omega\), its residue $\sum_j(w^{\mathsf T}D^{-1}B)_j\,d\log\bar a_j\) is zero. The row $w^{\mathsf T}D^{-1}B\) annihilates $w\) and hence lies in the same kernel. When $z\ne0\), skew-symmetry of $D^{-1}B\) converts the resulting row proportionality into the asserted column proportionality.
\end{proof}

\noindent\emph{Degrees and orders.}
We use a \emph{grading of the full matrix}, a rational column $\kappa\) satisfying $B\kappa=0\) even in the frozen rows. Every exchange is homogeneous, and $\kappa'=P\kappa\) for either sign, so $B'\kappa'=0\). If $\kappa\) vanishes on the frozen indices, then the mutable degrees in a chart $t\) form the row $\kappa_U^{\mathsf T}G_t\). Indeed $B_{U,U}\kappa_U=0\), so the principal coefficients have degree zero under the scalar grading induced by $\kappa_U\). The separation formula~\cite[Corollary~6.3]{FZ} preserves this grading.

\begin{lemma}[A grading bounded by a divisorial order]\label{lem:corner}
Let $v\) be the order of a prime divisor on a cluster torus. In any chart let $I\subseteq U\) be the set of all cancelling indices. There exists a column $\delta\) supported on $I\), with $0\le\delta_i\le1\), such that $\kappa=w-\delta\) is a grading of the full matrix and
\[ v(y)\ge\deg_\kappa y\qquad\text{for every cluster variable }y. \]
\end{lemma}
\begin{proof}
We first solve $B\delta=z\), where $z=Bw\). If $z=0\) take $\delta=0\). Otherwise Lemma~\ref{lem:cancel} gives $Be_i=c_i z\) for $i\in I\). Let $I_+=\{i\in I:c_i>0\}\) and $u=\sum_{i\in I_+}c_i\).

We claim that $u\ge1\). Suppose $z\ne0\) and $u<1\). We show that these two conditions persist under every mutation. Use primes for the quantities recomputed in the new chart.

If $k\notin I\), then $z'=Lz\ne0\). For $i\in I_+\) we have $b_{ki}=c_i z_k\), so $[\sigma b_{ki}]_+=0\). Hence $Pe_i=e_i\), $L_{ik}=0\), $B'e_i=c_i z'\) and $B'_i=B_iP\). Substituting the exchange at $k\) gives
\[ (x')^{B'_i}=x^{B_i}(1+x^{-\sigma B_k})^{-b_{ik}}. \]
The extra factor has residue one, since either $-\sigma z_k>0\) or $b_{ik}=0\). Thus $i\) still cancels, with $c'_i=c_i\). The exchange ratio at $k\) is inverted, so $k\) still does not cancel. This argument uses only $z\ne0\) and the sign of $c_i\). Applying it to the reverse mutation with sign $-\sigma\) gives $I'_+=I_+\), hence $u'=u\).

If $k\in I\), then $z_k=0\), $Lz=z\) and $B'e_k=-Be_k\). Since $h_k=1\) and $c_k\le u<1\),
\[ z'=Lz+B'e_k=(1-c_k)z\ne0. \]
The index $k\) still cancels and $c'_k=-c_k/(1-c_k)\). For $i\ne k\) with $z_i=0\) we have $b_{ik}=c_k z_i=0\), so its row, column and exchange ratio are unchanged. For $z_i\ne0\) we have $z'_i\ne0\), ruling out cancellation. Thus all other cancelling indices remain, with $c'_i=c_i/(1-c_k)\). Whether $c_k\) is positive or negative, this gives
\[ u'=\frac{u-c_k}{1-c_k}<1. \]
Following any path to the chart whose torus defines $v\) now gives a contradiction, since $w=0\) there. We have proved $u\ge1\). Taking $\delta_i=1/u\) for $i\in I_+\) and zero elsewhere gives $B\delta=z\) as required.

In either case $\kappa=w-\delta\) is a grading. To prove the inequality, expand $y\) in the chosen chart as
\[ y=\sum_{\nu\in\Z^I}x_I^\nu f_\nu(x_{V\setminus I}). \]
For each $\nu\), mutate simultaneously at the indices with $\nu_i<0\). The exchange polynomials at these indices use only variables outside $I\). Distinct exponent vectors on $I\) remain distinct after the sign changes. Laurentness in that chart proves
\[ f_\nu=\prod_{i\in I}p_i^{[-\nu_i]_+}\,g_\nu,\qquad g_\nu\in\Bbbk[x_j^{\pm1}:j\notin I]. \]
This divisibility holds even when several exchange polynomials have a common factor. Since $y\) and the $p_i\) are homogeneous, so is each nonzero $g_\nu\). On its variables $w=\kappa\), so $v(g_\nu)\ge\deg_\kappa g_\nu\). Also $v(p_i)=\deg_\kappa p_i+1\) for $i\in I\). Consequently
\[ v(x_I^\nu f_\nu)\ \ge\ \deg_\kappa y+ \sum_{i\in I}\bigl(\nu_i\delta_i+[-\nu_i]_+\bigr)\ \ge\ \deg_\kappa y. \]
Taking the sum proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:freeze}]
We prove $\U(\Sigma_A^{\rm pol})\subseteq\U(\Sigma)\) by induction on $|W|\), where $W=U\setminus A\), simultaneously for all ice seeds. If $W=\varnothing\), the assertion is the Laurent phenomenon for the variables of $p\), with the original frozen orders imposed as in Section~\ref{sec:boundary}. Suppose $W\ne\varnothing\) and take $f\in\U(\Sigma_A^{\rm pol})\).

\emph{Auxiliary coefficients.}
At $p\) adjoin an invertible frozen variable $\zeta_a\) for each $a\in A\), with symmetrizing integer $d_a\). Give its vertex $a^*\) the entries $b_{a,a^*}=1\), $b_{a^*,a}=-1\) and zero entries elsewhere. These rows and columns are unchanged by mutations in $W\). Thus $f\), independent of the $\zeta_a\), still belongs to the upper algebra after polynomial freezing of $A\).

It suffices to prove that $f\) lies in the upper cluster algebra of the extended seed before freezing. Indeed, in any chart of the extension, specializing all $\zeta_a\) to one sends its variables to the variables obtained by the same mutation sequence in the original seed. This follows along the sequence from the exchange relations, whose denominators specialize to nonzero rational functions. The chart expression for $f\) therefore specializes to an expression in the original chart ring. We work in the extension from now on.

\emph{A possible pole.}
If $f\) fails to belong to the upper cluster algebra before freezing, it has a pole at a prime divisor of some cluster torus $t\). Indeed, the orders at all original polynomial frozen variables are already nonnegative in $p\), and every full Laurent ring is factorial. Let $v\) be the order at this divisor.

We claim that every variable at a vertex of $W\) has positive order in every chart reached from $p\) by mutations in $W\). Otherwise let $y\) be such a variable of order zero at vertex $i\). In that chart freeze $i\) as well as $A\). Choose $m\ge0\) so that $y^m f\) is polynomial in $y\) there. Its order at $y=0\) is now independent of the chart under mutations in $W\setminus\{i\}\). In all these charts $f\) already satisfies the other chart conditions. Hence $y^m f\) belongs to the upper algebra after polynomial freezing of $A\cup\{i\}\). Induction applied to the extended seed in this chart gives $v(y^m f)\ge0\), contradicting $v(y)=0\) and $v(f)<0\).

\emph{Projection of degrees.}
With principal coefficients based at $p\), choose $q\) and $Q\) for $t\) and $W\) by~\eqref{eq:enough-projection}. Apply Lemma~\ref{lem:corner} in $q\). The resulting grading $\kappa_q=w-\delta\) vanishes on the frozen indices. It vanishes also on $A\), since row $a^*\) of $B\kappa_q=0\) gives $-(\kappa_q)_a=0\). On $W\) the orders are positive integers and $\delta_i\le1\), so $\kappa_q\ge0\).

If $\kappa_q=0\), every positive order is one and occurs at a cancelling index. These indices are pairwise nonadjacent. For any $i\in W\) both exchange terms at $i\) then have order zero and $h_i=1\). Thus $w_i+w'_i=1\), contrary to positivity in both charts. Hence $\kappa_q\ne0\).

Transport this grading back to $p\) along the mutations in $W\). Its support stays in $W\), and we need nonnegativity only at $q\). In the chart $t\) the mutable degrees form the row
\[ (\kappa_p)_W^{\mathsf T}(G_t)_{W,U} =(\kappa_p)_W^{\mathsf T}(G_q)_{W,W}Q =(\kappa_q)_W^{\mathsf T}Q. \]
This row is nonnegative and nonzero because $Q\) is nonnegative of full row rank. Yet every variable of $t\) has order zero, contradicting Lemma~\ref{lem:corner}. This proves the inclusion.

Finally, an element of $\U(\Sigma)\) whose orders $\nu_{a,p}\) are all nonnegative belongs to $\U(\Sigma_A^{\rm pol})\) by chart independence of the new frozen orders. This proves the first equality. The same independence shows that a single power of $s_A\) clears the new frozen denominators of any element of $\U(\Sigma_A)\). Thus $\U(\Sigma_A)=\U(\Sigma_A^{\rm pol})[s_A^{-1}]\). The reverse inclusion $\U(\Sigma)[s_A^{-1}]\subseteq\U(\Sigma_A)\) follows from the chart rings, proving the second equality.
\end{proof}

\begin{example}\label{ex:markov-freezing}
Consider the seed $\Sigma\) with cluster $(x,y,z,a)\), all four vertices mutable, and exchange matrix
\[ B=2\begin{pmatrix}
 0&1&-1&1\\ -1&0&1&-1\\ 1&-1&0&0\\ -1&1&0&0
\end{pmatrix}. \]
The first two rows are independent and the other two are their sum and its negative. Thus $B\) has rank two. Testing Laurentness only in the initial chart and its four neighbors misses a pole. Indeed $z\) and $a\) have the same exchange polynomial $x^2+y^2\), so $(x^2+y^2)/(za)\) passes all five tests. Mutating both $z\) and $a\) gives $z'a'/(x^2+y^2)\), which is not Laurent.

Freeze $a\) and invert it. With $Z=z/a\), the remaining pattern is the Markov pattern up to powers of $a\). To see this, the exchange ratios at $x,y,z\) are $y^2/Z^2,Z^2/x^2,x^2/y^2\), respectively. They agree with the ratios for the Markov seed $(x,y,Z)\). Ratio mutation preserves this agreement, so the two terms of each exchange acquire the same power of $a\) and the corresponding variables continue to differ by units. Every Markov mutation reverses the three-cycle and preserves the grading in which all three variables have degree one. Thus the remaining matrix admits no reddening sequence, since in a reddening sequence the terminal degrees would all be $-1\).

The Markov function $(x^2+y^2+Z^2)/(xyZ)\) is invariant under each Markov exchange~\cite[Proposition~1.26]{BFZ}. Multiplying it by $a\) gives
\[ L=\frac{a^2(x^2+y^2)+z^2}{xyz}. \]
Since $L\) has order zero at $a=0\), Theorem~\ref{th:freeze} gives $L\in\U(\Sigma)\). One power of $a\) is necessary here. Substituting $a=(x^2+y^2)/a'\) into $L/a\) leaves a pole at $x^2+y^2=0\).
\end{example}

\subsection{Pure tensors in the glued algebra}\label{sec:pure-tensors}

Return to the gluing along $J\). Write $A_a=\U(\Sigma_a)\) for $a=1,2\) and $A_J=\U(\Sigma_{12}^J)\). We use the field coordinates of the shear~\eqref{eq:shear}. For $0\ne b\in A_2\), extend the lower string length to
\[ \lambda_i^2(b)=\max\{n\ge0:(F_i^{(2)})^n b\ne0\}, \]
where $F_i^{(2)}\) is the boundary derivation at the source partner $\sigma_2(i)\). In a source chart for this partner, the derivation is a monomial times differentiation in the partner variable. The monomial is independent of that variable, so $\lambda_i^2(b)\) is the greatest exponent of the partner variable in $b\). In particular $\lambda_i^2(\vartheta_y^2)=\lambda_i^2(y)\).

\begin{theorem}[Pure tensors]\label{thm:pure-tensors}
For $0\ne a\in A_1\) and $0\ne b\in A_2\),
\[ a\otimes b\in A_J \quad\Longleftrightarrow\quad \nu_i^1(a)\ge\lambda_i^2(b)\quad(i\in J). \]
For fixed $b\), the set of all such left factors, including zero, is the principal ideal $\bigl(\prod_{i\in J}x_{1,i}^{\lambda_i^2(b)}\bigr)A_1\).
\end{theorem}
\begin{proof}
Freeze $S_J\) and first invert its variables. By Lemma~\ref{lem:transport}, $a\otimes b\) belongs to every resulting chart ring. Fix $i\in J\) and take the two source charts of Lemma~\ref{lem:charts}. Write $s=x_{1,i}\), let $f\) be the glued variable at $f_{\sigma_2(i)}\), and set $r=\nu_i^1(a)\), $m=\lambda_i^2(b)\).

Write $a=\sum_{k\ge r}a_k s^k\) and $b=\sum_{l=0}^m b_l x_{2,\sigma_2(i)}^l\), with $a_r b_m\ne0\). Under the inverse shear $x_{2,\sigma_2(i)}\) becomes $f/s\) by injectivity of $\sigma_2\). Since $H_i\) extracts the partner coordinate in this chart, the remaining right variables acquire only Laurent monomials in the other selected left variables. This injective monomial substitution sends $b_l\) to $\widetilde b_l\) independent of $s,f\), with $\widetilde b_m\ne0\). Thus
\[ a\otimes b=\sum_{k,l}a_k\widetilde b_l f^l s^{k-l}. \]
Only $(k,l)=(r,m)\) contributes to the least power $s^{r-m}\). Its coefficient is $f^m C\) with $C=a_r\widetilde b_m\ne0\) independent of $s,f\).

After freezing, the order at $s=0\) is independent of the paired chart. Hence we may make these choices separately for each $i\). If all the orders are nonnegative, Theorem~\ref{th:freeze} gives membership in $A_J\).

Conversely, if $m>r\), mutate at $s_i\). By Lemma~\ref{lem:charts} the exchange has the form $ss'=Uf+V\), where $U,V\) are monomials independent of $s,f\). Distinct powers of $s\) give distinct powers of $s'\), so the coefficient of $(s')^{m-r}\) is $f^m C/(Uf+V)^{m-r}\). This has a pole at the nonzero value $f=-V/U\) over the field of the other variables. It cannot be Laurent in $f\). Finally, the inequalities say exactly that dividing $a\) by the indicated frozen monomial leaves it regular in every left chart.
\end{proof}

For example, the pure tensors $1\otimes b\) in $A_J\) are precisely those for which every $F_i^{(2)}\), $i\in J\), kills $b\). The theorem uses no reddening sequence for the gluing. For the next two results we use reddening, proved in Proposition~\ref{thm:finite-gluing-reddening} in finite type and in Theorem~\ref{thm:gluing-all} in general.

\begin{proposition}\label{prop:pure-theta}
Let $x,y\) be regular tropical points of the factors and let $g=\Phi_J^{-1}(x,y)\). Take principal lifts in a paired chart, with independent coefficients $t_k\). In factor coordinates,
\begin{equation}\label{eq:frozen-product}
 \left.\widehat\vartheta_g^J\right|_{t_{s_i}=0\ (i\in J)}
 =\widehat\vartheta_x^1\otimes\widehat\vartheta_y^2 .
\end{equation}
The following conditions are equivalent.
\begin{enumerate}
\item $\nu_i^1(x)\ge\lambda_i^2(y)\) for every $i\in J\).
\item $\vartheta_x^1\otimes\vartheta_y^2\in A_J\).
\item $\vartheta_g^J=\vartheta_x^1\otimes\vartheta_y^2\).
\item $\widehat\vartheta_g^J\) is independent of all $t_{s_i}\), $i\in J\).
\end{enumerate}
\end{proposition}
\begin{proof}
\emph{Freezing.} Work in the principal extension of the chosen paired chart. We invert the auxiliary variables $t_k\) and extend the shear by the identity on them. The principal columns give full mutable row rank. Since the degree of the lift has auxiliary part zero, Qin's freezing operator for $S_J\) keeps exactly the terms with $t_{s_i}\)-exponent zero for every $i\)~\cite[Theorem~5.2]{QinFreezing}. Thus the evaluation at zero in~\eqref{eq:frozen-product} takes place in the polynomial expansion of the lift. The result is the theta function of the same degree after freezing $S_J\) and inverting its variables.

After freezing, the shear fixes the inner mutable coordinates and sends their exchange rows to the two factor systems by Proposition~\ref{prop:grading}. Thus it identifies the incoming walls and their functions with those of the factors. The union of the two pulled-back scattering diagrams is consistent because wall automorphisms from different factors commute. Uniqueness gives the diagram of the frozen seed up to equivalence~\cite[Theorem~1.12]{GHKK}. A broken line projects to a broken line in each factor, possibly constant. For a generic terminal point two factor lines combine uniquely by interleaving their bends in time, and their coefficients multiply. This proves~\eqref{eq:frozen-product}.

Theorem~\ref{thm:pure-tensors} gives $(1)\Leftrightarrow(2)\). Regularity of $g\) gives $(3)\Rightarrow(2)\), and specializing the remaining coefficients to one in~\eqref{eq:frozen-product} gives $(4)\Rightarrow(3)\).

\emph{Lifting the product.} Assume (1) and write $Q\) for the product in~\eqref{eq:frozen-product}, expressed in glued coordinates. We have just seen that $Q\) is Laurent in every chart of the frozen seed. In the fixed paired chart its Laurent expansion has nonnegative coefficients. Thus setting the auxiliary variables to one preserves the least exponent at every frozen vertex, including those in $S_J\). We can compute these orders after specialization in any paired chart. The original frozen orders are nonnegative by regularity in the factors, and at $s_i\) the order is $\nu_i^1(x)-\lambda_i^2(y)\) by the proof of Theorem~\ref{thm:pure-tensors}. Hence $Q\) belongs to the polynomial freezing. Theorem~\ref{th:freeze} places it in the upper algebra of the principal extension before freezing.

\emph{Noncancellation.} By reddening and full mutable row rank we have a finite expansion
\[ Q=\sum_{\gamma}c_\gamma\Theta_\gamma,\qquad c_\gamma\in\Bbbk^\times, \]
in distinct theta functions of the principal extension~\cite[Proposition~1.3]{FeiTheta}. We impose no positivity condition on the scalars $c_\gamma\). For each $s\in S_J\) we show that the least and greatest powers of $t_s\) occurring among the summands both survive in $Q\).

Write $\gamma=(h,u)\) in the original and auxiliary coordinates. The initial monomial of $\Theta_\gamma\) is $X^h t^u\), where $X\) denotes the original chart variables. Every other monomial has auxiliary exponent $u+n\) for some $0\ne n\in\mathbb N^{U}\), where $U\) is the mutable set of the gluing. Choose a summand minimizing $u_s\), breaking ties by minimizing $\sum_{k\in U}u_k\). Its initial monomial cannot be a noninitial term of any other summand. Indeed, $u'+n=u\) would give $u'_s<u_s\) or equality and a smaller sum. The initial monomials are distinct, so the least exponent survives.

In the opposite seed the same summands are distinct theta functions~\cite[Proposition~1.4]{FeiTheta}. The principal columns have changed sign. If the opposite initial monomial has auxiliary exponent $v\), all other auxiliary exponents are $v-n\) with $0\ne n\in\mathbb N^U\). Maximizing first $v_s\) and then $\sum_{k\in U}v_k\) gives the greatest exponent by the same argument.

Both extrema are zero because $Q\) is independent of $t_s\). This holds separately for every $s\in S_J\). Thus every summand has zero initial exponent at each $t_s\) and freezing at its own degree discards no terms. By Qin's theorem the summands become theta functions with distinct degrees in the frozen seed. There $Q\) is already the single theta function of degree $(g,0)\) by~\eqref{eq:frozen-product}. Linear independence leaves only $\Theta_{(g,0)}=\widehat\vartheta_g^J\), with coefficient one. This proves (4).
\end{proof}

The criterion of Theorem~\ref{thm:pure-tensors} also holds with all three upper algebras replaced by their regular middle algebras. Indeed, in a theta expansion the left frozen order is the minimum of the orders of its summands by valuative independence~\cite[Lemma~1.1 and Remark~1.2]{FeiTheta}. The right lower length is the maximum of the corresponding lengths. By normalized perfectness for $F_i^{(2)}\)~\cite[Theorem~7.2]{FeiTheta}, the last nonzero derivatives of the summands of maximal length are nonzero multiples of distinct basis vectors. Hence the inequalities for the two factors imply the same inequalities for every pair of summands. Proposition~\ref{prop:pure-theta} then puts each product in the regular middle algebra of the gluing.

\subsection{Lifting cluster monomials}\label{sec:cluster-lift}

Proposition~\ref{prop:pure-theta} concerns multiplication in the product field. We turn to a different question. Which tensors of cluster monomials can we represent simultaneously in a single cluster of the gluing?

\begin{corollary}\label{cor:lift-cluster}
Fix a cluster in each factor. There is a cluster of $\Sigma_{12}^J\) whose monomials represent exactly the pairs of monomials $X,Y\) in the chosen clusters satisfying
\[ \rho_i^1(X)\le\nu_{\sigma_2(i)}^2(Y)\qquad(i\in J). \]
In particular, this one cluster represents every $1\otimes g(Y)\). Each variable of the right cluster is represented by a single variable of the glued cluster.
\end{corollary}
\begin{proof}
We first record two identities in one factor with partner map $\sigma\). Let $a\rightsquigarrow a'\) be a normalized reddening sequence, and let $Z\) be a monomial of $a'\) with frozen exponents $u\). Write $H_i^a\) for the lower string form in $a\). Then
\begin{equation}\label{eq:lift-columns}
 g_a(Z)_i=\rho_i(Z),\qquad H_i^a(g_a(Z))=u_{\sigma(i)}\qquad(i\in J).
\end{equation}
For the second identity see the calculation at the start of the proof of Proposition~\ref{prop:aff-red}. For the first, take corresponding mutable variables $v,z\) in $a,a'\). Since the mutable degree matrix is $-I\), the sum $g_a(z)+\co_a(v)\) is supported on the frozen vertices. The opposite tropical rules preserve this sum in every chart. In an $i\)-sink chart its $i\)-coordinate is $\rho_i(z)\), since $v\) has order zero in the opposite source chart. In $a\) it is $g_a(z)_i\). The identity is immediate on frozen variables. It extends to monomials in $a'\) because greatest exponents add on products and degrees add on a cluster cone by sign coherence.

Choose normalized predecessors $a\rightsquigarrow a'\), $b\rightsquigarrow b'\) of the chosen charts as in Section~\ref{sec:joined-reddening}. Write $(p,u)\) and $(q,n)\) for the mutable and frozen exponents of $X\) in $a'\) and $Y\) in $b'\), respectively.

Set $d_i=n_{\sigma_2(i)}-\rho_i^1(X)\). By~\eqref{eq:normalized-swap}, \eqref{eq:lift-columns} and the inverse shear, the mutable degree of $\Phi_J^{-1}(g(X),g(Y))\) in $(a,b)\) is $(-p,-d,-q)\). When $d\ge0\), its frozen orders are
\[ u_i\text{ at }f_{\sigma_2(i)}\ (i\in J),\qquad u_r\text{ at }p_r\ (r\in F_1\setminus J),\qquad n_h\text{ at }f_h\ (h\in F_2\setminus\sigma_2(J)), \]
by~\eqref{eq:min-order} and~\eqref{eq:marked-tensor-orders}, since $u_i\le\rho_i^1(X)\).

Take a normalized successor of $(a,b)\) in the gluing. Its mutable degree matrix relative to $(a,b)\) is $-I\). Its mutable variables have zero frozen orders. Hence the monomial with mutable exponents $(p,d,q)\) and the indicated frozen exponents has the required mutable degree and frozen orders. These determine the full point, since a translation in the frozen coordinates commutes with mutation and changes the orders by that translation.

Conversely, from any monomial of this cluster we read off $p,d,q,u\) and the $n_h\) outside $\sigma_2(J)\). Recover the remaining exponents by $n_{\sigma_2(i)}=d_i+\rho_i^1(X)\). Injectivity of $\sigma_2\) suffices even when partners lie outside $J\). For $X=1\) the exponents of $Y\) are $q\), the $d_i\) and the remaining $n_h\), so each variable of the right cluster lifts to a variable of this cluster.
\end{proof}

For example, take $Y=x_{2,\sigma_2(i)}\) with $i\in J\). The tensor $1\otimes g(Y)\) is represented by a cluster variable of degree $e_{f_{\sigma_2(i)}}-e_{s_i}\) in every paired chart. Yet $1\otimes Y\) has a pole after mutation at $s_i\) in the paired source charts, since $\lambda_i^2(Y)=1\) and $\nu_i^1(1)=0\) (Theorem~\ref{thm:pure-tensors}).

\section{Classical tensor products}\label{sec:classical-tensor}

The shear lets us compare the boundary derivations of the glued seed with the diagonal derivations on the tensor product. In each selected color the difference is a multiple of the corresponding coroot derivation on the right. In finite type we construct an element of the negative unipotent group that conjugates the diagonal raising derivations to the glued ones. We prove regularity by testing the substitution on lowest vectors in the right factor.

The exact boundary pairs give integrable actions of $\mathfrak g'(C^a)\), the derived Kac--Moody algebra of $C^a\), by derivations~\cite[Theorem~6.8]{FeiTheta}. Let $D_i^{(a)},F_i^{(a)},h_i^{(a)}\) be the raising, lowering and coroot derivations for $i\in I_a\). For a common color $i\), the diagonal raising derivation on $A_1\otimes A_2\) is $D_i=D_i^{(1)}+D_i^{(2)}\), with each summand acting on its own factor.

\subsection{The boundary derivations in factor coordinates}

The monomial change of variables induced by~\eqref{eq:shear} identifies the function field of the glued seed with $\operatorname{Frac}(A_1\otimes A_2)\). For $i\in I_1\), write $x_i=x_{1,i}\) and $b_i=M_i^1/x_i\), with $M_i^1=D_i^{(1)}x_i\).

\begin{proposition}\label{prop:classical-joined-action}
For $r\in I_2\), let $Z_r\) be the raising derivation at the right frozen vertex $f_r\) of the glued seed. In factor coordinates,
\[ Z_i=D_i-b_i h_i^{(2)}\quad(i\in J),\qquad Z_r=D_r^{(2)}\quad(r\in I_2\setminus J). \]
\end{proposition}
\begin{proof}
For $i\in J\), choose an $i\)-sink chart in each factor. If $z\) is a variable of the right chart, the corresponding glued variable is $Y_z=X_z z\), where $X_z=\prod_{j\in J}x_j^{\lambda_j(g(z))}\). Since $\lambda_i-\wt_i=\rho_i\), the proposed derivation sends $Y_z\) to $X_z(D_i^{(2)}z+b_i\rho_i(g(z))z)\). When $z\ne x_{2,i}\), both its derivative and its upper string length vanish. For $z=x_{2,i}\) the monomial in glued right variables corresponding to $M_i^2\) is $x_i X_z M_i^2\) by~\eqref{eq:mixed}. Thus Lemma~\ref{lem:charts} gives
\[ x_i x_i'=M_i^1Y_z+x_i X_z M_i^2,\qquad x_i'=X_z(M_i^2+b_i z). \]
The second expression is exactly the proposed derivative of $Y_z\). In the chart obtained by this exchange, the boundary derivation is $x_i'\partial/\partial Y_{x_{2,i}}\). Differentiating the exchange relation gives $Z_i(x_i)=M_i^1\). Thus the two derivations agree on $x_i\) and all the $Y_z\). Both annihilate the remaining left chart variables, so they agree on the whole field.

For $r\in I_2\setminus J\), choose the right $r\)-sink chart of Proposition~\ref{prop:right-boundary-cartan}. In the glued chart, the boundary monomial at $f_r\) is obtained by expressing $M_r^2\) in the glued right variables. Under~\eqref{eq:mixed}, this monomial and the variable at $f_r\) acquire the same monomial in the left variables. The left monomial therefore cancels when we compute the derivative of $x_{2,r}\). Thus $Z_r(x_{2,r})=M_r^2\). All other variables of the two factor charts are killed by $Z_r\), giving $Z_r=D_r^{(2)}\).
\end{proof}

\begin{example}\label{ex:gr24-classical-obstruction}
Take two copies of the affine cone over $\operatorname{Gr}(2,4)\). Their full gluing admits reddening and realizes the affine tensor product on its regular theta functions. Nevertheless, its four intrinsic raising derivations satisfy different Lie identities from the four diagonal derivations.

In the Grassmannian seed~\cite{Scott}, the four sides $a,b,c,d\) of the quadrilateral are frozen, and the diagonals $u,h\) satisfy $uh=ac+bd\). We denote the corresponding Pl\"ucker coordinates on the right by $A,B,C,D,U,H\). In the fully glued seed the left sides give the mutable vertices $s_i\), and the right sides give the frozen vertices $f_i\). Figure~\ref{fig:gr24-join} shows the gluing in the charts with diagonals $u,U\).

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[crystal quiver]
  \node[q left frozen] (a) at (0,.67) {$a\)};
  \node[q left frozen] (c) at (0,-.67) {$c\)};
  \node[q left] (u) at (1.15,0) {$u\)};
  \node[q left frozen] (b) at (2.3,.67) {$b\)};
  \node[q left frozen] (d) at (2.3,-.67) {$d\)};
  \path[q left edge] (a) edge (u) (c) edge (u) (u) edge (b) (u) edge (d);
  \begin{scope}[xshift=4.35cm]
    \node[q left] (left) at (0,0) {$u\)};
    \node[q right] (right) at (2.70,0) {$Y_U\)};
    \node[q seam] (sa) at (2.70,2.05) {$s_a\)};
    \node[q seam] (sc) at (1.40,.47) {$s_c\)};
    \node[q seam] (sb) at (1.40,-.47) {$s_b\)};
    \node[q seam] (sd) at (2.70,-2.05) {$s_d\)};
    \node[q right frozen] (fc) at (3.95,1.34) {$f_c\)};
    \node[q right frozen] (fa) at (2.15,.78) {$f_a\)};
    \node[q right frozen] (fb) at (2.15,-.78) {$f_b\)};
    \node[q right frozen] (fd) at (3.95,-1.34) {$f_d\)};
    \path[q left edge] (sa) edge (left) (sc) edge (left)
                       (left) edge (sb) (left) edge (sd);
    \path[q joint edge] (right) edge (sa) (right) edge (sc)
                        (sb) edge (right) (sd) edge (right);
    \path[q right edge] (fc) edge (right) (fa) edge (right)
                        (right) edge (fb) (right) edge (fd);
    \path[q boundary edge] (sa) edge (fc) (sc) edge (fa)
                           (fb) edge (sb) (fd) edge (sd);
  \end{scope}
\end{tikzpicture}
 \caption{The $u\)-seed of $\operatorname{Gr}(2,4)\) and its full gluing with the $U\)-seed, where $Y_U=bdU\). Red and blue denote the two factors. Purple double circles mark the left vertices that become mutable, and squares mark the frozen vertices. Green arrows join a selected left vertex to a right frozen vertex.}
\label{fig:gr24-join}
\end{figure}

The $u\)-chart makes $b,d\) sinks, and the $h\)-chart makes $a,c\) sinks. The exchange $uh=ac+bd\) gives the exact pairs $a\leftrightarrow c\) and $b\leftrightarrow d\). The boundary Cartan diagram is the affine cycle $a,b,c,d,a\).

Theorem~\ref{thm:gluing-all} gives reddening and Theorem~\ref{thm:recognition} gives the tensor product crystal. We compare the two actions on the function field.

\emph{The derivations.} The left raising derivations on the Pl\"ucker coordinates are
\[
\begin{aligned}
 D_a^{(1)}&=h\partial_a+c\partial_u,& D_b^{(1)}&=u\partial_b+d\partial_h,\\
 D_c^{(1)}&=h\partial_c+a\partial_u,& D_d^{(1)}&=u\partial_d+b\partial_h .
\end{aligned}
\]
These derivations preserve the Pl\"ucker relation. For a quadruple $R=(R_a,R_b,R_c,R_d)\) of operators, write $[X,Y]=XY-YX\) and define $T(R)=[R_b,[R_c,R_d]]\) and $\mathcal P(R)=[[R_a,T(R)],R_a]+2R_a\). On the left, $T(D^{(1)})=-u\partial_c-a\partial_h\). The commutator $[D_a^{(1)},T(D^{(1)})]\) acts on $a,b,c,d,u,h\) with weights $1,0,-1,0,1,-1\), respectively, and hence $\mathcal P(D^{(1)})=0\). The same relation holds on the right. Since derivations on different factors commute, $\mathcal P(D)=0\) for the diagonal action.

In factor coordinates the variables at $f_a,f_b,f_c,f_d\) are $Y_a=cA,\ Y_b=dB,\ Y_c=aC,\ Y_d=bD\). To compute $Z_a\), first mutate the two original diagonals in Figure~\ref{fig:gr24-join}. In the resulting paired $a\)-sink charts the diagonals are $h\) and $Y_H=acH\). The exchange at $s_a\) now gives
\[ a z=hY_a+Y_H,\qquad z=cH+(ch/a)A . \]
By Lemma~\ref{lem:charts}, $Z_aY_a=z\) and $Z_a z=0\). Also $Z_b,Z_c,Z_d\) annihilate $Y_a\). Proposition~\ref{prop:classical-joined-action} with $(b_a,b_b,b_c,b_d)=(h/a,u/b,h/c,u/d)\) now gives
\[ [Z_c,Z_d]z=hB+(ac/d)H,\qquad T(Z)z=Y_b-2Y_a+Y_d. \]
For example, the right coroot derivation for $a\) has weights $-1,0,1,0,-1,1\) on $A,B,C,D,U,H\). A cyclic permutation of the sides together with an interchange of the diagonals gives the coroot weights for the other three colors. Since $Z_a\) annihilates $Y_b,Y_d\), we have $\mathcal P(Z)Y_a=2Z_a(T(Z)z)+2z=-2z\ne0\). A linear isomorphism intertwining all four raising derivations would take $\mathcal P(D)=0\) to $\mathcal P(Z)=0\). The calculation rules out such an isomorphism.

If we omit $d\), the three selected colors have type $A_3\). In Figure~\ref{fig:gr24-join}, replace $s_d\) by the left frozen vertex $p_d\) and delete its two arrows to and from the right factor. The arrow $u\to p_d\) remains, and~\eqref{eq:attachment} gives $p_d\to s_a,s_c\) because $g(h)=e_b+e_d-e_u\). The right diagonal has glued variable $bU\). The raising derivation at $f_d\) is still defined, but it has no exact source partner by Proposition~\ref{prop:right-boundary-cartan}.
\end{example}

\subsection{The algebraic comparison}

For any gluing set $J\), let $R\) be the intersection of the paired chart rings and set $s=\prod_{j\in J}x_j\). Freezing $S_J\) and inverting its variables leaves precisely the paired chart rings. By Theorem~\ref{th:freeze} and the shear~\eqref{eq:shear},
\begin{equation}\label{eq:upper-localization}
 A_J[s^{-1}]=R=A_1[s^{-1}]\otimes A_2 .
\end{equation}
Indeed, after the shear each paired chart ring is the tensor product of the two factor chart rings with $s\) inverted. To intersect over one factor, expand in a vector space basis of the other factor field and intersect coefficient by coefficient. Repeating this for the other factor gives the formula, since the chart independence of frozen orders allows us to clear all poles at the selected left variables by a single power of $s\).

Until Section~\ref{sec:larger-gluing} we assume that $C_J\) has finite type. We may specify a larger common subsystem $I\supseteq J\) as in Section~\ref{sec:construction}. Otherwise take $I=J\). Denote the regular middle algebras of the factors and the glued seed by $\operatorname{Mid}_a\) and $\operatorname{Mid}_J\). Let $\mathfrak g_J\) be the split semisimple Lie algebra of $C_J\), and $N_J^-\) the negative unipotent subgroup of the corresponding split simply connected semisimple group. The integrable $\mathfrak g_J\)-action on $A_2\) defines an action of $N_J^-\) on the right factor.

\begin{theorem}[Finite-type tensor factorization]\label{thm:partial-affine-tensor}
There is a unique $g_J\in N_J^-(\operatorname{Frac}A_1)\) whose action $P_J\) on the product field satisfies $P_JD_iP_J^{-1}=Z_i\) for each $i\in J\). The algebraic tensor factorization map $P_J\) fixes the left field and induces isomorphisms
\[ A_1\otimes A_2\xrightarrow{\;\sim\;}A_J,\qquad \operatorname{Mid}_1\otimes\operatorname{Mid}_2\xrightarrow{\;\sim\;}\operatorname{Mid}_J. \]
It preserves the gradings of Proposition~\ref{prop:grading}, including the sums of coroot gradings on $I\), and transports the diagonal $\mathfrak g'(C_I)\)-action to $A_J\) and $\operatorname{Mid}_J\). For $i\in J\) the transported raising derivation is $Z_i\).
\end{theorem}

We first express the iterated boundary derivatives of a single factor as coordinates in highest-weight modules. Their Cartan products determine the coefficients of $g_J^{-1}\) in finite type and will also enter the proof of affine splitting. To prove the two isomorphisms we use polynomial freezing for the images of lowest vectors and local nilpotence for the inverse map.

\subsection{Highest-weight coordinates of boundary derivatives}\label{sec:boundary-coordinates}

In this subsection $A\) denotes a single seed, possibly with additional invertible frozen variables. We take a set $I\) of polynomial frozen vertices with reachable sink charts, whose boundary Cartan matrix is of finite type or connected affine type. Write $K=\Frac\U(A)\), $\mathscr R_A=\U(A)[x_i^{-1}:i\in I]\), and $E_i=M_i\partial_{x_i}\) in an $i\)-sink chart. Set $\beta_i=M_i/x_i\). We need only the raising derivations in this construction.

Let $\g(C_I)\) have Chevalley generators $e_i,f_i,h_i\), simple roots $\alpha_i\), fundamental weights $\Lambda_i\) and positive and negative subalgebras $\nplus,\nil^-\). In affine type we include the central element and the degree derivation. We take each $\Lambda_i\) to vanish on the latter. Denote the invariant form and the induced form on weights by $(\, ,\, )\). Set $d_i^\circ=(\alpha_i,\alpha_i)/2\), choosing the form so that $d_i^\circ/d_i\) is a positive constant on $I\). Thus $(\alpha_i,\theta)=d_i^\circ\theta(h_i)\). In affine type we use the normalization of Section~\ref{sec:affine-loop}. We write $U(\mathfrak a)\) for the enveloping algebra of a Lie algebra $\mathfrak a\). The Serre relations~\cite[Theorem~6.2]{FeiTheta} give an action $\xi\mapsto E_\xi\) of $\nplus\) with $E_{e_i}=E_i\).

For $\lambda=\sum_i m_i\Lambda_i\) with $m_i\in\Z_{\ge0}\), write $x^\lambda=\prod_i x_i^{m_i}\). Let $V_\lambda\) be the integrable highest-weight module with highest vector $v_\lambda\). Normalize its contravariant form by $(v_\lambda,v_\lambda)_\lambda=1\). Write $Q_+=\sum_i\Z_{\ge0}\alpha_i\) and index the weight spaces by the differences $\gamma\) from the highest weight. In the product of the weight spaces of $V_\lambda\) over $K\), define $Y_\lambda\) by
\begin{equation}\label{eq:boundary-coordinates}
 (f_{i_1}\cdots f_{i_a}v_\lambda,Y_\lambda)_\lambda
   =(-1)^a E_{i_1}\cdots E_{i_a} x^\lambda .
\end{equation}
Indeed $E_i^{m_i+1}x^\lambda=0\) in an $i\)-sink chart. Together with the Serre relations this gives exactly the relations needed by the presentation of $V_\lambda\) as a $U(\nil^-)\)-module~\cite[\S10.4]{Kac}. The form is nondegenerate on each weight space. Contravariance gives $E_iY_\lambda=-e_iY_\lambda\), with $E_i\) acting on coefficients. Since these derivations commute with the constant operators, taking brackets gives
\begin{equation}\label{eq:boundary-action}
 E_\xi Y_\lambda=-\xi Y_\lambda\qquad(\xi\in\nplus).
\end{equation}
Thus the coordinates of $Y_\lambda\) span $U(\nplus)x^\lambda\).

Choose homogeneous bases $p_b\in\nplus\) and $q_b\in\nil^-\) dual for the invariant form, including bases of all imaginary root spaces. The \emph{Casimir tensor} $\Omega\) is the sum of the inverse Cartan tensor and $\sum_b(p_b\otimes q_b+q_b\otimes p_b)\). We take tensor products over $K\) and complete by total root height. The action of $\Omega\) preserves the total weight difference. Each such difference has only finitely many decompositions in $Q_++Q_+\), and each pair of decompositions involves only finitely many root vectors. Thus the action is well defined on the completion. Write $\iota_{\lambda,\mu}\) for the Cartan embedding taking $v_{\lambda+\mu}\) to $v_\lambda\otimes v_\mu\).

\begin{proposition}[Mixed Casimir identity]\label{prop:mixed-casimir}
For any two such weights, including $\lambda=\mu\), we have
\begin{align}
 \Omega(Y_\lambda\otimes Y_\mu)&=(\lambda,\mu)Y_\lambda\otimes Y_\mu,\label{eq:aff-casimir}\\
 \iota_{\lambda,\mu}Y_{\lambda+\mu}&=Y_\lambda\otimes Y_\mu .\label{eq:boundary-cartan}
\end{align}
\end{proposition}
\begin{proof}
We prove the first identity from the Poisson brackets of the boundary derivations. The second will follow by separating the Casimir eigenvalues, as in the quadratic relations for highest-weight orbits~\cite[\S3B, (3.1) and Theorem~2(b)]{KacPeterson}. We may work over $\C\). Indeed, in each degree the Chevalley presentation, the normalized contravariant forms and the seed derivations are defined over $\mathbb Q\). We can choose the invariant form over $\mathbb Q\), and rescaling it scales both sides of~\eqref{eq:aff-casimir} by the same factor. Thus these identities descend to any field of characteristic zero.

\emph{The Poisson bracket.}
Use the square matrix $B\), mutating also its entries between frozen vertices. If $B\) is singular, replace it temporarily by
$\left(\begin{smallmatrix}B&\mathrm{Id}\\-\mathrm{Id}&0\end{smallmatrix}\right)\)
with invertible auxiliary frozen variables and repeat the diagonal symmetrizer. By the proof of~\cite[Lemma~6.1]{FeiTheta} the sink charts lift and the boundary Cartan entries are unchanged, since positivity preserves the greatest frozen exponents under specialization at one. Scale the whole diagonal symmetrizer $D\) to have entries $d_i^\circ\) on $I\). In each chart the compatible Poisson bracket is given by $\Pi=B^{-1}D\), so
$\{x^s,x^t\}=(s\Pi t^{\mathsf T})x^{s+t}\).

For exponent vectors $s,t\) supported on frozen vertices, set $\langle s,t\rangle=s\Pi t^{\mathsf T}\) and $K_s=x^{-s}\{x^s,-\}\). Both are independent of the chart. The $K_s\) are commuting Euler derivations and preserve the bracket since the latter is log-canonical in each chart. Let $\zeta_i\) be the frozen part of row $i\) in an $i\)-sink chart, extended by zero elsewhere, and let $\varepsilon_i\) denote the unit vector at $i\). Set $\tau_i=\zeta_i-\varepsilon_i\). Since $\beta_i=x^{-B_{i,*}+\tau_i}\) in that chart, $B\Pi=D\) gives
\begin{equation}\label{eq:boundary-ham}
 d_i^\circ E_i=\beta_i K_{\tau_i}-\{\beta_i,-\},\qquad
 [K_s,E_i]=(\langle s,\tau_i\rangle+d_i^\circ s_i)E_i .
\end{equation}
The degree formula in the proof of~\cite[Lemma~6.1]{FeiTheta} gives $d_i^\circ(\zeta_j)_i+d_j^\circ(\zeta_i)_j=-d_i^\circ c_{ij}\) for $i\ne j\). As $(\zeta_i)_i=0\), for all $i,j\) we obtain
\begin{equation}\label{eq:boundary-tau}
 d_i^\circ(\tau_j)_i+d_j^\circ(\tau_i)_j=-d_i^\circ c_{ij}.
\end{equation}

\emph{The Hamiltonian of a coordinate.}
Let $\ell\) be a constant linear functional supported at weight $\theta=\lambda-\gamma\), where $\gamma=\sum_i n_i\alpha_i\). Write $u=\ell(Y_\lambda)\) and $S=\sum_i(m_i\varepsilon_i+n_i\tau_i)\). Commuting $K_s\) through~\eqref{eq:boundary-coordinates} by~\eqref{eq:boundary-ham} gives
\begin{equation}\label{eq:boundary-euler}
 K_s u=\Bigl(\langle s,S\rangle+\sum_i n_i d_i^\circ s_i\Bigr)u .
\end{equation}
We compare the two derivations
\begin{equation}\label{eq:boundary-contraction}
 L_\ell=\{u,-\}-uK_S,\qquad R_\ell=\sum_b\ell(q_bY_\lambda)E_{p_b}.
\end{equation}
Only roots bounded by $\gamma\) contribute to the sum. Both derivations vanish for the highest coordinate. Write $\ell e_i=\ell\circ e_i\), which is supported at $\theta-\alpha_i\). Its value on $Y_\lambda\) is $-E_i u\), and the corresponding frozen vector is $S+\tau_i\). By Jacobi and~\eqref{eq:boundary-ham}, using that $K_{\tau_i}\) is a Poisson derivation, we have
\[ [E_i,\{u,-\}]=\{E_i u,-\}+(K_{\tau_i}u)E_i-(E_i u)K_{\tau_i}. \]
Consequently
\[ [E_i,L_\ell]=-L_{\ell e_i}+d_i^\circ\theta(h_i)uE_i . \]
Indeed, the coefficient of $E_i\) is, by~\eqref{eq:boundary-euler} and~\eqref{eq:boundary-tau},
\[ K_{\tau_i}u+(\langle S,\tau_i\rangle+d_i^\circ S_i)u =\Bigl(\sum_j n_j d_j^\circ(\tau_i)_j+d_i^\circ S_i\Bigr)u=d_i^\circ\theta(h_i)u . \]

For the other derivation we use invariance of the form, which gives
\[ \sum_b\bigl([e_i,q_b]\otimes p_b+q_b\otimes[e_i,p_b]\bigr)=d_i^\circ h_i\otimes e_i . \]
The components in $\nil^-\otimes\nplus\) cancel in dual pairs. The remaining term comes from the dual $d_i^\circ f_i\) of $e_i\). Thus~\eqref{eq:boundary-action} gives
\[
\begin{aligned}
 [E_i,R_\ell]+R_{\ell e_i}
  &=\sum_b\bigl(\ell([e_i,q_b]Y_\lambda)E_{p_b}
              +\ell(q_bY_\lambda)E_{[e_i,p_b]}\bigr)\\
  &=d_i^\circ\theta(h_i)uE_i .
\end{aligned}
\]
By contravariance, precomposition of the highest coordinate with words in the $e_i\) spans the dual of every weight space. Induction on the word length now proves $L_\ell=R_\ell\).

\emph{Cancellation of the brackets.}
For a second constant functional $m\) at weight $\eta=\mu-\nu\), $\nu=\sum_i n'_i\alpha_i\), let $v=m(Y_\mu)\) and write $S'\) for its frozen vector. By~\eqref{eq:boundary-action} the root terms of $\Omega(Y_\lambda\otimes Y_\mu)\) paired with $\ell\otimes m\) give
\[
\begin{aligned}
 -R_\ell(v)-R_m(u)&=uK_Sv+vK_{S'}u\\
 &=\sum_i d_i^\circ(n'_i S_i+n_i S'_i)uv\\
 &=\bigl((\lambda,\nu)+(\gamma,\mu)-(\gamma,\nu)\bigr)uv .
\end{aligned}
\]
Here skew-symmetry cancels the Poisson brackets in~\eqref{eq:boundary-contraction} and the frozen pairings in~\eqref{eq:boundary-euler}. The last line follows from~\eqref{eq:boundary-tau}. Adding the Cartan term $(\theta,\eta)uv\) proves~\eqref{eq:aff-casimir}. We can now specialize the temporary auxiliary variables to one. The lifted $E_i\) kill them and specialize by the sink formulas, so every coordinate in~\eqref{eq:boundary-coordinates} specializes. We need no specialization of the bracket.

\emph{The Cartan summand.}
Decompose the integrable tensor product before completion. The diagonal quadratic Casimir is the sum of the two individual Casimirs and $2\Omega\)~\cite[Chapters~2 and~10]{Kac}. On a summand of highest weight $\xi\), the tensor $\Omega\) therefore acts by $(c(\xi)-c(\lambda)-c(\mu))/2\), where $c(\xi)=(\xi,\xi+2\rho)\) and $\rho(h_i)=1\). If $\lambda+\mu-\xi=\sum_i a_i\alpha_i\ne0\), then
\[ c(\lambda+\mu)-c(\xi)=\sum_i a_i d_i^\circ\bigl((\lambda+\mu+\xi)(h_i)+2\bigr)>0 . \]
Thus~\eqref{eq:aff-casimir} places the tensor in the Cartan summand in each total degree. The embedding $\iota_{\lambda,\mu}\) preserves the normalized contravariant forms. Pairing with the image of $f_{i_1}\cdots f_{i_a}v_{\lambda+\mu}\) gives~\eqref{eq:boundary-cartan} by the product rule in~\eqref{eq:boundary-coordinates}.
\end{proof}

\subsubsection*{Coefficients in the negative enveloping algebra}

Write $W_\lambda=Y_\lambda/x^\lambda\) and denote its component of weight $\lambda-\gamma\) by $(W_\lambda)_\gamma\). For each $\gamma\in Q_+\) there is a unique
\begin{equation}\label{eq:negative-coefficients}
 T_\gamma\in \mathscr R_A\otimes U(\nil^-)_{-\gamma}
 \quad\text{such that}\quad T_\gamma v_\lambda=(W_\lambda)_\gamma\quad\text{for all }\lambda .
\end{equation}
Indeed, for $\gamma=\sum_i n_i\alpha_i\), take all $m_i\ge\operatorname{ht}\gamma=\sum_i n_i\). Evaluation on $v_\lambda\) is then an isomorphism in degree $-\gamma\), since the defining relations $f_i^{m_i+1}v_\lambda=0\) all have greater height. This defines $T_\gamma\) for one large weight, with coefficients in $\mathscr R_A\) by~\eqref{eq:boundary-coordinates}. In particular $T_0=1\) and $T_{\alpha_i}=-\beta_i f_i\).

Divide~\eqref{eq:boundary-cartan} by $x^{\lambda+\mu}\) and project at total weight difference $\gamma\) to the highest line in the second factor. In the coproduct of a word in the $f_i\), only the term with all letters in the first factor survives. Hence the choice for $\lambda+\mu\) works for $\lambda\), and by symmetry also for $\mu\). Comparing two large weights with their sum proves independence. Adding a large weight in the second factor proves~\eqref{eq:negative-coefficients} for arbitrary $\lambda\).

Taking the component of weight $\lambda-\gamma\) in $E_iY_\lambda=-e_iY_\lambda\) gives the recurrence
\begin{equation}\label{eq:negative-recurrence}
 E_i T_\gamma+[e_i,T_{\gamma+\alpha_i}]+\beta_i T_\gamma h_i=0 ,
\end{equation}
where the derivation acts on the coefficients. Indeed, division by $x^\lambda\) shows that the left side kills all $v_\lambda\). Commuting $e_i\) through a negative word and moving $h_i\) to the right writes this side as $a+b h_i\) with $a,b\in K\otimes U(\nil^-)_{-\gamma}\). Evaluation at every large weight gives $a+m_i b=0\), so both coefficients vanish.

The recurrence~\eqref{eq:negative-recurrence} and $T_0=1\) determine the family uniquely over $K\). At a first height of disagreement the difference in degree $-\gamma\) commutes with every $e_i\), by~\eqref{eq:negative-recurrence} if $n_i>0\) and because the words omit $f_i\) otherwise. It sends a sufficiently large highest vector to a vector of lower weight killed by all $e_i\). Irreducibility forces this vector to vanish. Injectivity in degree $-\gamma\) then gives equality.

\subsection{Coefficient extensions}\label{sec:coefficient-extensions}

A \emph{coefficient extension} adds frozen variables that are invertible in every chart ring. Write $\operatorname{sp}\) for specialization, which sets the auxiliary variables equal to one. We specify auxiliary \emph{columns} in our row convention. In particular a positive unit column here corresponds to a negative unit row in the column convention of Section~\ref{sec:boundary}. The next construction works for arbitrary $J\).

\begin{lemma}\label{lem:joined-coefficient-extension}
For any $J\), adjoin to each factor one invertible coefficient for each mutable vertex, with the corresponding unit column on the mutable rows. We can extend these columns to the glued matrix so that their entries at $s_i\) vanish in every paired $i\)-sink chart. Adjoin also an invertible variable $z_i\) with unit column at $s_i\) for each $i\in J\). The three extended exchange matrices have full mutable row rank. Writing $\widetilde A_1,\widetilde A_2,\widetilde A_J\) for the extended upper cluster algebras, we have
\[ \widetilde A_J[s^{-1}]=\bigl(\widetilde A_1[s^{-1}]\otimes\widetilde A_2\bigr)[z_i^{\pm1}:i\in J] \]
under the shear extended by the identity on all auxiliary variables.
\end{lemma}
\begin{proof}
On the original mutable rows, extend each factor column by zero on the other factor. Choose the symmetrizing integers of the new vertices divisible by all original ones, so that the opposite entries are integral.

For each $i\), choose a path to paired $i\)-sink charts. Along the path the entry in row $s_i\) of a new factor column changes at a mutation $k\) by
\[ [b_{s_i,k}]_+[b_{k,a}]_+-[-b_{s_i,k}]_+[-b_{k,a}]_+, \]
where $a\) indexes the column. Both entries on the right evolve independently of the entries of that column at $S_J\), since the path uses only original mutable vertices. Thus a unique initial entry makes the final one zero. Any two such pairs of sink charts are connected by mutations avoiding the variables in the two boundary monomials, as in the argument preceding Theorem~\ref{thm:recognition}. By Lemma~\ref{lem:charts} the row at $s_i\) has zero entries at all these mutation indices, so the auxiliary entry stays zero.

The columns of the $z_i\) remain fixed under all mutations within the factors. Together with the extended factor columns they give a triangular minor with diagonal entries one. The factor matrices already contain identity minors. Finally, extending each $H_j\) by zero on the new coordinates preserves the homogeneity calculation of Lemma~\ref{lem:transport}. Thus the shear identifies the paired chart rings as in~\eqref{eq:upper-localization}, with the $z_i\) as additional Laurent variables. Theorem~\ref{th:freeze} gives the asserted localization.
\end{proof}

\begin{lemma}[Classical actions under coefficient extension]\label{lem:classical-coefficient-actions}
Consider a factor, or the gluing when $C_J\) has finite type. Let $\widetilde A\) be the upper cluster algebra after a coefficient extension giving full mutable row rank. Specialization at one maps $\widetilde A\) onto the original regular middle algebra. For any set of colors with exact partners before extension, the extended raising derivations admit a unique integrable action of the corresponding derived Kac--Moody algebra with the original coroot gradings extended by zero on the auxiliary variables. This action is by derivations, and specialization intertwines the actions.
\end{lemma}
\begin{proof}
The mutable matrix admits reddening, by hypothesis for a factor and by Proposition~\ref{thm:finite-gluing-reddening} for the gluing. Full row rank gives a linear functional strictly positive on the negatives of all mutable exchange rows. Hence the regular theta functions form a basis of $\widetilde A\)~\cite[Proposition~1.3]{FeiTheta}.

Let $\pi\) forget the auxiliary exponents. It commutes with tropical mutation and preserves the source coordinates at all original frozen vertices. A tropical point of the extended seed is therefore regular exactly when its projection is regular. In a fixed chart, specializing the finite principal expansion at one simply forgets the auxiliary exponents, giving
\[ \operatorname{sp}(\widetilde\vartheta_{\tilde g})=\vartheta_{\pi(\tilde g)} . \]
Every regular tropical point of the original seed lifts by taking the auxiliary coordinates to be zero in this chart. This proves the assertion about the image.

Fix a color $i\) and write $\xi_i=\widetilde m_i-e_i\) for the raising shift in an $i\)-sink chart. For a regular tropical point $g\) of the extended seed, projection identifies the regular points of $g+\Z\xi_i\) with the original $i\)-string through $\pi(g)\). Indeed, it preserves the sink coordinate and the raising shift, and the auxiliary exponents impose no inequalities. Thus the upper and lower lengths agree with those on the original string. The lower length minus the upper length is the prescribed coroot weight.
The extended raising derivations $E_i\) are locally nilpotent, satisfy the positive Serre relations and have a normalized perfect theta basis~\cite[Theorems~6.2 and~7.2]{FeiTheta}. Inverting auxiliary variables preserves these properties since the derivations annihilate them. The Cartan entries are unchanged, since positivity preserves the greatest sink exponents of the boundary monomials under specialization. Each $E_i\) has the prescribed degree because its monomial formula in a sink chart projects to the original one.

Fix $r\ge1\). We claim that $E_i^r\) is an isomorphism from $i\)-coroot weight $-r\) to $i\)-coroot weight $r\). Every crystal element of weight $-r\) has upper length at least $r\). In a nonzero finite linear combination of such basis elements, those of greatest upper length give distinct leading terms under $E_i^r\), by perfectness. Thus $E_i^r\) is injective on this weight space.

For surjectivity, take a basis vector $\vartheta_b\) of weight $r\), and let
$n\) be the upper string length of $b\). Its lower length is $n+r\), so
$b-r\xi_i\) is regular and has upper length $n+r\). Perfectness gives
\[ E_i^r\vartheta_{b-r\xi_i} =\frac{(n+r)!}{n!}\vartheta_b +\text{terms of upper length less than }n. \]
All terms have coroot weight $r\), and the expansion is finite. Induction on $n\) therefore shows that every basis vector of weight $r\) lies in the image of $E_i^r\).
The classical criterion of Lemma~\ref{lem:classical-extension-criterion}
now gives the unique integrable action with the prescribed coroots.

The raising and coroot operators are derivations, so multiplication is
equivariant for them. The sink formulas also show that specialization
at one intertwines raising and preserves coroot weights. By the functoriality assertion of the same lemma, both multiplication and specialization commute with the lowering operators as well. Thus the resulting action is by derivations and
specializes to the original classical action.
\end{proof}

\subsection{The finite-type substitution}\label{sec:finite-substitution}

Return to the setting of Theorem~\ref{thm:partial-affine-tensor}, with $C_J\) of finite type. We apply~\eqref{eq:negative-coefficients} to the left factor with the color set $J\), so $E_i=D_i^{(1)}\) and $\beta_i=b_i\). Write $R_1=A_1[s^{-1}]\). In a Chevalley basis write $F_\beta\) for the root vector of weight $-\beta\), with $F_{\alpha_i}=f_i\).

\begin{lemma}\label{lem:finite-gauge-matrix}
There is a unique $g_J\in N_J^-(\Frac A_1)\) satisfying
\begin{equation}\label{eq:finite-universal}
 g_J(D_i^{(1)}+e_i)g_J^{-1}=D_i^{(1)}+e_i-b_i h_i
 \qquad (i\in J)
\end{equation}
in $\Der_{\Bbbk}(K_1)\ltimes(K_1\otimes\g_J)\), where $K_1=\Frac A_1\). It belongs to $N_J^-(R_1)\). For $\beta=\sum_i n_i\alpha_i>0\), the coefficient $c_\beta\) of $F_\beta\) in $\log g_J\) is a differential polynomial over $\mathbb Q\) in the $b_i\) for the derivations $D_i^{(1)}\), and $(\prod_i x_i^{n_i})c_\beta\in A_1\). In particular $c_{\alpha_i}=b_i\).
\end{lemma}
\begin{proof}
Write $T=\sum_{\gamma\in Q_+}T_\gamma\) in the height completion of $R_1\otimes U(\nil^-)\). For the coproduct over $R_1\), we have $\Delta T=T\otimes T\). Indeed, evaluating both sides on $v_\lambda\otimes v_\mu\) gives~\eqref{eq:boundary-cartan} divided by $x^{\lambda+\mu}\). In each bidegree this test is injective for sufficiently large $\lambda,\mu\).

Thus $\log T\) is primitive. Each homogeneous component lies in $R_1\otimes\nil^-\) by the Poincar\'e--Birkhoff--Witt theorem. In fact the leading symbol of a nonzero primitive element in the symmetric algebra is additive, hence linear in characteristic zero. There are only finitely many negative roots. Consequently $T\) represents a unipotent group element over $R_1\), acting by a finite sum on each finite-dimensional representation. Summing~\eqref{eq:negative-recurrence} gives
\[ (D_i^{(1)}+e_i)T=T(D_i^{(1)}+e_i-b_i h_i). \]
Hence $g_J=T^{-1}\) satisfies~\eqref{eq:finite-universal}. Conversely the homogeneous components of the inverse of any solution satisfy~\eqref{eq:negative-recurrence}, proving uniqueness.

To see the pole bound, use
\[ (x^\lambda)^{-1}D_i^{(1)}(x^\lambda a)=(D_i^{(1)}+m_i b_i)a . \]
For each word in~\eqref{eq:boundary-coordinates} at weight difference $\beta\), the normalized derivative is therefore a sum of terms with $n_i\) occurrences of $D_i^{(1)}\) and $b_i\) combined, for each $i\). The contravariant matrices and the changes of basis among negative words at an integral highest weight are rational in Chevalley bases. The same count holds for the coefficients of $T_\beta\), and it is additive in products, so it holds for $c_\beta\) in $-\log T\). Multiplication by $b_i\) and differentiation by $D_i^{(1)}\) increase the pole order at $x_i=0\) by at most one and do not increase the others. Finally $T_{\alpha_i}=-b_i f_i\) gives the asserted sign.
\end{proof}

On the product field, equation~\eqref{eq:finite-universal} gives $P_JD_iP_J^{-1}=Z_i\) by Proposition~\ref{prop:classical-joined-action}. Conversely, the field identity implies~\eqref{eq:finite-universal}. Indeed the coefficient derivation is determined by restriction to the left field. Every simple summand of $\g_J\) acts nontrivially on the right, so this action is faithful and remains faithful over the independent left field. Thus uniqueness holds for the substitution in Theorem~\ref{thm:partial-affine-tensor} as well.

\subsection{Regularity of the substitution}

We first record a local calculation used here and in the affine case. Let $T\) be a derivation preserving a discrete valuation ring of residue characteristic zero. If $T\) takes a uniformizer $\pi\) to a unit, then it increases each positive pole order by one. Indeed, for a unit $a\) and $m>0\),
\[ \pi^{m+1}T(a\pi^{-m})=\pi T(a)-maT(\pi) \]
is a unit. In particular no element with a pole is killed by a power of $T\).

\begin{lemma}\label{lem:exchange-divisor}
Let $i\in J\), with $C_J\) arbitrary. We allow invertible auxiliary coefficients and write $Z_i\) for the intrinsic raising derivation on the resulting seed. Suppose a torus order $v\) of the gluing satisfies $v(x_i)>0\). Choose the grading $\kappa=w-\delta\) of Lemma~\ref{lem:corner} in paired $i\)-sink charts. Then
\[ \kappa_{s_i}=\min\{v(x_i),v(Z_i x_i)\}. \]
In particular, if $v(u)<0\) and $Z_i^n u=0\) for some $n>0\), then $\kappa_{s_i}>0\).
\end{lemma}
\begin{proof}
In these charts the exchange is $x_i x_i'=M x_{f_i}+N\), where $M,N\) are the left and right sink monomials in glued coordinates, up to auxiliary units. By Lemma~\ref{lem:charts}, $Z_i=x_i'\partial_{x_{f_i}}\) after mutation. Thus $Z_i x_i=M\). The frozen row at $f_i\) gives $\deg_\kappa N=\kappa_{s_i}\), and the row at $s_i\) gives $\deg_\kappa M=\deg_\kappa N\). In particular $v(M)\ge\kappa_{s_i}\).

If $\kappa_{s_i}<v(x_i)\), then $s_i\) cancels. Its row is proportional to no other nonzero mutable row. Indeed the right $i\)-coroot after the shear, extended by zero on auxiliary coefficients, separates it from the original rows by Proposition~\ref{prop:grading}, and the column at $f_i\) separates it from the other new rows by Lemma~\ref{lem:charts}. Thus Lemma~\ref{lem:cancel} forces $\delta\) to be supported at $s_i\) alone. Since $M\) does not involve $x_i\), we have $v(M)=\deg_\kappa M\). This proves the formula in both cases.

The derivation $Z_i\) preserves the upper cluster algebra and hence its localization at the torus order $v\). If $v(Z_i x_i)=0\), the Leibniz rule forces $v(x_i)=1\), and the preceding pole calculation with $\pi=x_i\) rules out $u\). Thus both orders in the minimum are positive.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:partial-affine-tensor}]
We treat the upper and regular middle algebras together. Write
\[ (B_1,B_2,B_J)=(A_1,A_2,A_J)\quad\text{or}\quad (\operatorname{Mid}_1,\operatorname{Mid}_2,\operatorname{Mid}_J), \]
and let $B_2^{N_J^-}=\bigcap_{j\in J}\ker(F_j^{(2)}|_{B_2})\) be the space of right lowest vectors. This is the fixed space of the negative unipotent group, which is generated by the simple root subgroups. All three algebras are stable under their selected boundary actions~\cite[Theorems~6.8 and~7.2]{FeiTheta}.

\emph{Lowest vectors.}
We claim that in factor coordinates
\[ B_J[s^{-1}]=B_1[s^{-1}]\otimes B_2,\qquad B_1\otimes 1\subseteq B_J,\qquad 1\otimes B_2^{N_J^-}\subseteq B_J. \]
For the upper algebras the equality is~\eqref{eq:upper-localization}. For the middle algebras it follows by specializing the localization of Lemma~\ref{lem:joined-coefficient-extension} at one, since the shear fixes the auxiliary variables and Lemma~\ref{lem:classical-coefficient-actions} identifies the images.

The criterion of Section~\ref{sec:pure-tensors} gives both inclusions for both choices of algebras. Indeed, $1\) and all nonzero right lowest vectors have lower string length zero in every selected color.

\emph{The image of the tensor product.}
The coefficients of $\log g_J\) lie in $B_1[s^{-1}]\) by Lemma~\ref{lem:finite-gauge-matrix}, since $x_i,M_i^1\in B_1\) and the raising derivations preserve $B_1\). As $C_J\) has finite type, each element of $B_2\) lies in a finite-dimensional $\g_J\)-submodule. Thus $P_J^{\pm1}\) act by automorphisms of $B_1[s^{-1}]\otimes B_2\). The group $N_J^-\) fixes the right lowest vectors, so $P_J(1\otimes B_2^{N_J^-})\subseteq B_J\).

Each finite-dimensional right submodule is completely reducible, and the raising operators generate each simple summand from its lowest line. Consequently $1\otimes B_2\) is generated from $1\otimes B_2^{N_J^-}\) by the diagonal $D_i\). Since $P_JD_i=Z_iP_J\) and the $Z_i\) preserve $B_J\), we have $P_J(1\otimes B_2)\subseteq B_J\). The substitution fixes the left field, so $P_J(B_1\otimes B_2)\subseteq B_J\).

\emph{Regularity of the inverse.}
Take a nonzero $u\in B_J\). Then $v=P_J^{-1}u\in B_1[s^{-1}]\otimes B_2\) is killed by some power of each $D_i\), since $Z_i\) acts locally nilpotently on $B_J\). In a left $i\)-sink chart the derivation $D_i\) preserves the valuation ring at $x_i=0\) and sends $x_i\) to the unit $M_i^1\). The pole calculation preceding Lemma~\ref{lem:exchange-divisor} shows that $v\) has no pole there.

Expand $v\) in a $\Bbbk\)-basis of $B_2\). This basis remains linearly independent over the field of the remaining left chart variables, so the order of $v\) at $x_i=0\) is the minimum of the orders of its nonzero left coefficients. Thus all the coefficients belong to $B_1[s^{-1}]\cap A_1=B_1\). For the middle algebra, dividing a regular theta expansion by a power of $s\) translates the tropical points indexing its terms in the frozen directions. If the sum is regular, valuative independence makes each term regular~\cite[Lemma~1.1 and Remark~1.2]{FeiTheta}. This proves the reverse inclusion.

\emph{Gradings and equivariance.}
Consider factor gradings with values in a common abelian group, and denote the raising degrees by $\delta_i^a\). For $\gamma=\sum_{i\in J}n_i\alpha_i\), the coefficients of $T_\gamma\) have degree $\sum_i n_i\delta_i^1\) by~\eqref{eq:boundary-coordinates} and~\eqref{eq:negative-coefficients}. On the right $F_i^{(2)}\) has degree $-\delta_i^2\), since exactness gives $g(N_i)-e_{f_{\sigma_2(i)}}=e_i-m_i^2\) in an $i\)-sink chart. Hence each term of $P_J^{-1}\) preserves the grading whenever $\delta_i^1=\delta_i^2\) for $i\in J\). By Proposition~\ref{prop:grading}, this includes the sums of coroot gradings on $I\).

The two isomorphisms transport the diagonal $\g'(C_I)\)-action, since the factor actions preserve the middle algebras. For $i\in J\) the transported raising derivation is $Z_i\). The raising and coroot operators determine the lowering operator on every integrable $\mathfrak{sl}_2\)-module, so the transported lowering derivations in $J\) are the intrinsic ones as well.
\end{proof}

It follows that the regular theta functions span $A_J\) if and only if they span both $A_1\) and $A_2\). Indeed, under $P_J^{-1}\) this is the equality $\operatorname{Mid}_1\otimes\operatorname{Mid}_2=A_1\otimes A_2\). Applying a linear functional taking $1\) to $1\) on either factor gives the assertion for the other factor.

\begin{proposition}\label{prop:partial-affine-generator}
For $r\in I\setminus J\), the transported raising derivation on $A_J\) is the following sum of commuting locally nilpotent derivations, both preserving $\operatorname{Mid}_J\).
\[ \widehat E_r=\bigl(D_r^{(1)}-(D_r^{(1)}g_J)g_J^{-1}\bigr)+D_r^{(2)}. \]
The second summand is the intrinsic raising derivation at $f_r\). The first restricts to $D_r^{(1)}\) on the left field and acts nontrivially on the glued frozen variable at $f_{\sigma_2(j)}\) for every $j\in J\) with $c_{rj}<0\).
\end{proposition}
\begin{proof}
The right logarithmic derivative $(D_r^{(1)}g_J)g_J^{-1}\) is obtained by differentiating the left coefficients of $g_J\) and translating the resulting tangent vector back to the Lie algebra by right multiplication. Conjugating $D_r^{(1)}\) by $P_J\) gives the first summand by the product rule. The derivation $D_r^{(2)}\) fixes these coefficients and commutes with all negative simple generators for $J\), since $r\notin J\). The two summands are therefore the conjugates of the two commuting, locally nilpotent factor derivations. Proposition~\ref{prop:classical-joined-action} identifies the second summand with the boundary derivation at $f_r\).

By Lemma~\ref{lem:finite-gauge-matrix}, the coefficient of $f_j\) in $\log g_J\) is $b_j\). The variable at $f_{\sigma_2(j)}\) is $x_jx_{2,\sigma_2(j)}\) in factor coordinates. In its image under the first summand, the term of right weight shift $-\alpha_j\) is $-D_r^{(1)}(M_j^1)F_j^{(2)}(x_{2,\sigma_2(j)})\). These derivatives are nonzero since $M_j^1\) has upper $r\)-length $-c_{rj}>0\) and $x_{2,\sigma_2(j)}\) has lower $j\)-length one. Distinct roots of the finite subsystem $J\) have distinct coroot coordinates, so no term with a different root shift cancels this one.
\end{proof}

For finite-type gluing sets $J,J'\subseteq I\), the map $P_{J'}P_J^{-1}\) identifies the two upper cluster algebras and their regular middle algebras, intertwining the transported $\mathfrak g'(C_I)\)-actions.

\subsection{Localizations and the raising derivations}\label{sec:larger-gluing}

Under the hypotheses of Section~\ref{sec:construction}, fix a common subsystem $I\) and identify the glued fields with $\Frac A\) by the shears, where $A=A_1\otimes A_2\). For $T\subseteq I\) write $J=I\setminus T\) and $x_T=\prod_{r\in T}x_r\). The left variables indexed by $T\) are mutable in the $I\)-gluing and frozen in the $J\)-gluing.

Let $R_I=A_1[x_i^{-1}:i\in I]\otimes A_2\) and for $K\subseteq I\) write
\[ \mathcal N_K=\{u\in R_I:\text{for each }i\in K,\ Z_i^n u=0\text{ for some }n>0\}. \]
By Proposition~\ref{prop:classical-joined-action}, the intrinsic raising derivation $Z_i\) is the same for the $I\)- and $K\)-gluings whenever $i\in K\). The Leibniz rule makes $\mathcal N_K\) a subalgebra. Recall the map $\gamma_K(e_i)=(-\gamma_i^1,\gamma_i^2)\) of Proposition~\ref{prop:grading}.

\begin{proposition}\label{thm:affine-localization}
For every $T\subseteq I\) and $J=I\setminus T\) we have
\[ A_I[x_T^{-1}]=A_J[x_T^{-1}]\subseteq\mathcal N_J . \]
If $\ker\gamma_J\cap\mathbb Q_{\ge0}^J=\{0\}\), the inclusion is an equality. In particular, if $C_J\) has finite type, then
\[ A_I[x_T^{-1}]=\mathcal N_J=P_J\bigl(A[x_T^{-1}]\bigr). \]
\end{proposition}

\begin{proof}
Freeze the vertices $s_r\), $r\in T\), in the $I\)-gluing and invert $x_T\) in both gluings. Corresponding variables differ by Laurent monomials in the $x_r\), $r\in T\), and the mutable rows agree outside those columns by~\eqref{eq:attachment}. The exchange ratios $Y_k=\prod_a z_a^{b_{ka}}\) in the chart variables $z_a\) agree under the shears, since the images of the exchange rows in the proof of Proposition~\ref{prop:grading} are independent of the gluing set.

Under mutation at $k\) the columns outside $T\) still agree, and
\[ Y'_k=Y_k^{-1},\qquad Y'_\ell=Y_\ell Y_k^{[b_{\ell k}]_+}(1+Y_k)^{-b_{\ell k}}\quad(\ell\ne k), \]
so the ratios still agree. The two exchange terms therefore acquire the same Laurent monomial in the inverted variables. Induction gives identical chart rings, including the polynomial frozen variables.

Theorem~\ref{th:freeze} on the $I\) side and chart independence of frozen orders on the $J\) side now give $A_I[x_T^{-1}]=A_J[x_T^{-1}]\). This algebra lies in $R_I\) by~\eqref{eq:upper-localization}. Each $Z_j\), $j\in J\), is locally nilpotent on $A_J\) and kills $x_T\), proving the inclusion.

\emph{Excluding poles.}
Suppose $\ker\gamma_J\cap\mathbb Q_{\ge0}^J=\{0\}\) and let $u\in\mathcal N_J\). If $u\notin A_I[x_T^{-1}]\), choose a minimal $K\subseteq J\) with
\[ u\notin A_I[x_{I\setminus K}^{-1}]=A_K[x_{I\setminus K}^{-1}]. \]
Since $u\in R_I\), the set $K\) is nonempty and the polynomial frozen orders away from $I\setminus K\) are nonnegative in a paired chart. Thus $u\) has a pole at some prime divisor on a cluster torus of the $K\)-gluing. By minimality its order $v\) satisfies $v(x_j)>0\) for every $j\in K\).

Fix $i\in K\) and apply Lemma~\ref{lem:corner} in paired $i\)-sink charts. The grading $\kappa=w-\delta\) vanishes on the frozen vertices and satisfies $\kappa_{s_j}\ge0\) for $j\in K\), since $w_{s_j}\ge1\) and $\delta_{s_j}\le1\). Moreover $\kappa_{s_i}>0\) by Lemma~\ref{lem:exchange-divisor}, since a power of $Z_i\) kills $u\). For the symmetrizing diagonal $D\), skew-symmetry gives
\[ B\kappa=0\quad\Longrightarrow\quad \kappa^{\mathsf T}D^{-1}B=0 . \]
Modulo the original mutable rows this says that $(\kappa_{s_j}/d_{s_j})_{j\in K}\in\ker\gamma_K\) by Proposition~\ref{prop:grading}. Extension by zero gives a nonzero nonnegative vector in $\ker\gamma_J\), a contradiction.

For finite $C_J\), Proposition~\ref{prop:grading} gives $\ker\gamma_J=0\), and the last identity follows from Theorem~\ref{thm:partial-affine-tensor} since $P_J\) fixes $x_T\).
\end{proof}

For connected affine $C_J\), the condition on $\gamma_J\) holds exactly when the null root has nonzero image in at least one rational factor grading group, by Proposition~\ref{prop:grading}.
In particular, for a connected affine diagram on $I\), deleting any one color gives a finite diagram. Each raising derivation occurs in one of these proper subsystems, so
\begin{equation}\label{eq:affine-punctured}
 \mathcal N_I=\bigcap_{i\in I}\mathcal N_{I\setminus\{i\}}=\bigcap_{i\in I} A_I[x_i^{-1}].
\end{equation}
We determine the extra conditions for membership in $A_I\) in Section~\ref{sec:missing-divisors}.

\section{Filtered tensor factorization and coupled perfect bases}\label{sec:filtered-rsk}

Assume throughout this section that $C_J\) has finite type. For $g\in\Th(\Sigma_{12}^J)\) write $(x,y)=\Phi_J(g)\). We show that the component of the glued theta function at its greatest right weight is the tensor product of the two theta functions indexed by $x,y\). This component is unchanged by the inverse substitution $P_J^{-1}\).

Write $\wt_J^a\) for the weight on factor $a\) restricted to the simple coroots indexed by $J\). For weights of $\mathfrak g_J\), write $\eta\le_J\mu\) if $\mu-\eta\) is a nonnegative integral combination of the simple roots $\alpha_j\). We use $<_J\) for the corresponding strict order. The shear~\eqref{eq:shear} identifies the middle algebras with subalgebras of $R=R_1\otimes A_2\), where $R_1=A_1[x_{1,j}^{-1}:j\in J]\). If $(A_2)_\eta\) is the right weight space of weight $\eta\), the \emph{right-weight filtration} on $R\) is
\[ F_{\le\mu}R=R_1\otimes\bigoplus_{\eta\le_J\mu}(A_2)_\eta. \]
Weights in different cosets of the root lattice are incomparable. Right weight modulo the root lattice grades the glued upper and middle algebras. Indeed, by Proposition~\ref{prop:grading}, the shear sends the exchange rows at the original mutable vertices to vectors of right weight zero and the row at $s_j\) to a vector of right weight $\alpha_j\). The root subgroups defining $P_J\) preserve this grading.

For each algebra $A\) we take $F_{\le\mu}A=A\cap F_{\le\mu}R\). Its associated graded algebra $\operatorname{gr}_{\rm rt}A\) is the direct sum of the quotients $F_{\le\mu}A/\sum_{\eta<_J\mu}F_{\le\eta}A\) over all weights $\mu\). Write $\vartheta_x^1,\vartheta_y^2,\vartheta_g^J\) for the regular theta functions on the factors and on $\Sigma_{12}^J\). For $(x,y)=\Phi_J(g)\), the \emph{coupled theta function} is $C_{x,y}=P_J^{-1}\vartheta_g^J\).

\begin{theorem}\label{thm:filtered-rsk}
The substitution $P_J:\operatorname{Mid}_1\otimes\operatorname{Mid}_2\longrightarrow\operatorname{Mid}_J\) is a filtered algebra isomorphism. Projection in each degree $\mu\) to the right weight space of weight $\mu\) induces a graded algebra isomorphism
\[ \operatorname{gr}_{\rm rt}\operatorname{Mid}_J \ \simeq\ \operatorname{Mid}_1\otimes\operatorname{Mid}_2. \]
This isomorphism takes the class of $\vartheta_g^J\) to $\vartheta_x^1\otimes\vartheta_y^2\), where $(x,y)=\Phi_J(g)\). The functions $C_{x,y}\) form a basis of $\operatorname{Mid}_1\otimes\operatorname{Mid}_2\). In both directions the change of basis between coupled theta functions and pure tensors is finite and unitriangular with respect to right weight. In particular,
\[ C_{x,y}=\vartheta_x^1\otimes\vartheta_y^2+\sum_{\substack{(x',y')\\ \wt_J^2(y')<_J\wt_J^2(y)}} a_{x,y}^{x',y'}\,\vartheta_{x'}^1\otimes\vartheta_{y'}^2. \]
In each nonzero summand the decrease in right $J\)-weight equals the increase in left $J\)-weight. The substitution also gives a filtered isomorphism $A_1\otimes A_2\simeq A_J\), with $\operatorname{gr}_{\rm rt}A_J\simeq A_1\otimes A_2\) by the same projection.
\end{theorem}

\begin{proof}
\emph{The filtration.} By Lemma~\ref{lem:finite-gauge-matrix}, $P_J\) acts by an element $g_J\) of the negative unipotent group $N_J^-(R_1)\). Every nonconstant term in $\exp(\pm\log g_J)\) lowers right weight, and only finitely many terms act on each vector because the right action is locally finite. Thus $P_J\) and $P_J^{-1}\) preserve the filtration and induce the identity on $\operatorname{gr}_{\rm rt}R\). More precisely, for $b\in(A_2)_\mu\), a term of $P_J^{\pm1}(1\otimes b)\) at right weight $\mu-\sum_jn_j\alpha_j\) has denominator cleared by $\prod_j x_{1,j}^{n_j}\), by the bound for each negative root coefficient in Lemma~\ref{lem:finite-gauge-matrix}.

On each tensor product in Theorem~\ref{thm:partial-affine-tensor} the filtration splits into right weight spaces. In $F_{\le\mu}\) the kernel of projection to weight $\mu\) is therefore the sum of the strictly smaller filtration spaces. The same holds on the glued side, since $P_J\) carries one filtration to the other and preserves the component at $\mu\). This proves both associated graded isomorphisms.

\emph{The leading theta term.} Keep the auxiliary principal coefficients $t_k\) independent. By Proposition~\ref{thm:finite-gluing-reddening}, the seed $\Sigma_{12}^J\) admits a reddening sequence, so the principal lift is a finite sum of terms
\[ c_n t^n X^{\,g-\sum_k n_k B_{k,*}},\qquad n\in\mathbb N^{U_1\sqcup S_J\sqcup U_2}. \]
Here $X^v\) is the monomial of exponent $v\) in the glued chart. By the exchange-vector calculation above, the term indexed by $n\) has right weight $\wt_J^2(y)-\sum_{j\in J}n_{s_j}\alpha_j\). The selected simple roots are linearly independent, so equality with $\wt_J^2(y)\) holds precisely when every $n_{s_j}\) vanishes.

Consequently the component of greatest right weight consists of the terms that survive setting $t_{s_j}=0\) for all $j\in J\). By~\eqref{eq:frozen-product}, specializing the remaining principal coefficients to one gives precisely $\vartheta_x^1\otimes\vartheta_y^2\).

\emph{Triangularity.} By Theorem~\ref{thm:recognition}, every pair $(x,y)\in\Th(\Sigma_1)\times\Th(\Sigma_2)\) corresponds to a unique glued tropical point. Since $P_J^{-1}\) preserves the leading component, expanding $C_{x,y}\) in the homogeneous tensor basis gives the stated formula. Conversely, expand a pure tensor in the coupled basis. At each maximal right weight occurring in this finite expansion the leading pure tensors are distinct, so their coefficients cannot cancel. The given tensor therefore has the unique maximal weight, and the coupled function with that leading tensor has coefficient one. The total-weight assertion follows from homogeneity of the theta functions and preservation of total weight by $P_J\) (Proposition~\ref{prop:grading} and Theorem~\ref{thm:partial-affine-tensor}).
\end{proof}

Since $P_J\) is an algebra isomorphism, the coupled basis has the same nonnegative structure constants for multiplication as the glued theta basis. Its coefficients in the pure tensor basis can have either sign.

Every right weight in $C_{x,y}C_{u,v}\) is at most $\wt_J^2(y)+\wt_J^2(v)\). When $\wt_J^2(w)=\wt_J^2(y)+\wt_J^2(v)\), the coefficient of $C_{z,w}\) is the coefficient of $\vartheta_z^1\) in $\vartheta_x^1\vartheta_u^1\) times the coefficient of $\vartheta_w^2\) in $\vartheta_y^2\vartheta_v^2\). This follows by multiplying the leading terms in the associated graded algebra.

\begin{proposition}\label{prop:coupled-perfect}
For each $j\in J\), the coupled theta basis is normalized perfect for the diagonal raising and lowering operators of color $j\), with the arrows and string lengths of the tensor product crystal. Suppose the two factors have a common subsystem $I\supseteq J\) with exact partners in both factors. For each $r\in I\setminus J\), there is a coupled theta function whose string length under the diagonal raising derivation of color $r\) exceeds the upper string length of the corresponding tensor product crystal element by one.
\end{proposition}

\begin{proof}
The glued theta basis is normalized perfect for a reachable sink and its exact source partner~\cite[Theorem~7.2]{FeiTheta}. Theorem~\ref{thm:recognition} identifies its raising and lowering arrows with those of the tensor product crystal. Theorem~\ref{thm:partial-affine-tensor} intertwines the raising operators and the coroot actions, which determine the lowering operators on integrable $\mathfrak{sl}_2\)-modules. Applying $P_J^{-1}\) to the perfect-basis formulas therefore preserves the leading coefficients and identifies their arrows with the tensor product arrows.

By the binomial theorem, the string length of $\vartheta_x^1\otimes\vartheta_y^2\) under the diagonal raising derivation of color $i\) is $\rho_i(x)+\rho_i(y)\). At this power, the only surviving binomial term applies the last nonzero derivative to each factor. The upper string length in the tensor product crystal is $\rho_i(y)+[\rho_i(x)-\lambda_i(y)]_+\), so the difference is $\min\{\rho_i(x),\lambda_i(y)\}\).

For $r\in I\setminus J\), take $a=x_{1,r}\) and $b=x_{2,\sigma_2(r)}\). Injectivity of $\sigma_2\) gives $H_j(g(b))=0\) for $j\in J\). Hence $a\otimes b\) corresponds under the shear to a monomial in two frozen variables of $\Sigma_{12}^J\). Every selected lowering operator kills $b\), so $P_J^{-1}\) fixes this tensor. Thus $a\otimes b=C_{g(a),g(b)}\). In color $r\), the upper length of $g(a)\) and the lower length of $g(b)\) are both one. The difference formula gives the asserted excess.
\end{proof}

Let $H=\bigcap_{j\in J}\ker D_j\) be the algebra of diagonal highest vectors in $\operatorname{Mid}_1\otimes\operatorname{Mid}_2\). Its associated graded algebra can be described using the kernels that occur in the tensor product multiplicity formula of Parthasarathy, Ranga Rao and Varadarajan~\cite[Theorem~2.1]{PRV}. For a dominant $J\)-weight $\lambda\), let $H_{2,\lambda}\) denote the space of right highest vectors of weight $\lambda\). Let $K_\lambda\) be the space of $a\in\operatorname{Mid}_1\) satisfying $(D_j^{(1)})^{\lambda_j+1}a=0\) for every $j\in J\), where $\lambda_j=\langle h_j,\lambda\rangle\). Write $\operatorname{Mid}_2[\lambda]\) for the \emph{isotypic component} of highest weight $\lambda\), the sum of the simple submodules of that highest weight in the right factor.

\begin{corollary}\label{cor:coupled-highest}
The associated graded algebra of $H\) is $\operatorname{gr}_{\rm rt}H=\bigoplus_{\lambda\ {\rm dominant}} K_\lambda\otimes H_{2,\lambda}\), with multiplication inherited from the two factors. Moreover, projection to right weight $\lambda\) is a linear isomorphism
\[ H\cap\bigl(\operatorname{Mid}_1\otimes\operatorname{Mid}_2[\lambda]\bigr)\ \longrightarrow\ K_\lambda\otimes H_{2,\lambda}. \]
\end{corollary}

\begin{proof}
For a normalized perfect basis, the vectors of string length less than $m\) form a basis of $\ker D^m\)~\cite[\S7.2]{FeiTheta}. It follows that $H\) has a basis consisting of the $C_{x,y}\) for which $x\otimes y\) is highest in the selected colors. By the tensor product rule, $x\otimes y\) is highest precisely when $y\) is highest and its weight $\lambda\) satisfies $\rho_j(x)\le\lambda_j\) for every $j\in J\). By Theorem~\ref{thm:filtered-rsk}, the leading components of these basis vectors are exactly the tensor basis of $K_\lambda\otimes H_{2,\lambda}\). These leading tensors are distinct. Hence no maximal right weight can cancel in a finite linear combination, and the indicated highest basis splits the filtration on $H\). This proves the graded formula. Explicitly, $K_\lambda K_\mu\subseteq K_{\lambda+\mu}\) by the Leibniz rule, and products of right highest vectors are highest of the sum of their weights.

For injectivity on the isotypic component, take a nonzero diagonal highest vector there and a maximal right weight $\eta\) in its support. The right raising derivations kill its component at $\eta\). Indeed, the left derivations preserve right weight, and no component of weight $\eta+\alpha_j\) is available to cancel the right derivative. Since every right highest vector in $\operatorname{Mid}_2[\lambda]\) has weight $\lambda\), the component at $\lambda\) is nonzero. For surjectivity, use the graded formula to lift an element of $K_\lambda\otimes H_{2,\lambda}\) to a diagonal highest vector. The right action is locally finite and completely reducible, so projection onto the right isotypic component of type $\lambda\) commutes with the diagonal action. This projection fixes the prescribed leading term, whose right factor is highest of weight $\lambda\).
\end{proof}

Corollary~\ref{cor:filtered-rsk-valuation} and Proposition~\ref{prop:filtered-rsk-uniqueness} use the leading terms to compute a monomial valuation and characterize $P_J\) among field embeddings intertwining the raising derivations.

\subsection{Highest-weight fibers}
\label{tensor:highest-weight-map}

The factor crystals restricted to $J\) are disjoint unions of standard highest-weight crystals~\cite[Corollaries~7.5 and~7.7]{FeiTheta}. For a vertex $b\), write $\hwt_J(b)\) for the highest vertex of its $J\)-component. This vertex distinguishes components even when their highest weights coincide. Choose a reduced expression $w_0=s_{i_1}\cdots s_{i_N}\) for the longest element of the Weyl group of $C_J\), and set
\[ b_0=b,\qquad a_k=\rho_{i_k}(b_{k-1}),\qquad b_k=r_{i_k}^{a_k}b_{k-1}\quad(1\le k\le N). \]
The string parametrization gives $b_N=\hwt_J(b)\)~\cite[Section~3.2]{BZTensor}. In an $i\)-sink chart maximal raising sends $g\) to $g+g_i(m_i-e_i)\). Conjugating by tropical mutation computes this step in any reference chart. Each step is integral and piecewise linear, and uniqueness of the highest vertex makes the result independent of the reduced expression and the sink charts.

For a dominant integral $J\)-weight $\eta\), let $V_J(\eta)\)
be the simple finite-dimensional highest-weight module of
$\mathfrak g_J\), and let $B_J(\eta)\) be its crystal. Write
$c_{\mu\nu}^{\lambda}\) for the multiplicity of $V_J(\lambda)\)
in $V_J(\mu)\otimes V_J(\nu)\).

\begin{corollary}[Highest-weight fibers]
\label{tensor:highest-weight-fiber}
Fix components $B_J(\mu)\) and $B_J(\nu)\) in the two factor
crystals, with highest vertices $u_\mu,u_\nu\). Write
$\Phi_J=(\Phi_1,\Phi_2)\) for the strict isomorphism from the glued crystal to the tensor product. Then $c_{\mu\nu}^{\lambda}=\#\mathcal F_{\mu,\nu}^{\lambda}\), where $\mathcal F_{\mu,\nu}^{\lambda}\) consists of the points $g\in\Th(\Sigma_{12}^J)\) satisfying
\[
\begin{gathered}
 \rho_i(g)=0\quad(i\in J),\qquad \wt_J(g)=\lambda,\\
 \hwt_J(\Phi_1g)=u_\mu,\qquad
 \hwt_J(\Phi_2g)=u_\nu.
\end{gathered}
\]
Equivalently, the map $x\mapsto\Phi_J^{-1}(x,u_\nu)\) identifies this fiber with
\[
 \left\{x\in\Th(\Sigma_1)\ \middle|\
 \begin{aligned}
   \hwt_J(x)&=u_\mu,\qquad \wt_J^1(x)=\lambda-\nu,\\
   \rho_i(x)&\leq \nu_i\quad(i\in J)
 \end{aligned}
 \right\},
 \qquad \nu_i=\langle h_i,\nu\rangle .
\]
In fixed charts these conditions are integral and piecewise linear.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:recognition} and Proposition~\ref{thm:finite-gluing-reddening}, $\Phi_J\) is a strict crystal isomorphism. The two highest-vertex conditions restrict its image to $B_J(\mu)\otimes B_J(\nu)\). The tensor product rule for highest-weight crystals identifies the multiplicity of $V_J(\lambda)\) with the number of highest vertices of weight $\lambda\) in this finite product.

For $(x,y)=\Phi_J(g)\) the highest-vertex condition in each color is
\[ 0=\rho_i(y)+[\rho_i(x)-\lambda_i(y)]_+ . \]
Both terms must vanish. The first conditions force $y=u_\nu\), so $\lambda_i(y)=\nu_i\). The second conditions give exactly the inequalities on $x\), and additivity of weight gives $\wt_J^1(x)=\lambda-\nu\). Conversely these conditions give a highest tensor of the required weight. This is the lattice-point form of the kernel condition defining $K_\nu\) in Corollary~\ref{cor:coupled-highest}. The shear, maximal raises, weights and string lengths are all integral and piecewise linear in fixed charts.
\end{proof}

For a finite direct sum of factor components, summing the cardinalities of these fibers over pairs of highest vertices counts each copy and gives the corresponding tensor product multiplicities.

\section{Iterated gluing and crystal symmetries}\label{sec:iterated-amalgamation}

Fix an ordered list of seeds satisfying the hypotheses of Section~\ref{sec:construction} for the same set $I\) of selected colors. At each gluing the right copies of $I\) supply the selected vertices for the next step. We keep the original vertex names. All unselected frozen vertices remain frozen.

\subsection{Associativity and functoriality of gluing}\label{assoc:matrix-section}

\begin{lemma}\label{lem:interval-partners}
Every parenthesization gives a seed with a reddening sequence, source charts at all frozen vertices, and the prescribed Cartan matrix and exact partners at the selected vertices. To find the partner of a selected color, follow the partner maps from left to right until the first unselected image or the last factor. In an affine component of $C_I\), the resulting partner map is the composition of all the partner permutations on that component.
\end{lemma}
\begin{proof}
For two factors, Theorem~\ref{thm:recognition} gives the boundary assertions. Reddening follows from Proposition~\ref{thm:finite-gluing-reddening} in finite type and from the binary case of Theorem~\ref{thm:gluing-all} in general. The latter is proved in Section~\ref{sec:affine-links} before passing to longer lists. The partner rule for two factors stops at an unselected left image and otherwise continues in the right factor. Induction at the last cut gives the stated rule. In an affine component every partner stays in that component by Lemma~\ref{lem:aff-stable}.
\end{proof}

Write $X\star Y\) for the seed obtained by gluing $X\) to $Y\) along $I\), in that order. Let $V_X\) be the vertex set of $X\) and write $j_X\) for its selected vertex of color $j\). In the reference chart of $X\), let $\mathcal H_X\) have columns $H_i^X\) for $i\in I\), using the covectors of Section~\ref{sec:construction}. Exponents are row vectors. Let $\Pi_X(j,i)\) be $1\) if the exact source partner of $i_X\) is $j_X\), and $0\) otherwise. Let $\iota_X:\mathbb Z^I\to\mathbb Z^{V_X}\) send each standard basis vector $e_j\) to $e_{j_X}\).

\begin{lemma}\label{assoc:seed-boundary-recursion}
In the reference chart of $X\star Y\),
\[
 \mathcal H_{X\star Y}=\begin{pmatrix}\mathcal H_X\\ \mathcal H_Y \Pi_X\end{pmatrix},
 \qquad \Pi_{X\star Y}=\Pi_Y \Pi_X .
\]
Write $A_i^X=e_{\sigma_X(i)}-g(N_i^X)\) for the restriction of the exchange row at $s_i\) to $X\) when $X\) is the right factor in~\eqref{eq:attachment}. Use the same notation for $Y\) and $X\star Y\). Then
\[ A_i^{X\star Y}=(A_i^X,0),\qquad \langle g(N_i^{X\star Y}),H_j^{X\star Y}\rangle =\langle g(N_i^X),H_j^X\rangle . \]
The degree of $M_i^{X\star Y}\) is zero at every unselected frozen vertex of $X\) and agrees with $g(M_i^Y)\) at the frozen vertices of $Y\).
\end{lemma}

\begin{proof}
By Theorem~\ref{thm:recognition}, the partner of color $i\) is $\sigma_X(i)\) on the left if that vertex is unselected. Otherwise its new partner is $\sigma_Y(\sigma_X(i))\) on the right, where we identify the selected colors across the two factors. This gives $\Pi_{X\star Y}=\Pi_Y \Pi_X\).

The shear sends the degree of a left chart variable to $(e_a,0)\), which has lower string length $\lambda_i^X(e_a)\). A right chart variable with right degree $e_b\) maps to $(u,e_b)\), where $u=\sum_{j\in I}H_j^Y(e_b)e_{j_X}\). The upper $i\)-length of $u\) is $H_i^Y(e_b)=\lambda_i^Y(e_b)\). The tensor rule therefore gives lower length $\lambda_i^X(u)\), the $i\)th coordinate of $e_b\mathcal H_Y \Pi_X\). Reading these values on all chart variables gives the formula for $\mathcal H_{X\star Y}\).

Let $q=\sigma_X(i)\). If $q\) is unselected, the corresponding source monomial comes from $X\) and has degree $(g(N_i^X),0)\). If $q=k_X\) is selected, work first in the source charts for $q\) and $\sigma_Y(k)\). The proof of Theorem~\ref{thm:recognition} sends the degree of the glued source monomial to $(g(N_i^X),e_{\sigma_Y(k)})\) by the shear. Since the shear commutes with mutations at the original mutable vertices, the equality holds in the reference chart. The inverse shear gives degree $(g(N_i^X)-e_q,e_{\sigma_Y(k)})\). In either case the new partner coordinate vector minus that degree is $(A_i^X,0)\). In the selected case, the recursion for $\mathcal H\) gives, for each $j\in I\),
\[ H_j^{X\star Y}(e_{\sigma_Y(k)})=\delta_{\sigma_X(j),k_X}=H_j^X(e_q). \]
Thus the new right coordinate cancels the subtraction of $e_q\) on the left in every pairing. In the unselected case there is no correction.

The shear sends the degree of the right frozen variable of color $i\) to $(u_i,e_i)\), where $u_i\) has coordinates only at selected frozen vertices of $X\). The proof of Theorem~\ref{thm:recognition} shows that the first raising step acts on the right. Thus the shear sends the degree of the glued sink monomial to $(u_i,g(M_i^Y))\). The inverse shear changes only the selected left coordinates, giving the stated frozen coordinates.
\end{proof}

Write $\widehat B_a\) for the square completion of the reference exchange matrix of factor $a\), with zeros between frozen vertices. Let $\Gamma_{a,a+1}\) be the difference between the completed reference matrix for the gluing of factors $a,a+1\) and $\widehat B_a\oplus\widehat B_{a+1}\). We extend $\Gamma_{a,a+1}\) by zero on the other factors. Write the iterated shear $\Phi_T\) as $(\ell_1,\ldots,\ell_m)\mapsto(x_1,\ldots,x_m)\), with $\ell_a\) indexed by the original vertices of factor $a\). An empty product of matrices means the identity.

A \emph{direct cluster isomorphism} identifies two charts by a bijection of their variables preserving mutable and frozen status, symmetrizing integers and all exchange entries with at least one mutable index. It may involve changes of chart on either side. We use the forward map on functions and denote the induced map on tropical points by a superscript $\mathrm{trop}\).

\begin{theorem}\label{assoc:seed-strict}
For every parenthesization $T\), the full reference matrix is
\[ \widehat B_T=\bigoplus_{a=1}^m\widehat B_a+\sum_{a=1}^{m-1}\Gamma_{a,a+1}. \]
On the entire exponent lattice, the common iterated shear and its inverse are
\[
\begin{aligned}
 x_a&=\ell_a+\sum_{b>a}\ell_b\mathcal H_b \Pi_{b-1}\cdots \Pi_{a+1}\iota_a &&(1\le a\le m),\\
 \ell_a&=x_a-x_{a+1}\mathcal H_{a+1}\iota_a &&(1\le a<m),\qquad \ell_m=x_m.
\end{aligned}
\]
Thus the reference seed and the iterated shear are independent of parenthesization. In the original vertex coordinates the associator on regular tropical points is the identity.

Suppose direct cluster isomorphisms $L_a:\Sigma_a\to\Sigma'_a\) induce the same bijection $q:I\to I'\) of selected colors. They induce a direct isomorphism $L\) of the iterated gluings, independent of the parenthesization, with
\[ \Phi'_{T} L^{\mathrm{trop}}=(L_1^{\mathrm{trop}}\times\cdots\times L_m^{\mathrm{trop}})\Phi_T . \]
In particular, a direct isomorphism between the glued seeds of two intervals that fixes the selected colors extends to the iterated gluing when one interval replaces the other. It acts trivially on the remaining tensor positions.
\end{theorem}

\begin{proof}
At a cut after factor $c\), let $X\) and $Y\) denote the intervals on its left and right. By Lemma~\ref{assoc:seed-boundary-recursion}, the frozen coordinates of the left boundary monomials in~\eqref{eq:attachment} come from factor $c\). On the right, the vectors $A_i^Y\) and the pairings $\langle g(N_i^Y),H_j^Y\rangle\) are those of factor $c+1\). The entries away from the selected left vertices agree with those of the two interval matrices. At the selected left vertices the change is exactly $\Gamma_{c,c+1}\), with the opposite entries fixed by skew-symmetrizability. Entries between vertices still frozen are zero. Each pair of adjacent factors is separated at exactly one cut in a parenthesization, so these changes sum to the stated matrix.

For the inverse shear, let $u,v\) be the exponents on $X,Y\) obtained by applying the inverse shear within each interval. The inverse for the last gluing sends $(u,v)\) to $(u-v\mathcal H_Y\iota_X,v)\), and Lemma~\ref{assoc:seed-boundary-recursion} gives
\[ (u-v\mathcal H_Y\iota_X,v)\mathcal H_{X\star Y}=u\mathcal H_X. \]
Here $\iota_X\mathcal H_X=\Pi_X\). Repeating the identity within $Y\) gives $v\mathcal H_Y=x_{c+1}\mathcal H_{c+1}\). Thus a cut after $c\) subtracts $x_{c+1}\mathcal H_{c+1}\iota_c\) from the exponent of factor $c\). Each adjacent pair contributes once, giving the inverse formula. Solving for $x_m,x_{m-1},\ldots,x_1\) and using $\iota_a\mathcal H_a=\Pi_a\) gives the forward formula.

Theorem~\ref{thm:recognition} identifies the source inequalities at every cut with those of the two factors. The common shear thus gives the same ordered tuple of crystal elements in every parenthesization.

For functoriality, first consider two factors. By Lemma~\ref{lem:transport} we can perform the changes of factor charts inside the gluing. The chart bijections carry sink and source charts and their boundary monomials to the corresponding ones. They preserve the degree identity for exactness, so uniqueness carries the partner of $i\) to the partner of $q(i)\), even if the partner is unselected. The greatest exponents at these partners agree on corresponding variables. Thus the bijections transport the forms $H_i\) as well. Formula~\eqref{eq:attachment} now identifies the glued charts, and~\eqref{eq:shear} gives the stated identity. The same argument on monomials identifies the induced field map in factor coordinates with the product of the two field maps.

These constructions respect composition because they act by the factor maps in the common field coordinates. Iteration therefore gives the same isomorphism for every parenthesization. To treat an interval, group it as one factor and take the identity on every factor outside it.
\end{proof}

\begin{corollary}\label{thm:iterated-seed-ranks}
Suppose $C_I\) has finite type and set $r=|I|\). For any of the parenthesizations above, the numbers of mutable and frozen vertices are respectively $\sum_a |U_a|+(m-1)r\) and $\sum_a |F_a|-(m-1)r\). If $E_a\) denotes the original exchange matrix restricted to mutable rows and $E_T\) the corresponding matrix after gluing, then
\[ \operatorname{rank}E_T=\sum_a\operatorname{rank}E_a+(m-1)r . \]
\end{corollary}

\begin{proof}
Each gluing makes $r\) frozen vertices mutable. Since $C_I\) is invertible, Proposition~\ref{prop:grading} gives a rank increase of $r\) over the sum of the two factor ranks.
\end{proof}

In an arbitrary chart, first change the tropical coordinates to those of the reference chart. The iterated shear then gives the ordered tuple of factor tropical points. To recover coordinates in a second chart, apply the inverse shear and change from the reference chart to the second chart.

\subsection{Associativity of the coupled theta basis}
\label{assoc:algebraic-section}

Assume that $C_I\) has finite type. For an interval of factors glued to form $X\), write $K_X\) for its rational function field, $x_i^X\) for its selected frozen variable of color $i\), and $D_i^X\) for its intrinsic raising derivation. Set $b_i^X=D_i^Xx_i^X/x_i^X\). The element $g_X\in N_I^-(K_X)\) of Lemma~\ref{lem:finite-gauge-matrix} depends only on these data and the chosen Chevalley generators. Thus the same element acts on every right factor $Y\). Write $G_X^{(Y)}\) for the automorphism of the product field that fixes $K_X\) and acts on $K_Y\) by $g_X\). We compose field automorphisms from right to left.

Let $T_{X,Y}:K_{X\star Y}\to K_XK_Y\) be the field identification induced by the shear. In these coordinates the binary algebraic tensor factorization map is $G_X^{(Y)}\), so its map into the seed field is $T_{X,Y}^{-1}G_X^{(Y)}\).

\begin{lemma}\label{assoc:gauge-cocycle}
For every binary gluing, we have
\[ T_{X,Y}(g_{X\star Y})=g_Yg_X. \]
Here the field map acts on the coefficients of the group element.
\end{lemma}
\begin{proof}
In factor coordinates the selected raising derivation is $Z_i=D_i^X+D_i^Y-b_i^Xh_i^Y\).
We first compute its logarithmic derivative on the selected frozen variable of the gluing. Write
\[ T_{X,Y}(x_i^{X\star Y})=q_i x_i^Y, \qquad q_i=\prod_{j\in I}(x_j^X)^{\delta_{\sigma_Y(j),i}}, \qquad \epsilon_i=\delta_{\sigma_Y(i),i}. \]
The factor boundary formulas give
\[ D_i^Xq_i=\epsilon_i b_i^Xq_i, \qquad h_i^Yx_i^Y=(\epsilon_i-1)x_i^Y. \]
Consequently $T_{X,Y}(b_i^{X\star Y})=b_i^X+b_i^Y\).

For a factor $A\) write $T^A=g_A^{-1}\) in the height completion used in Lemma~\ref{lem:finite-gauge-matrix}. By~\eqref{eq:negative-recurrence},
\[ D_i^A T^A+[e_i,T^A]=-b_i^A T^A h_i . \]
Each coefficient of $T_\gamma^Y\) has weight $\gamma\) by~\eqref{eq:boundary-coordinates} and~\eqref{eq:negative-coefficients}. Thus $h_i^Y(T^Y)=-[h_i,T^Y]\), with the left side acting on coefficients. Using the product rule we obtain
\[
\begin{aligned}
 Z_i(T^X T^Y)+[e_i,T^X T^Y]
 &=-b_i^X T^X h_i T^Y-b_i^Y T^X T^Y h_i+b_i^X T^X[h_i,T^Y]\\
 &=-(b_i^X+b_i^Y)T^X T^Y h_i .
\end{aligned}
\]
By uniqueness in~\eqref{eq:negative-recurrence} this gives $T_{X,Y}(T^{X\star Y})=T^X T^Y\). Taking inverses proves the lemma.
\end{proof}

For an ordered parenthesization $T\), let $P_T\) be the composite of the isomorphisms of Theorem~\ref{thm:partial-affine-tensor} from the tensor product of the factor upper cluster algebras to the upper cluster algebra of the final seed. It restricts to the corresponding isomorphism of regular middle algebras. All parenthesizations have the same reference seed and field identification $T_{\rm tor}\), by Theorem~\ref{assoc:seed-strict}. For $a<b\), write $G_a^{(b)}\) for the action of $g_a\) on $K_b\), extended by the identity on all other factor fields.

\begin{theorem}\label{whole:algebraic-associators}\label{assoc:coupled-coherence}
For every parenthesization,
\[ T_{\rm tor}P_T =\bigl(G_{m-1}^{(m)}\cdots G_1^{(m)}\bigr) \bigl(G_{m-2}^{(m-1)}\cdots G_1^{(m-1)}\bigr) \cdots G_1^{(2)}. \]
Thus the isomorphism on upper cluster algebras, its restriction to the regular middle algebras and the coupled basis $P_T^{-1}(\vartheta_g)\) are independent of parenthesization. For the isomorphisms in Theorem~\ref{assoc:seed-strict}, we have
\[ L P_T=P'_T (L_1\otimes\cdots\otimes L_m). \]
\end{theorem}
\begin{proof}
For three factors the formula reads
\[ T_{\rm tor}P_{(12)3} =G_2^{(3)}G_1^{(3)}G_1^{(2)} =T_{\rm tor}P_{1(23)}. \]
The first equality uses the cocycle identity of Lemma~\ref{assoc:gauge-cocycle} for the action on the third factor. For the second, equivariance of $P_{2,3}\) lets $g_1\) act diagonally on factors $2,3\) before they are glued. We use the same two steps for an arbitrary last cut.

For an interval $D=[a,b]\), let $T_D\) be its iterated torus identification. Applying Lemma~\ref{assoc:gauge-cocycle} inductively at the cuts gives $T_D(g_D)=g_bg_{b-1}\cdots g_a\).
We prove the operator formula by induction on the number of factors. It is the definition for two factors. Suppose the last cut separates $X=[1,c]\) from $Y=[c+1,m]\), and write $\mathcal G_X=T_XP_X\), $\mathcal G_Y=T_YP_Y\).

The binary comparisons intertwine the full selected finite-type actions. Hence $P_Y\) transports the diagonal negative unipotent action on the original factors of $Y\) to the intrinsic action on its seed algebra. After applying the torus identifications, the last binary substitution therefore gives
\[ T_{\rm tor}P_T =\mathcal G_Y \left[\prod_{b=m,m-1,\ldots,c+1} \bigl(G_c^{(b)}G_{c-1}^{(b)}\cdots G_1^{(b)}\bigr)\right] \mathcal G_X. \]
Each $G_a^{(b)}\) in brackets has coefficients in $K_a\) for $a\le c\) and acts only on $K_b\) for $b>c\). Hence operators in brackets with different second indices commute.

By induction, the operators in $\mathcal G_Y\) occur from left to right in decreasing order of their second index $v\), and then of their first index $u\). For $a\le c\) and $c<u<v<b\), the operator $G_a^{(b)}\) commutes with $G_u^{(v)}\), because each fixes both fields used by the other. We may thus move the product $G_c^{(b)}\cdots G_1^{(b)}\) to the left past all the operators of $\mathcal G_Y\) with second index less than $b\). At a fixed $b\), the operators $G_u^{(b)}\) for $u>c\) remain to the left of those for $u\le c\). This gives the required order for every $b>c\), followed by the induction formula for $\mathcal G_X\).

The formula and the torus identification depend only on the ordered list of factors. Hence all maps $P_T\) agree, as do their inverse images of every theta function of the common reference seed.

For the functoriality assertion, use $q\) to identify the Chevalley generators. In each factor the direct map carries the selected variables and both boundary derivations to their counterparts, as in the proof of Theorem~\ref{assoc:seed-strict}. Thus it carries $b_i=D_i x_i/x_i\) to $b'_{q(i)}\), where $D_i\) here acts in that factor. By uniqueness in Lemma~\ref{lem:finite-gauge-matrix}, it carries the corresponding element of the negative unipotent group to that of the new factor. The product of the field maps therefore intertwines every $G_a^{(b)}\) with its counterpart. The formula for $T_{\rm tor}P_T\) gives the assertion.
\end{proof}

In particular the associators satisfy the pentagon identity. We record how the triangularity of Theorem~\ref{thm:filtered-rsk} behaves under iteration. For a tuple $\mathbf b=(b_1,\ldots,b_m)\) of crystal elements, one from each factor, write $C_{\mathbf b}\) for its coupled function and $\mu_c(\mathbf b)=\sum_{a=1}^c\wt_I^a(b_a)\) for the weight of its first $c\) factors. For one factor the coupled function means the theta function itself.

\begin{corollary}[Triangularity at every cut]\label{cor:cuts}
If the pure tensor indexed by $\mathbf u\) occurs in $C_{\mathbf b}\), then
\[ \mu_m(\mathbf u)=\mu_m(\mathbf b),\qquad \mu_c(\mathbf u)\ge_I\mu_c(\mathbf b)\quad(1\le c<m). \]
For fixed $c<m\) the terms attaining equality at $c\) sum to
$C_{b_1,\ldots,b_c}\otimes C_{b_{c+1},\ldots,b_m}\).
Equality at all cuts singles out the tensor indexed by $\mathbf b\), with coefficient one.
\end{corollary}
\begin{proof}
Parenthesize at $c\). By Theorem~\ref{thm:filtered-rsk}, only the leading tensor has the prescribed right weight, and every other term increases the left weight. Applying the inverse substitution within each interval preserves its total weight. This proves the formula at $c\). Applying it successively to the shorter intervals proves the last assertion.
\end{proof}

\subsection{Crystal commutors in seed coordinates}\label{sym:section}

For the finite-type colors $I\), the factor crystals are disjoint unions of standard highest-weight crystals~\cite[Corollaries~7.5 and~7.7]{FeiTheta}. Let $w_0\) be the longest Weyl group element, and define the \emph{opposition involution} $i\mapsto i^\ast\) by $w_0\alpha_i=-\alpha_{i^\ast}\).

On each highest-weight component, the \emph{Sch\"utzenberger involution} $\xi\) takes the highest vertex to the lowest and satisfies
\begin{equation}\label{sym:reversal-identities}
 \xi r_i=l_{i^\ast}\xi,\qquad
 \xi l_i=r_{i^\ast}\xi,\qquad
 \wt(\xi b)=w_0\wt(b).
\end{equation}
The involution is defined on each component separately, also when highest weights occur with multiplicity~\cite{HeK}.

Choose a tropical change of coordinates $T_i\) to an $i\)-sink chart, and set $a_i=m_i-e_i\) in that chart. Whenever the indicated iterates exist,
\begin{equation}\label{sym:string-translation}
 r_i^n(g)=T_i^{-1}(T_i g+na_i),\qquad
 l_i^n(g)=T_i^{-1}(T_i g-na_i).
\end{equation}
The lengths $\rho_i(g)=(T_i g)_i\) and $\lambda_i(g)=\rho_i(g)+\wt_i(g)\) are integral piecewise-linear functions.

Fix a reduced expression $w_0=s_{i_1}\cdots s_{i_N}\). Starting at $b^{(0)}=b\), apply the maximal raises of Section~\ref{tensor:highest-weight-map} and record their lengths,
\[ A_k=\rho_{i_k}(b^{(k-1)}),\qquad b^{(k)}=r_{i_k}^{A_k}b^{(k-1)}\quad(1\le k\le N). \]
From $h=b^{(N)}\), apply maximal lowering in the same order to obtain $\ell\). Set $d^{(N)}=\ell\), and use the recorded lengths in reverse order.
\begin{equation}\label{sym:reconstruction-pass}
 d^{(k-1)}=r_{i_k^\ast}^{A_k}d^{(k)}
 \qquad(k=N,\ldots,1).
\end{equation}

\begin{proposition}\label{sym:PL-reversal}
The vertices $h,\ell\) are the highest and lowest vertices of the component of $b\), and $d^{(0)}=\xi(b)\). Thus $\xi\) is computed in seed coordinates by at most $3N\) translations of the form~\eqref{sym:string-translation}. The formula is integral, homogeneous, and piecewise linear, and is independent of the reduced expression and the chosen sink charts.
\end{proposition}
\begin{proof}
Maximal raising along a reduced expression of $w_0\) reaches the highest vertex. Maximal lowering along that expression then reaches the lowest~\cite[Section~3.2]{BZTensor}. Undoing the recorded raising steps gives
$b=l_{i_1}^{A_1}\cdots l_{i_N}^{A_N}h\).
Applying~\eqref{sym:reversal-identities} yields exactly the reconstruction~\eqref{sym:reconstruction-pass}. Each of the three passes has $N\) steps, and~\eqref{sym:string-translation} makes every step integral, homogeneous, and piecewise linear. All choices therefore compute the same involution.
\end{proof}

The involution $\xi\) need not equal the crystal Weyl-group action of $w_0\). For example, on the adjoint $A_2\) crystal the latter fixes both zero-weight vertices, whereas $\xi\) interchanges them.

For two crystals $B,C\), the \emph{Henriques--Kamnitzer commutor} is
\begin{equation}\label{pres:hk-commutor}
 \sigma_{B,C}(b\otimes c)
 =\xi_{C\otimes B}\bigl(\xi_C(c)\otimes\xi_B(b)\bigr).
\end{equation}
More generally, to reverse the interval $[p,q]\) we extend~\eqref{pres:hk-commutor} by applying
\[ J_{p,q}(b_p\otimes\cdots\otimes b_q) =\xi_{B_q\otimes\cdots\otimes B_p} \bigl(\xi_{B_q}(b_q)\otimes\cdots\otimes\xi_{B_p}(b_p)\bigr), \]
while leaving the other factors unchanged.

\begin{corollary}\label{sym:cactus}
The commutor is a natural strict crystal isomorphism with
$\sigma_{C,B}\sigma_{B,C}=1\). The interval reversals satisfy
\begin{align*}
 J_{p,q}^2&=1,\\
 J_{p,q}J_{k,l}&=J_{k,l}J_{p,q}
   &&\text{if }[p,q]\cap[k,l]=\varnothing,\\
 J_{p,q}J_{k,l}&=J_{p+q-l,p+q-k}J_{p,q}
   &&\text{if }[k,l]\subseteq[p,q].
\end{align*}
Let $T,T'\) index the gluings in the original order and after reversing $[p,q]\). The map on regular tropical points is $\Phi_{T'}^{-1}J_{p,q}\Phi_T\). It is integral, piecewise linear and independent of the parenthesizations. These maps satisfy the same relations.
\end{corollary}
\begin{proof}
Naturality, strictness, involutivity, and the interval relations follow
from~\cite[Theorem~2, Proposition~3, and Theorem~7]{HeK}, applied to the
highest-weight components in question. Proposition~\ref{sym:PL-reversal}
computes the involutions in seed coordinates. Theorem~\ref{assoc:seed-strict}
makes the shears independent of parenthesization, and the intermediate
shears cancel in compositions of interval reversals.
\end{proof}

We now compare the reversal with multiplication of compatible cluster monomials.

\begin{proposition}\label{prop:reversal-obstruction}
Suppose $I\ne\varnothing\) has finite Cartan type and $p<q\). No fixed sequence of seed mutations followed by a seed isomorphism induces $\Phi_{T'}^{-1}J_{p,q}\Phi_T\) on all regular tropical points. No algebra homomorphism between the two regular middle algebras takes every regular theta function to a nonzero scalar multiple of the theta function prescribed by $J_{p,q}\).
\end{proposition}
\begin{proof}
In factor $q\), take a selected frozen variable and let $y\) be the lowest element of the $I\)-component containing its degree. The maximal lowerings in the proof of Proposition~\ref{thm:finite-gluing-reddening} give a cluster monomial $M\) with $g(M)=y\). The frozen variable has upper length one in its own color, so the component is nontrivial. Thus $\rho_i(y)>0\) for some $i\in I\), while $\lambda_j(y)=0\) for all $j\in I\). In factor $p\), let $x=g(x_{p,\sigma_p(i)})\). Then $\lambda_i(x)=1\), even if $\sigma_p(i)\notin I\).

Choose factor charts with $M\) in the chart of factor $q\). In the resulting glued chart let $U\) be the variable at $\sigma_p(i)\) in factor $p\), and let $V\) be the monomial with the exponents of $M\) in factor $q\) and zero exponents elsewhere. By Theorem~\ref{assoc:seed-strict}, $\Phi_T(g(U))\) has entry $x\) at $p\) and units thereafter. Earlier entries may be nonunits. Since all lower lengths of $y\) vanish, $\Phi_T(g(V))\) has entry $y\) at $q\) and units everywhere else. Linearity of the shear in this chart gives $\Phi_T(g(UV))\) by replacing the unit at $q\) in the first tuple by $y\).

For each of $U,V\) the interval contains a single nonunit entry. Deleting the units identifies the interval component with the component of this entry. The two Sch\"utzenberger involutions in the formula for $J_{p,q}\) therefore cancel on the entry, which moves to the reflected position. All entries outside the interval stay fixed.

We claim that either realization would force $J_{p,q}\Phi_T(g(UV))\) to have $y\) at $p\), $x\) at $q\) and units in between. For mutations, degrees of monomials in a common chart add in every chart. Indeed, at each step the mutable coordinate on which~\eqref{eq:tropical} branches has one weak sign on the starting cluster by row sign coherence as in Section~\ref{sec:joined-reddening}. Frozen degrees have zero mutable part. Relabeling and the shear in the final factor charts are linear. The two image tuples have disjoint sets of nonunit positions, so their sum has the claimed entries.

For an algebra homomorphism the images of $U\) and $V\) multiply to the image of $UV\), a scalar multiple of a single theta function. Pass to the coupled basis. By Corollary~\ref{cor:cuts}, only the product of the two leading tensors can attain the least partial sums of weights at every cut. Since the nonunit positions are disjoint, this product is a single nonzero pure tensor with the claimed entries. The same corollary identifies it, up to scalar, as the leading tensor for the image of $UV\).

On the interval alone this would send $x\otimes y\) to $y\otimes x\), suppressing unit entries. But the string rule gives
\[ \rho_i(x\otimes y)=\rho_i(x)+\rho_i(y)=\rho_i(y\otimes x)+1 . \]
This contradicts strictness of the reversal on the interval.
\end{proof}

\section{Affine splitting and reddening}\label{sec:finiteness}

We return to the hypotheses of Section~\ref{sec:construction}. For a binary gluing $Z=X\star_J Y\), let $D\) be the union of the affine components of $C_J\). We will apply Proposition~\ref{prop:aff-red} to all of $D\) at once. The partner maps preserve each component of $D\) even when they do not preserve $J\).

\subsection{Splitting in affine components}\label{sec:affine-splitting}

\begin{lemma}\label{lem:aff-stable}
Let $I\) be a connected affine component of $C_J\). For either factor $A\), the partner map restricts to a permutation of $I\) preserving the comarks.
\end{lemma}
\begin{proof}
Write $k_i\) for the \emph{comark} at $i\), so the canonical central element is $\mathbf c=\sum_{i\in I}k_i h_i\). It acts by zero in the factor~\cite[Theorems~6.8 and~6.10]{FeiTheta}. For every frozen vertex $j\) of $A\),
\[ 0=\sum_{i\in I}k_i\wt_i(x_{A,j})=\sum_{i\in I}k_i(\delta_{\sigma_A(i),j}-\delta_{ij}). \]
The $k_i\) are positive and the map is injective. Thus $\sigma_A(I)=I\) and $k_{\sigma_A(i)}=k_i\) there.
\end{proof}

A cluster monomial $H\) with $\Phi_J(g(H))=(b,c)\) \emph{splits} if there are monomials $H_X,H_Y\) in one cluster of the gluing such that
\[ H=H_XH_Y,\qquad \Phi_J(g(H_X))=(b,0),\qquad \Phi_J(g(H_Y))=(0,c). \]
We call $H_X,H_Y\) the \emph{pure left and right factors} of the splitting. For a longer list, let $\Phi_T(g(H))=(b_1,\ldots,b_m)\) under the iterated shear of Theorem~\ref{assoc:seed-strict}. A splitting consists of monomials $H_1,\ldots,H_m\) in one cluster such that
\[ H=\prod_{a=1}^m H_a,\qquad \Phi_T(g(H_a))=(0,\ldots,0,b_a,0,\ldots,0), \]
where $b_a\) occupies position $a\).

\begin{theorem}[Simultaneous splitting and reddening]\label{thm:gluing-all}
Suppose a finite ordered list of factors satisfies the hypotheses of Section~\ref{sec:construction} for a common set $J\) of selected colors. Let $D\) be the union of the affine components of $C_J\), and write $x_{f_i}\) for the surviving variable of color $i\) in the last factor. For every parenthesization the following statements hold.
\begin{enumerate}
\item The glued seed admits a reddening sequence. Its principal theta series are Laurent polynomials, and the shear identifies its regular theta crystal in $J\) with the ordered tensor product of the factor crystals in these colors.
\item A single finite word of maximal raises splits every monomial in the surviving frozen variables $x_{f_i}\), $i\in D\). All the pure factors of the raised variables belong to one cluster. The word can be chosen independently of the parenthesization.
\end{enumerate}
\end{theorem}

For two factors, the case $D=\varnothing\) follows from Proposition~\ref{thm:finite-gluing-reddening} and Theorem~\ref{thm:recognition}. On an affine component $I\) the lowest-element argument of Proposition~\ref{thm:finite-gluing-reddening} cannot start. Indeed level zero gives $\sum_{i\in I} k_i\lambda_i=\sum_{i\in I} k_i\rho_i\). If all the lower lengths vanish, all the upper lengths vanish too. Such an element is isolated in the $I\)-crystal, whereas the frozen variable of color $f\in I\) has upper length one in that color.

We use a common word of maximal raises to reach the largest finite weights generated by the frozen variables. Two consequences of the mixed Casimir identity are essential. The first gives a single affine Weyl element for all the variables in one component. The second shows that, at the largest weight, every coefficient is a regular invariant times the corresponding extremal monomial. This divisibility will separate the two factors of each raised monomial. Their pure right factors then give the monomial required by Proposition~\ref{prop:aff-red}. Until we prove reddening, we use only the positive action on $Z\).

We work over $\C\) throughout the proof of Theorem~\ref{thm:gluing-all}. The exchange data determine the mutation pattern, the tropical changes of coordinates and the lengths of maximal raises. Identities between cluster monomials over $\C\) are identities of rational functions over $\mathbb Q\) by the exchange relations. They therefore hold over every field of characteristic zero.

Fix a connected affine component $I\subseteq D\). In each factor $A\), write $\sigma_A\) for the partner map and $k_i\) for the comarks as in Lemma~\ref{lem:aff-stable}.

On $\U(A)\) let $E_i,F_i\) denote the raising and lowering derivations, and let $h_i=[E_i,F_i]\). In the colors of $I\) these operators give an integrable action of the derived affine algebra at level zero~\cite[Theorems~6.8 and~6.10]{FeiTheta}. We use the same notation after adjoining one invertible coefficient for each mutable vertex, with the corresponding unit column in the mutable rows. Lemma~\ref{lem:classical-coefficient-actions} gives the extended action. It still has level zero since the original coroot gradings extend by zero on the new coefficients. All original frozen variables remain polynomial.

\subsection{The loop algebra of an affine component}\label{sec:affine-loop}

Fix a factor $A\) and use only colors of $I\). Through Section~\ref{sec:affine-top} write $p=\sigma_A|_I\) and $x_i=x_{A,i}\). All sums over affine vertices run over $I\).

Let $\am\) be a finite simple complex Lie algebra with pinned diagram automorphism $\theta\) of order $r\), allowing $r=1\). Let $\tc\) be the Cartan subalgebra of the pinning. For a primitive $r\)th root $\omega\) write $\am_j,\tc_j\) for the $\omega^j\)-eigenspaces of $\theta\), with indices taken modulo $r\). The fixed simple algebra $\g=\am_0\) has Cartan subalgebra $\hc=\tc_0\) and Weyl group $W\). We use the loop realization of~\cite[Chapters 6--8]{Kac} and~\cite[\S2.2]{FK}. With $s=t^r\), the centerless loop algebra and its positive subalgebra are
\[ \LL=\bigoplus_{m\in\Z}t^m\am_m,\qquad \nplus=\nil^+_{\rm fin}\oplus\bigoplus_{m>0}t^m\am_m, \]
where $\nil^+_{\rm fin}\) is the positive nilpotent subalgebra of $\g\). Thus a loop satisfies $a(\omega t)=\theta a(t)\). The affine vertex $0\) is the vertex of loop degree one. This specifies the numbering also for $A_{2n}^{(2)}\).

Each $\am_j\) is a nontrivial simple $\g\)-module. The following table gives the highest weight in each nonzero residue class for $r>1\). We use $\vartheta_s\) for the highest short root, taking the positive root itself in rank one~\cite[\S2]{SV}.
\[
\begin{array}{c|c|c|c}
\text{affine type} &\am&\g&\text{highest weight}\\ \hline
 A_{2n-1}^{(2)}&A_{2n-1}&C_n&\vartheta_s\\
 A_{2n}^{(2)}&A_{2n}&B_n&2\vartheta_s\\
 D_{n+1}^{(2)}&D_{n+1}&B_n&\vartheta_s\\
 E_6^{(2)}&E_6&F_4&\vartheta_s\\
 D_4^{(3)}&D_4&G_2&\vartheta_s
\end{array}
\]
Here $B_1=A_1\). A nonzero $\hc\)-weight $\alpha\) of $\am_m\) gives a real root $\alpha+m\delta\), with $\delta\) the null root. Its sign is the sign of $m\) when $m\ne0\), and otherwise the sign of $\alpha\). The possible finite parts are finite roots and, in $A_{2n}^{(2)}\), also doubles of short roots in odd degrees~\cite[Proposition 6.3]{Kac}. We use $\alpha^\vee\) for the coroot of a finite part, with $(2\gamma)^\vee=\gamma^\vee/2\). The zero weight space of $\am_m\) is $\tc_m\). Indeed the sum of the ambient fundamental coweights is fixed and regular in $\am\).

Write $e_i,f_i,h_i\) for the affine simple generators, $\Lambda_i\) for the fundamental weights and $\mathbf c=\sum_i k_i h_i\) for the canonical central element. Write $\kappa=(\, ,\, )_{\am}/r\), with the ambient form normalized by square length two for long roots. The central cocycle is $\res\kappa(a'(t),b(t))\,dt\), using the coefficient of $t^{-1}\). To check the scale, let $\vartheta\) be the highest weight of $\am_1\). The finite part of $h_0\) is $-\vartheta^\vee\), so the ambient pairing of the two root vectors defining $e_0,f_0\) is $2/(\vartheta,\vartheta)_{\am}\), using the induced form on weights. For the folds other than $A_{2n}^{(2)}\) $(\vartheta,\vartheta)_{\am}=2/r\) and $k_0=1\). In $A_{2n}^{(2)}\) the weight $2\vartheta_s\) has ambient square length two and $k_0=2\). This gives central coefficient $1/k_0\) in $h_0\) in every case, including $r=1\).

For the full affine algebra let $\mathbf d=t\partial_t\) be the degree derivation and choose $\Lambda_i(\mathbf d)=0\). The invariant form pairs $t^m u\) with $t^n v\) by $\delta_{m+n,0}\kappa(u,v)\). The vectors $\mathbf c,\mathbf d\) are isotropic, orthogonal to the currents, and satisfy $(\mathbf c,\mathbf d)=1\). Thus $(\delta,\Lambda_i)=\Lambda_i(\mathbf c)=k_i\). We use $(\, ,\, )\) also for the induced form on affine weights.

A bar on an affine weight denotes restriction to $\hc\). For $\lambda\in\hc\) write $\lambda^\flat=\kappa(\lambda,-)|_{\hc}\).

Allow $A\) to carry the unit columns of Section~\ref{sec:affine-splitting}. At level zero the action factors through $\LL\). Write $E_\xi\) for the derivation associated to $\xi\in\LL\), also on $K=\Frac\U(A)\), and let $L\subseteq K\) be the field of elements killed by every $E_\xi\). Thus $L\U(A)\), the $L\)-span of $\U(A)\) inside $K\), is a module over $\LL_L=L\otimes_{\C}\LL\).

\begin{lemma}\label{lem:aff-loop}
There is a polynomial $q\in L[s]\) with $q(0)\ne0\) such that $q(s)\LL_L\) annihilates $L\U(A)\). For every $v\in L\U(A)\), the $L\)-span of $U(\LL)v\) is finite dimensional and equals the $L\)-span of $U(\nplus)v\).
\end{lemma}
\begin{proof}
Set $R=K[s,s^{-1}]\). Consider the $K\)-linear map
\[ \LL_K=K\otimes_{\C}\LL=\bigoplus_{0\le j<r} R t^j\am_j\longrightarrow\Der_{\C}K,\qquad b\otimes\xi\longmapsto b E_\xi . \]
Its kernel $S\) has finite codimension because $K\) has finite transcendence degree. The map need not respect brackets, since derivations can differentiate the coefficients in $K\). Nevertheless $S\) is a Lie subalgebra. In the commutator of two sums of derivations representing elements of $S\), each sum annihilates every coefficient of the other. The terms that remain are precisely the image of their bracket in $\LL_K\).

The subspace $B_0=\{u\in R:u t^j\am_j\subseteq S,\ 0\le j<r\}\) has finite codimension, as the defining conditions can be tested on bases of the $\am_j\). It is closed under multiplication since $[\am_0,\am_j]=\am_j\) for all $j\). Hence $B_0\) acts by multiplication on $R/B_0\). The kernel $\mathfrak d=\{u\in R:uR\subseteq B_0\}\) is a nonzero ideal of $R\), since $B_0\) is infinite dimensional and $\operatorname{End}_K(R/B_0)\) is finite dimensional.

Write $\mathfrak d=(q)\) with $q=\sum_{a=0}^d q_a s^a\) monic and $q(0)\ne0\). By construction $q\LL_K\subseteq S\). For $\eta,\xi\in\LL\) we have
\[ 0=\Bigl[E_\eta,\sum_a q_a E_{s^a\xi}\Bigr]=\sum_a E_\eta(q_a)E_{s^a\xi}+\sum_a q_a E_{s^a[\eta,\xi]} . \]
The last sum vanishes. Since $\xi\) was arbitrary, $\sum_a E_\eta(q_a)s^a\) belongs to $\mathfrak d\). It has degree less than $d\), and $q(0)\ne0\) implies $qR\cap K[s]=qK[s]\). The polynomial is therefore zero. This proves $q\in L[s]\).

The action on $L\U(A)\) now factors through the finite-dimensional Lie algebra $\LL_L/q\LL_L\). Each mode $t^m\am_m\) contains a real-root vector. By irreducibility its conjugates under the finite simple root groups span that mode. A real-root vector acts locally nilpotently by integrability and Weyl conjugacy, and so do its conjugates since the root groups act on $L\U(A)\) by $L\)-linear automorphisms. Choose a basis of the quotient among their images. In ordered Poincar\'e--Birkhoff--Witt monomials acting on $v\), only finitely many exponents of the last basis element contribute. For each resulting vector the same holds for the preceding basis element, and induction gives finite dimensionality. Finally $s^{-1}\) is a polynomial in $s\) modulo $q\). Thus any mode $t^m u\) can be written as $s^{-N}t^{m+rN}u\) with $m+rN>0\) and then expressed in the quotient by positive modes.
\end{proof}

\subsection{Simultaneous extremal weights}\label{sec:affine-top}

Apply Section~\ref{sec:boundary-coordinates} to $A\) in the colors of $I\). For $f\in I\) abbreviate $V_{\Lambda_f},v_{\Lambda_f},Y_{\Lambda_f}\) to $V_f,v_f,Y_f\). Write $\Waf\) for the affine Weyl group and $\dot w\) for a representative of $w\in\Waf\). The coordinates of $Y_f\) span $U(\nplus)x_f\) by~\eqref{eq:boundary-coordinates}. If $j=p^{-1}f\), a coordinate at affine weight $\zeta\) has finite weight
\[ \wt(x_f)+\bar\Lambda_f-\bar\zeta=\bar\Lambda_j-\bar\zeta \]
since each $E_i\) raises finite weight by $\bar\alpha_i\).

Let $\xi\) be a real linear functional on finite weights, nonzero on every finite root. By Lemma~\ref{lem:aff-loop}, $L U(\nplus)x_f\) is finite dimensional over $L\). As $L\) has weight zero, the formula above shows that the restrictions to $\hc\) of the weights occurring in $Y_f\) form a finite set. Among those minimizing $\xi\), choose one and then take the largest loop degree over it. This degree exists since all degrees in $V_f\) are nonpositive integers. Denote the resulting affine weight by $\zeta_f\). The coefficients there maximize $\xi\) on the weights of $U(\nplus)x_f\).

\begin{lemma}\label{lem:aff-common}
For every $f\) the minimizing finite weight is unique and depends only on the chamber of $\xi\). There is a single $w\in\Waf\) with $\zeta_f=w\Lambda_f\) for all $f\).
\end{lemma}
\begin{proof}
For $f,a\in I\) make the choices independently, even when $f=a\). Project the mixed Casimir identity~\eqref{eq:aff-casimir} for $Y_f\otimes Y_a\) to $(\zeta_f,\zeta_a)\). A real-root term would require a smaller value of $\xi\) in one of the two factors, since $\xi\) is nonzero on the finite part of every real root. An imaginary-root term would require a larger loop degree over the same finite weight in one factor. Only the Cartan term remains. Cancelling the nonzero tensor of the two chosen components gives
\[ (\zeta_f,\zeta_a)=(\Lambda_f,\Lambda_a). \]
For two choices in the same module this shows that their difference has squared norm zero. At level zero the squared norm is that of the finite part, where the form is positive definite. This proves uniqueness. The minimizing weight is locally constant on the open chamber since the set is finite, hence constant throughout.

Set $\zeta=\sum_f\zeta_f\) and $\Lambda=\sum_f\Lambda_f\). Whenever the current sum pairs negatively with a simple coroot, reflect all its summands together in the corresponding root. Integrability preserves each weight set, and the height of the difference from $\Lambda\) strictly decreases. Write $w^{-1}\zeta\) for the resulting dominant sum. It has the same squared norm as $\Lambda\) by the pairwise identities. Thus $\Lambda-w^{-1}\zeta\) is a nonnegative sum of simple roots orthogonal to the strictly dominant weight $\Lambda+w^{-1}\zeta\). It vanishes. Each difference $\Lambda_f-w^{-1}\zeta_f\) is itself a nonnegative sum of simple roots, so they all vanish.
\end{proof}

\subsubsection*{Coefficients at an extremal finite weight}

Keep the chamber fixed. Let $Y_f^*\) be the part of $Y_f\) with finite weight $\overline{w\Lambda_f}\) and let $\eta_f=\bar\Lambda_{p^{-1}f}-\overline{w\Lambda_f}\) be the weight of its coefficients. Its term of largest loop degree lies on the one-dimensional extremal line. Write that term as $x_f^*\dot w v_f\), where $0\ne x_f^*\in\U(A)\) by~\eqref{eq:boundary-coordinates}. Thus
\[ Y_f^*=x_f^*\sum_{n\ge0}z_{f,n},\qquad z_{f,0}=\dot w v_f,\qquad z_{f,n}\in V_f[w\Lambda_f-n\delta]\otimes_{\C}K . \]

\begin{lemma}\label{lem:aff-imaginary}
There is a single weight $\eta\in\hc^*\) such that $\eta_f=k_f\eta\) for every $f\). The weight space of $U(\nplus)x_f\) at $\eta_f\) is contained in $x_f^*(L\cap\U(A))\).
\end{lemma}
\begin{proof}
Fix one index $a\in I\). For each $m>0\) choose dual bases $u_{-m,b},u_m^b\) of the root spaces of weights $-m\delta,m\delta\) for the invariant form. Since the weight space at $w\Lambda_a\) is one-dimensional, we can define $c_{m,b}\in K\) and a negative imaginary mode $\mathsf H_{-m}\) by
\[ u_m^b z_{a,m}=c_{m,b}z_{a,0},\qquad \mathsf H_{-m}=k_a^{-1}\sum_b c_{m,b}u_{-m,b}. \]
Project~\eqref{eq:aff-casimir} for $Y_f\otimes Y_a\) to $(w\Lambda_f-n\delta,w\Lambda_a)\). Again no real-root term contributes. The Cartan term differs from the eigenvalue by $-n(\delta,w\Lambda_a)=-nk_a\). An imaginary-root term must raise the second factor by $m\delta\), where $1\le m\le n\), and lower the first by the same amount. Cancelling $x_f^*x_a^*\) and the second vector $z_{a,0}\), then dividing by $k_a\), gives
\begin{equation}\label{eq:aff-imaginary}
 n z_{f,n}=\sum_{m=1}^n \mathsf H_{-m} z_{f,n-m} .
\end{equation}

Take $H=t^d h\) with $d>0\) and $h\in\tc_d\) over $\C\), and write $\mathsf H_{-m}=t^{-m}v_{-m}\). The loop cocycle gives
\[ [H,\mathsf H_{-m}]=\delta_{dm}d a_H\mathbf c,\qquad a_H=\kappa(h,v_{-d}). \]
Since $w\) fixes $d\delta\), $H\) kills $\dot w v_f\). We claim $H z_{f,n}=k_f a_H z_{f,n-d}\), with negative indices zero. For $n<d\) this follows by induction from~\eqref{eq:aff-imaginary}. For $n\ge d\), apply $H\) to the same recurrence and use induction to obtain
\[ n H z_{f,n}=k_f a_H\Bigl(\sum_{m=1}^{n-d}\mathsf H_{-m}z_{f,n-d-m}+d z_{f,n-d}\Bigr)=n k_f a_H z_{f,n-d}. \]
Thus $H Y_f^*=k_f a_H Y_f^*\). As $H\) has finite weight zero, projecting~\eqref{eq:boundary-action} to this finite weight and taking the leading term gives
\[ E_H x_f^*=-k_f a_H x_f^* . \]

We next show that $a_H\) is a regular invariant for each single mode $H=t^d h\) over $\C\). The operator $E_H\) acts on coefficients and hence commutes with the constant operator $H\) on $V_f\). Iterating~\eqref{eq:boundary-action} gives $E_H^nY_f^*=(-H)^nY_f^*\). On the module factor $H\) acts $K\)-linearly. Thus $H^nY_f^*=(k_f a_H)^nY_f^*\) even before we know that $E_H a_H=0\). Taking the leading term gives
\[ E_H^n x_f^*=(-k_f a_H)^n x_f^* \qquad(n\ge0). \]
All these derivatives lie in a finite-dimensional $L\)-space by Lemma~\ref{lem:aff-loop}. Since $x_f^*\ne0\), a linear dependence makes $a_H\) algebraic over $L\). Applying each loop derivation to its separable minimal polynomial shows that $a_H\in L\).

Moreover $E_H\) is a Lie polynomial in the raising derivations, so $E_H^n x_f^*\in\U(A)\) for every $n\). If $a_H\ne0\), the order $v\) at any prime divisor of any chart ring satisfies $v(x_f^*)+n v(a_H)\ge0\) for all $n\). Thus $v(a_H)\ge0\), including at the polynomial frozen variables. Each chart ring is a localization of a polynomial ring, whence $a_H\in\U(A)\).

Extend $H\mapsto a_H\) by $L\)-linearity to sums of positive imaginary modes. For $h\in\hc\), take $H=(q(s)-q(0))h\) with $q\) as in Lemma~\ref{lem:aff-loop}. Then $E_H=-q(0)E_h\) on $L\U(A)\), so $\eta_f(h)=k_f a_H/q(0)\). This proves the proportionality.

The perfect pairings of $\tc_m\) with $\tc_{-m}\) recover all coordinates of the $\mathsf H_{-m}\) from these scalars. By~\eqref{eq:aff-imaginary} every coefficient of $Y_f^*\) lies in $x_f^*(L\cap\U(A))\). These coefficients span the required weight space by~\eqref{eq:boundary-coordinates}.
\end{proof}

\subsubsection*{The common Weyl element}

Use the dominance order on finite weights, so that $\eta\le\nu\) means that $\nu-\eta\) is a nonnegative integral sum of finite simple roots. Let $\mathcal C\) be the open chamber of functionals strictly positive on the finite simple roots. For $\xi\in\mathcal C\), define $\mu_A\) by $\mu_A^\flat=\eta\) in Lemma~\ref{lem:aff-imaginary}. Then $k_f\mu_A^\flat\) is the largest finite weight of $U(\nplus)x_f\). Indeed it maximizes every functional in $\mathcal C\) by Lemma~\ref{lem:aff-common}, and differences of coefficient weights lie in the finite root lattice.

The weight set is $W\)-invariant since passing to the $L\)-span preserves it and that span is an integrable loop module by Lemma~\ref{lem:aff-loop}. In particular $\mu_A\) is dominant. For $\sigma\in W\) write $w_A(\sigma)\) for the element of Lemma~\ref{lem:aff-common} in the chamber $\sigma\mathcal C\). It is unique since $\sum_f\Lambda_f\) is strictly dominant. The maximizing coefficient weights in that chamber are $k_f\sigma\mu_A^\flat\).

Write an affine weight as $(\gamma,l,n)\) for its finite part, level and value on $\mathbf d\). For a real finite Cartan vector $\nu\), define the isometry
\[ \Tr_\nu(\gamma,l,n)=\bigl(\gamma-l\nu^\flat,l,n+\gamma(\nu)-l\kappa(\nu,\nu)/2\bigr). \]
It fixes $\delta\) and takes $\alpha+m\delta\) to $\alpha+(m+\alpha(\nu))\delta\) for a finite root part $\alpha\). We call an action on the real roots \emph{length zero} if it permutes the positive real roots.

\begin{proposition}\label{lem:aff-normal}
The vector $\mu_A\) is a dominant coweight of the finite root system. There is an isometry $\pi_A\) of affine weight space fixing $\delta\), with length-zero action on the real roots and permutation $p^{-1}\) on the affine nodes, such that
\[ w_A(\sigma)=\Tr_{\sigma\mu_A}\pi_A\qquad(\sigma\in W). \]
\end{proposition}
\begin{proof}
Take $\nu=\sigma\mu_A\) and $\pi=\Tr_{-\nu}w_A(\sigma)\). The formula for the maximizing weights gives
\[ \overline{w_A(\sigma)\Lambda_f}=\bar\Lambda_{p^{-1}f}-k_f\nu^\flat,\qquad \pi\Lambda_f\equiv\Lambda_{p^{-1}f}\pmod{\mathbb R\delta}. \]
Since $\pi\) is an isometry, the congruence determines $\pi\Lambda_f\) uniquely. Indeed adding $b\delta\) to $\Lambda_{p^{-1}f}\) changes its squared norm by $2bk_f\). As the $\Lambda_f\) together with $\delta\) form a basis, $\pi\) is independent of the chamber. Denote it by $\pi_A\).

The dual action preserves the derived Cartan, the kernel of $\delta\). Evaluating $\pi_A\Lambda_f\) on $\pi_A h_i\) for every $f\) gives $\pi_A h_i=h_{p^{-1}i}\). The root--coroot relation and isometry give $\pi_A\alpha_i=\alpha_{p^{-1}i}\). Thus $\pi_A\) conjugates simple reflections to simple reflections and permutes the positive real roots. The translation $\Tr_{\mu_A}=w_A(1)\pi_A^{-1}\) therefore preserves the real roots. Applying it to the finite simple roots gives $\alpha_i(\mu_A)\in\Z\) for $i\ne0\), proving the coweight assertion.
\end{proof}

Write $\affref_i\) for the simple affine reflections. For a reduced expression $w=\affref_{i_m}\cdots \affref_{i_1}\) we call the following sequence of divided powers the \emph{extremal word} at color $f\). In order $a=1,\ldots,m\) use $E_{i_a}^{(l_a)}\), where
\begin{equation}\label{eq:aff-length}
 l_a=\langle \affref_{i_{a-1}}\cdots \affref_{i_1}\Lambda_f,h_{i_a}\rangle\ge0.
\end{equation}
For each prefix, the corresponding divided powers of the $f_i\) take $v_f\) to a nonzero vector on the extremal line for that prefix. Before step $a\) the vector is highest in color $i_a\) by reducedness, so $f_{i_a}^{(l_a+1)}\) kills it. By~\eqref{eq:boundary-coordinates} and nondegeneracy on each extremal line, the coefficient at $w\Lambda_f\) is proportional to the result of the extremal word on $x_f\), and increasing any one order kills the corresponding prefix. Thus if the word is nonzero, every step, including one of order zero, is maximal.

\begin{proposition}\label{prop:aff-top}
The finite weights of $U(\nplus)x_f\) are bounded above by $k_f\mu_A^\flat\). For every $\sigma\in W\) the extremal word of $w_A(\sigma)\) on $x_f\) gives a cluster monomial of weight $k_f\sigma\mu_A^\flat\). Every nonzero vector of that weight in $L U(\nplus)x_f\) is at an end of every real-root string. At zero coroot pairing both root operators kill it.

Let $x\) be the monomial for $\sigma=1\). Every element of $U(\nplus)x_f\) of weight $k_f\mu_A^\flat\) is of the form $b x\) with $b\in L\cap\U(A)\).
\end{proposition}
\begin{proof}
The coefficient at $w_A(\sigma)\Lambda_f\) is nonzero by construction. The extremal word therefore consists of maximal raises and gives a cluster monomial by~\cite[Theorem~11.3]{FeiTheta}. At the dominant maximum no step with positive finite root part is possible. At zero coroot pairing, reflection in the finite root fixes the weight, so $W\)-invariance excludes the opposite step as well. This applies also to a doubled short root, which induces the same reflection as the short root. Transport by $W\) gives the string assertion in every chamber. Finally $x\) is a nonzero complex multiple of $x_f^*\) for the dominant chamber. Lemma~\ref{lem:aff-imaginary} gives the asserted divisibility.
\end{proof}

The coweight $\mu_A\) is unchanged by the unit column extension of Section~\ref{sec:affine-splitting}. Indeed for each affine Weyl element the survival of its extremal word is tested step by step by equality of the actual maximal lengths with~\eqref{eq:aff-length}. These lengths agree before and after extension by the specialization argument preceding Lemma~\ref{lem:aff-links}. Applying Proposition~\ref{prop:aff-top} in both directions gives the same largest weight.

\begin{example}[The smallest twisted type]\label{ex:aff-small}
For $A_2^{(2)}\) take $\am=\mathfrak{sl}_3\) and $H=\operatorname{diag}(1,0,-1)\). Write $\epsilon(H)=1\) for the positive finite root, so $\alpha_1=\epsilon\), $\alpha_0=\delta-2\epsilon\), $\bar h_1=2H\) and $\bar h_0=-H\). Here $(k_0,k_1)=(2,1)\) and $H^\flat=\epsilon\), since $\kappa\) is half the trace form. By Proposition~\ref{lem:aff-normal}, $\mu_A=mH\) with $m=\epsilon(\mu_A)\in\Z_{\ge0}\). The two comarks force the partner permutation to be trivial. On roots, $\Tr_H=\affref_1\affref_0\), as both take $\epsilon\) to $\epsilon+\delta\) and fix $\delta\). The common word is therefore $m\) repetitions of colors $0,1\), in that order. With $m=1\), the two orders in~\eqref{eq:aff-length} are $(1,4)\) on $x_0\) and $(0,1)\) on $x_1\), giving the largest weights $2\epsilon\) and $\epsilon\), respectively.
\end{example}

\subsection{A simultaneous word of maximal raises}\label{sec:affine-word}

Return to $Z=X\star_J Y\), keeping the affine component $I\) fixed. We use only the assertions of Theorem~\ref{thm:recognition} that precede reddening of $Z\). For a surviving variable $F\) of color $f\in I\), write
\[ j=\sigma_Y^{-1}(f),\qquad k=\sigma_X^{-1}(j),\qquad c=x_{Y,f},\qquad u=x_{X,j}. \]
Both $j\) and $k\) lie in $I\). In factor coordinates $F=uc\), and $\Phi_J(g(F))=(g(u),g(c))\). The glued weight is the sum of the two coroot weights. On a crystal element $b\otimes d\) a maximal raise in color $i\) takes $[\rho_i(b)-\lambda_i(d)]_+\) steps on the left followed by all $\rho_i(d)\) steps on the right.

Write $\lambda=\mu_X\), $\mu=\mu_Y\), and let $\tau\) be the action of $w_X(1)\) on level-zero weights modulo $\delta\). It lies in $W\), since $\affref_0\) induces the finite reflection in $\vartheta\), also when $\vartheta\) is a doubled root. The finite part of $\pi_X\) is likewise $\tau\) since translations fix level-zero weights modulo $\delta\). The colors $f,j,k\) have the same comark $k_f\).

\begin{lemma}\label{lem:aff-path}
A single word of maximal raises on $Z\) takes every such $F\) to a cluster monomial $H\) of weight $k_f(\lambda+\mu)^\flat\) with $\Phi_J(g(H))=(g(x),g(y))\). Here $x\) is the cluster monomial obtained by applying the extremal word of $w_X(1)\) to $u\), and $y\) is a cluster monomial of weight $k_f\mu^\flat\) obtained from $c\) by maximal raises. The common word is a reduced expression of $\Tr_{\lambda+\mu}\pi_X\pi_Y\).
\end{lemma}
\begin{proof}
Use a reduced word of $w_Y(\tau^{-1})\), then one of $w_X(1)\), acting from right to left in
\[ w_X(1)w_Y(\tau^{-1})=\Tr_{\lambda+\mu}\pi_X\pi_Y. \]
Indeed $\pi_X\Tr_{\tau^{-1}\mu}\pi_X^{-1}=\Tr_\mu\). The two sides agree on real roots by the translation formula, and an isometry fixing every simple root is the identity. To see the latter, it fixes all simple coroots and $\delta\), so the norm argument in Proposition~\ref{lem:aff-normal} applies.

For reducedness we count the positive real roots sent to negative ones. A length-zero factor on either side preserves the count. Conjugation by $\pi_X\) therefore gives the same count for $\Tr_{\tau^{-1}\mu}\) as for $\Tr_\mu\). For every real root the degree shifts under $\Tr_\lambda\) and $\Tr_\mu\) have the same weak sign by dominance. A positive root inverted by $\Tr_\mu\) stays negative under $\Tr_\lambda\), and the preimage under $\Tr_\mu\) of every positive root inverted by $\Tr_\lambda\) is positive. Thus the inversion counts add, including for roots with doubled finite part. Since the length of an affine Weyl element equals its inversion count, our expression is reduced.

During the first word the right entry follows its extremal word by Proposition~\ref{prop:aff-top}. Before each step of color $i\), its lower length is $\delta_{ij}\). Indeed its upper length is~\eqref{eq:aff-length}, and its weight is $\Lambda_j\) minus the current translate of $\Lambda_f\) modulo $\delta\). This lower length is exactly the upper length of $u\), so the left entry stays fixed.

For a step of color $i\) in the second word, write $w_X(1)=v\affref_i v'\), where $v'\) comprises the preceding steps. Reducedness gives $\beta=v\alpha_i>0\) and $w_X(1)^{-1}\beta<0\). Write $\beta=\alpha+m\delta\) with $m\ge0\). Since $\pi_X\) preserves positive roots, $\Tr_{-\lambda}\beta\) is negative. If $\alpha(\lambda)\le0\), its degree $m-\alpha(\lambda)\) is nonnegative. Equality would force $m=0\) and hence $\alpha>0\), again contradicting negativity. Thus $\alpha(\lambda)>0\). Hence $\alpha\) is a positive finite root or twice one, and $\alpha(\mu)\ge0\).

The right entry starts this word at weight $k_f\tau^{-1}\mu^\flat\). Suppose it has followed the reflections in $v'\). Its current weight $\chi\) then satisfies $v\affref_i\chi=k_f\mu^\flat\) modulo $\delta\), since $w_X(1)\) has finite part $\tau\). Transporting the coroot gives
\[ \langle\chi,h_i\rangle=-k_f\langle\mu^\flat,\alpha^\vee\rangle\le0 . \]
The monomial representing the current right entry belongs to $U(\nplus)c\), and its weight is a $W\)-translate of the maximum. By Proposition~\ref{prop:aff-top} and rank-one integrability, the lower length is zero and the upper length is $-\langle\chi,h_i\rangle\). Thus the right entry follows the next reflection, proving the induction, and the left entry makes its full maximal raise at every step.

Before each step the lower length of the tensor is $\delta_{ik}\) by the tensor rule $\lambda_i(x')+[\lambda_i(y')-\rho_i(x')]_+\) on the current entries $x',y'\). Consequently these are precisely the extremal orders~\eqref{eq:aff-length} on $F\), using the shift $\Lambda_k\). This proves the claims for all $f\).
\end{proof}

\subsection{Divisibility at the largest weight}\label{sec:affine-divisibility}

In a paired chart containing $x\) on the left, we also write $x\) for the same monomial in the gluing. It represents $g(x)\otimes 1\), where $g(x)\) is taken in $X\). To show that $x\) divides $H\) in a common cluster, we first prove that $H/x\) belongs to every paired chart ring. Nilpotence under the raising derivations will then give regularity on the whole gluing by Lemma~\ref{lem:exchange-divisor}.

Use the coefficient extensions of Lemma~\ref{lem:joined-coefficient-extension}. Each factor has one invertible coefficient with a unit column at each mutable vertex. In the gluing the entries of these columns at $s_i\) vanish in paired $i\)-sink charts. The additional invertible variables $z_i\), one for every $i\in J\), have weight zero and unit columns at $s_i\). These columns stay fixed under mutations inside either factor. The extended gluing has full mutable row rank.

For a right chart variable $y_v\), write $a_v=\prod_{j\in J}x_{X,j}^{H_j(e_v)}\), so the corresponding variable of the gluing is $a_v y_v\). Give $H_j\) value zero on the auxiliary coordinates. In paired $i\)-sinks for $i\in J\), write $c_i=x_{Y,i}\), so $x_{f_i}=a_i c_i\). Here $a_i=x_{X,\sigma_Y^{-1}(i)}\) if $i\in\sigma_Y(J)\), and $a_i=1\) otherwise. The exchange at $s_i\), whose variable is $x_{X,i}\), is
\begin{equation}\label{eq:aff-scaled}
 x_{X,i}x_{s_i}'=M_i^X x_{f_i}+z_i\widetilde M_i^Y,\qquad
 \widetilde M_i^Y=x_{X,i} a_i M_i^Y .
\end{equation}
Here $\widetilde M_i^Y\) is the monomial in the right mutable variables of the glued chart with the exponents of $M_i^Y\). The second equality follows from $\lambda_j(M_i^Y)=\delta_{ij}+\delta_{\sigma_Y(j),i}\) by Lemma~\ref{lem:charts} and~\eqref{eq:mixed}. In particular $z_i\) multiplies the term independent of $x_{f_i}\).

Use $H,x\) also for the maximal divided derivatives on the lifts of $F,u\). They are the corresponding lifted monomials up to invertible auxiliary monomials. With the extra column $z_i\), the formula of Proposition~\ref{prop:classical-joined-action} for a surviving color $i\in J\) becomes
\[ Z_i=E_i^X+z_i E_i^Y-\beta_i h_i^Y,\qquad \beta_i=E_i^X(x_{X,i})/x_{X,i}. \]
Indeed the right side takes $x_{X,i}\) to $M_i^X\), and takes $a_v y_v\) to $a_v(z_i E_i^Y y_v+\beta_i\rho_i(y_v)y_v)\), since $H_i(e_v)-\wt_i(y_v)=\rho_i(y_v)\). Thus it sends $x_{f_i}\) to $x_{s_i}'\), kills all the other right chart variables and kills $x_{s_i}'\) by~\eqref{eq:aff-scaled}. It kills the remaining variables of the mutated chart. This verifies the formula with the new columns.

\begin{proposition}\label{prop:aff-div}
The finite weights obtained from $F\) by the positive action in $I\) are bounded above by $k_f(\lambda+\mu)^\flat\). The quotient $H/x\) belongs to every paired chart ring. For every $i\in J\) a sufficiently high power of $Z_i\) kills this quotient.
\end{proposition}
\begin{proof}
We first work in the colors of $I\). The variables $z_\ell\) with $\ell\notin I\) do not occur in $F,x\) or in these operators. Let $K_X=\Frac\U(X)\). We have $F=uc\), where $u=x_{X,j}\), $c=x_{Y,f}\) and $j=\sigma_Y^{-1}(f)\). Since $u,c,x\) are independent of the $z_i\) and the derivations $Z_i\) are polynomial in them, $H\) and $H/x\) belong to
\[ \bigl(K_X\otimes_{\C}\U(Y)\bigr)[z_i:i\in I]. \]

\emph{A triangular calculation.}
Take $T_\gamma\) from~\eqref{eq:negative-coefficients} for $X\) with its added coefficients and color set $I\). Its coefficients lie in $\mathscr R_X=\U(X)[x_{X,i}^{-1}:i\in I]\) and have finite weight $\bar\gamma\) by~\eqref{eq:boundary-coordinates}. Let $T_\gamma\) act by multiplication on the left coefficients and by the negative generators on $\U(Y)\). This preserves total finite weight. Identify $\gamma=\sum_i n_i\alpha_i\) with $(n_i)_{i\in I}\), and write $\varepsilon_i\) for the corresponding unit vector. For a polynomial $P=\sum_b z^bP_b\) in the above ring and any $a\in\Z^I\), set
\[ \mathcal C_a(P)=\sum_{\gamma\in Q_+}T_\gamma P_{a+\gamma}, \]
where absent coefficients are zero. Each sum is finite. We claim
\begin{equation}\label{eq:aff-diag}
 \mathcal C_a(Z_iP)=E_i^X\mathcal C_a(P)+E_i^Y\mathcal C_{a-\varepsilon_i}(P).
\end{equation}
Indeed, subtracting the left side from the right gives
\[ \sum_{\gamma\in Q_+}(E_i^X T_\gamma+\beta_i T_\gamma h_i)P_{a+\gamma} +\sum_{\delta\in Q_+}[e_i,T_\delta]P_{a+\delta-\varepsilon_i}, \]
where the Lie algebra acts on the right. The commutators with $\delta_i=0\) vanish since the words omit $f_i\). Reindexing the remaining terms by $\delta=\gamma+\alpha_i\) gives zero by~\eqref{eq:negative-recurrence}.

Since $T_0=1\), the difference $\mathcal C_a(P)-P_a\) uses only coefficients of strictly larger total degree. Descending induction for $a\ge0\) shows that if all $\mathcal C_a(P)\) vanish, then $P=0\). If all $\mathcal C_a(P)\) belong to $\mathscr R_X\otimes_{\C}\U(Y)\), the same induction shows that every $P_a\) belongs to this ring, since each $T_\gamma\) preserves it.

\emph{The two weight bounds.}
The lower $i\)-length of $c\) in the extended factor is $\delta_{ij}\). Indeed, on a weight vector in an integrable $\mathfrak{sl}_2\)-module the lower length equals the upper length plus the coroot weight, as one sees by decomposing its finite-dimensional cyclic module into simple strings. Here the upper length is $\delta_{if}\) and the coroot weight is $\delta_{ij}-\delta_{if}\). Thus $(F_i^Y)^{1+\delta_{ij}}c=0\). The highest-weight presentation gives a map of $\nil^-\)-modules $\psi:V_j\to\U(Y)\) sending $v_j\) to $c\). For $\gamma\in Q_+\), equation~\eqref{eq:negative-coefficients} gives
\[ \mathcal C_{-\gamma}(F)=uT_\gamma c =(1\otimes\psi)\bigl((Y_j^X)_\gamma\bigr)\in U(\nplus)u\otimes_{\C}U(\nil^-)c . \]
Here $(Y_j^X)_\gamma\) denotes the component of weight $\Lambda_j-\gamma\), with coefficients written first. The other indices give zero. This explains the use of indices in all of $\Z^I\) in~\eqref{eq:aff-diag}.

Let $C_Y(c)=U(\LL)c\) over $\C\) and let $L_X,L_Y\) be the two fields of loop constants. By Lemma~\ref{lem:aff-loop}, $L_Y C_Y(c)=L_Y U(\nplus)c\). The two complex spaces therefore have the same finite set of weights, since $L_Y\) has weight zero. Iterating~\eqref{eq:aff-diag} shows that for every word $D\) in the $Z_i\) with $i\in I\),
\[ \mathcal C_a(DF)\in U(\nplus)u\otimes_{\C} C_Y(c)\qquad(a\in\Z^I). \]
By Proposition~\ref{prop:aff-top} the two weights are bounded above by $k_f\lambda^\flat\) and $k_f\mu^\flat\), respectively. Since the $\mathcal C_a\) preserve total finite weight and detect vanishing, this proves the bound for $DF\). It descends to the original gluing by specialization.

\emph{Division at the largest weight.}
The weight of $H\) attains the sum of the two bounds by Lemma~\ref{lem:aff-path}. The positive finite root cone is pointed, so each contributing pair of weights attains both bounds. Since $x\) is independent of the $z_i\) and $T_\gamma\) acts by multiplication on the left, Proposition~\ref{prop:aff-top} gives
\[ \mathcal C_a(H/x)=x^{-1}\mathcal C_a(H)\in (\U(X)\cap L_X)\otimes_{\C}C_Y(c) . \]
Triangularity now gives $H/x\in(\mathscr R_X\otimes_{\C}\U(Y))[z_i:i\in I]\). In every paired chart, the inverted $x_{X,i}\) are mutable variables, and the shear rescales right variables by units supported on the $s_j\). Thus $H/x\) belongs to the paired chart ring with all original frozen variables polynomial.

Let $N\) be the number of distinct weights of $C_Y(c)\), finite by Lemma~\ref{lem:aff-loop} even if the weight spaces are infinite dimensional over $\C\). Every simple root has nonzero finite part, so the weights along an $i\)-string are distinct. Hence $(E_i^Y)^N\) kills $C_Y(c)\). Since all the left coefficients are constant under $E_i^X\), equation~\eqref{eq:aff-diag} gives
\[ \mathcal C_a\bigl(Z_i^N(H/x)\bigr)=(E_i^Y)^N\mathcal C_{a-N\varepsilon_i}(H/x)=0 \]
for every $a\in\Z^I\). This proves $Z_i^N(H/x)=0\).

For $\ell\in J\setminus I\) and $i\in I\), both Cartan entries vanish. In the extended factors the Serre relations give $[E_\ell^A,E_i^A]=0\), and the coroot relations give $[h_\ell^Y,E_i^Y]=[h_i^Y,E_\ell^Y]=0\). Since $E_\ell^X x_{X,i}=E_i^X x_{X,\ell}=0\), we also have $E_\ell^X\beta_i=E_i^X\beta_\ell=0\). Substituting in the formula for $Z_i\) gives $[Z_\ell,Z_i]=0\). By Lemma~\ref{lem:aff-stable}, both $j,f\) belong to $I\) and $\sigma_Y(\ell)\notin I\). Hence $h_\ell^Y c=0\) and $Z_\ell F=E_\ell^X u=0\). Commuting through the two words gives $Z_\ell H=Z_\ell x=0\), so $Z_\ell(H/x)=0\).
\end{proof}

\begin{proposition}\label{prop:aff-binary-split}
For each $f\in I\), the raised monomial $H\) of Lemma~\ref{lem:aff-path} splits into the two cluster monomials $x\) and $H/x\). The latter represents $1\otimes g(y)\).
\end{proposition}
\begin{proof}
Work on the full-rank extension. By Proposition~\ref{prop:aff-div}, $H/x\) belongs to every paired chart ring and is killed by a power of each $Z_i\). In particular it has nonnegative polynomial frozen orders. By Lemma~\ref{lem:joined-coefficient-extension}, if $v(H/x)<0\) for a torus order $v\), then $v(x_i)>0\) for some $i\in J\). Lemma~\ref{lem:exchange-divisor} would give a nonzero full grading $\kappa\) trivial on frozen vertices. This is impossible since $\kappa^{\mathsf T}D^{-1}B=0\) would be a nontrivial relation among the mutable rows, with $D\) the symmetrizing diagonal. Thus $H/x\) belongs to the extended upper cluster algebra.

Choose a chart containing $H\) as a monomial. Both $x\) and $H/x\) are regular there, since $x\) is itself a cluster monomial in a paired chart. After frozen inversion their product is a Laurent unit. Thus each is a monomial up to a scalar, with nonnegative exponents on the original frozen variables. A negative mutable exponent would introduce a nonunit binomial denominator in the adjacent chart, since full row rank excludes zero exchange rows.

To see that both scalars are one, consider $x\) in the chart of $H\). Its scalar is an integer by Laurent integrality. The resulting monomial without the scalar has nonnegative exponents except possibly on invertible auxiliary variables. Expanding that monomial back in a chart of $x\) shows that the reciprocal scalar is an integer too. Positivity forces the scalar to be one, and the same follows for $H/x\).

Set the auxiliary variables to one. Since the factors are monomials in one cluster, their degrees add in every chart by pointedness with principal coefficients. Since $x\) represents $g(x)\otimes 1\), linearity of the shear in a paired chart gives
\[ \Phi_J(g(H/x))=(g(x),g(y))-(g(x),0)=(0,g(y)). \]
This proves the splitting.
\end{proof}

\subsection{From splitting to reddening}\label{sec:affine-links}

\begin{proof}[Proof of Theorem~\ref{thm:gluing-all}]
\emph{Simultaneous splitting for two factors.} Assume $D\ne\varnothing\), the finite case having been proved in Section~\ref{sec:joined-reddening}.
For each component $I\subseteq D\) take the word of Lemma~\ref{lem:aff-path}. Concatenate these words in any fixed order. The commutations at the end of the proof of Proposition~\ref{prop:aff-div} show that on a surviving variable of $I\) every step from a different component has length zero, even after raises in $I\). Denote the resulting monomials by $H_f\), $f\in D\). They belong to one cluster by~\cite[Theorem~11.3]{FeiTheta}, independently of reddening. Proposition~\ref{prop:aff-binary-split} splits each $H_f\) into pure factors.

To see that all pure factors lie in the same cluster, fix a mutable variable occurring in one of the factorizations. In a chart containing that factorization, its least Laurent exponent in $H_f\) is positive. Least exponents add on products, and every distinct cluster variable has least exponent at most zero~\cite[Theorem~6.3]{CaoLiPairs}. Thus this variable occurs in every expression of $H_f\) as a cluster monomial, in particular in the common cluster. Multiplicativity of maximal raises and additivity of degrees in a cluster give splitting for every product.

\emph{Reddening.}
In $Y\) set $Q=\prod_{f\in D}x_{Y,f}\). By Lemma~\ref{lem:aff-stable}, this is also $\prod_{d\in D}x_{Y,\sigma_Y(d)}\), and the word just used has all its colors in $D\subseteq J\cap\sigma_Y(J)\). Apply that word to $Q\) in $Y\), obtaining $y\). At every maximal raise of a tensor the right entry undergoes its entire maximal raise, regardless of the number of left steps. Write $H_f=L_fR_f\) for the splitting, where $R_f\) represents $1\otimes g(y_f)\) and $y_f\) is the monomial obtained by applying the word to $x_{Y,f}\) in $Y\). Multiplicativity in $Y\) gives $y=\prod_{f\in D}y_f\). Thus $\prod_{f\in D}R_f\) in the common glued cluster represents $1\otimes g(y)\).

The reversed gluing $Y\star_{J\setminus D}X\) uses the two original factors. Its selected matrix has finite type, so Proposition~\ref{thm:finite-gluing-reddening} applies, including when $J\setminus D\) is empty. Now Proposition~\ref{prop:aff-red} gives reddening of $X\star_J Y\). Laurent finiteness follows, and Theorem~\ref{thm:recognition} identifies the regular theta crystal. This proves both assertions for two factors.

\emph{Iteration.}
The binary result and Theorem~\ref{thm:recognition} preserve the hypotheses at every cut. Thus Lemma~\ref{lem:interval-partners} and Theorem~\ref{assoc:seed-strict} apply, proving the first assertion for every parenthesization and giving a common reference seed and shear.

Fix a component $I\subseteq D\) again. For $Z=X\star_J Y\), the partner permutation on $I\) is $\sigma_Y\sigma_X\). Since $Z\) now admits reddening, Proposition~\ref{prop:aff-top} applies to it. By Lemma~\ref{lem:aff-path} and Proposition~\ref{prop:aff-div}, the largest finite weight generated by $x_{f_i}\) is $k_i(\mu_X+\mu_Y)^\flat\). Hence on this component
\[ \mu_Z=\mu_X+\mu_Y,\qquad \pi_Z=\pi_X\pi_Y . \]
For the second equality the two isometries induce the same permutation $\sigma_X^{-1}\sigma_Y^{-1}\) of the simple nodes, which determines the isometry by the proof of Proposition~\ref{lem:aff-normal}.

Use left association to choose the word. For one factor choose any reduced expression of $w_A(1)\). At the last cut $X\star_J Y\), take a reduced expression of $w_Y(\tau^{-1})\) followed by the word already chosen for $X\), where $\tau\) is the finite Weyl part of $\pi_X\). By the two identities above and Lemma~\ref{lem:aff-path} this is a reduced expression of $w_Z(1)\). The pure left factor is the monomial obtained from the shorter list by its chosen word. Its splitting in $X\) embeds in a paired chart of $Z\). On each of these factors the iterated shear simply appends a zero to the tuple for $X\). The argument for two factors places all of them in a common cluster with the pure right factor. Concatenate over the affine components as before. The common reference seed and shear ensure that the same word and factorizations work for every parenthesization.
\end{proof}

\begin{corollary}\label{cor:positive-gluing}
Suppose that in some chart of each factor a linear functional is strictly positive on every nonzero mutable exchange row. Then the same holds in some chart of the gluing, and the regular theta functions form a basis of its upper cluster algebra. In particular this holds if each factor has full mutable row rank.
\end{corollary}
\begin{proof}
It suffices to treat two factors $X,Y\). A zero mutable row gives an isolated variable with exchange $xx'=2\). It stays isolated in the gluing by the exchange row calculation in Proposition~\ref{prop:grading}. We may omit all such variables and restore their Laurent polynomial factors at the end. By separation of the convex hull of the mutable rows from zero, the stated condition is equivalent to the absence of a nonzero nonnegative relation among these rows. By skew-symmetry of $D^{-1}B\), such a relation is equivalent to a nonzero full grading trivial on the frozen vertices and nonnegative on the mutable variables. Here $D\) denotes the symmetrizing diagonal matrix.

Start in the paired chart $p\) specified by the hypothesis. Apply the simultaneous word in Theorem~\ref{thm:gluing-all} to all its variables. The resulting monomials lie in one chart $q\) by~\cite[Theorem~11.3]{FeiTheta}. The common-cluster argument in the proof of Theorem~\ref{thm:gluing-all} places the pure factors of every $H_f\) in this chart as well.

Let $\kappa\) be a full grading trivial on frozen variables and nonnegative on the mutable variables of $q\). Each raise preserves this grading, since in a sink chart the frozen row forces the boundary monomial to have degree zero. In particular every variable of $p\) has nonnegative degree. The two pure factors of each $H_f\) have degree zero, since their degrees are nonnegative and sum to zero. By Lemma~\ref{lem:aff-path} the left factor is obtained by maximal raises from $x_{X,\sigma_Y^{-1}(f)}\). Thus $\kappa\) vanishes at every newly mutable vertex of affine type.

In $p\) the relation $\kappa^{\mathsf T}D^{-1}B=0\) restricts on the new rows to a vector in $\ker\gamma_J\subseteq\ker C_J\) by Proposition~\ref{prop:grading}. Its finite-type components vanish as well. Applying the shear now gives two nonnegative relations among the original mutable rows, one in each factor. Both are zero by hypothesis. Thus $\kappa=0\), proving the assertion about $q\). The basis assertion follows from reddening and~\cite[Proposition~1.3]{FeiTheta}.
\end{proof}

\subsection{The common divisors of the newly mutable variables}\label{sec:missing-divisors}

We return to the gluing along $I\) of Section~\ref{sec:larger-gluing} over $\Bbbk\). In connected affine type, formula~\eqref{eq:affine-punctured} shows that a pole of an element of $\mathcal N_I\) must lie over every newly mutable variable. We identify the divisors that can carry such poles, treating all affine components at once. The calculation uses only one chart after splitting.
We identify prime divisors on different cluster tori if they give the same normalized valuation of the function field. We say that a monomial has \emph{degree zero} if its degree vanishes for every full grading trivial on the frozen variables, as in Section~\ref{sec:localization}.

\begin{lemma}\label{lem:degree-zero-charts}
Suppose the seed admits reddening. Let $b=x^m\) be a cluster monomial of degree zero in a chart $p\), and let $v\) be the order at a prime divisor on a cluster torus with $v(b)>0\). Set $S=\{j:v(x_j)>0\}\) in $p\). Then $S\) is a nonempty subset of the mutable support of $b\). The columns $Be_j\), $j\in S\), are nonzero positive multiples of one another, and $v(x_j)=1\) there. The mutations at $S\) commute and give a chart whose torus contains the generic point of the divisor. Only finitely many such $v\) occur.
\end{lemma}

\begin{proof}
Write $w_j=v(x_j)\) and $z=Bw\) in $p\). We have $z\ne0\), since otherwise $w\) would be a grading trivial on the frozen variables with $\deg_w b=v(b)>0\). Let $\theta\) be tropical evaluation starting with $w\), that is, the minimum of the weights of the Laurent terms in $p\). By Laurent positivity~\cite{GHKK} this evaluation follows the exchange rule with addition replaced by minimum. It agrees with $v\) on chart variables until the first cancellation.

For a mutable variable $y\) write $\Delta_y\) for tropical evaluation from the unit weight at $y\) in a chart containing it. This is the least Laurent exponent at $y\). It is independent of that chart and is nonpositive on every other cluster variable~\cite[Theorem~6.3]{CaoLiPairs}. Adding a grading to the initial weights adds its degree to tropical evaluation by homogeneity.

\emph{The first cancellation.}
Consider the first cancellation along any path having one, say at $k\) in chart $t\). A path to the torus defining $v\) must have one, since the orders end at zero and each step without cancellation is invertible on the orders. Up to $t\), $z'=Lz\) keeps $z\ne0\). By Lemma~\ref{lem:cancel}, $B(t)e_k\) is a nonzero multiple of $B(t)w(t)\), so $w(t)=\lambda(t)+\alpha e_k\) for a full grading $\lambda\) trivial on frozen variables and some $\alpha\ne0\).

Let $y\) be the variable at $k\) before the exchange if $\alpha>0\), and its replacement if $\alpha<0\). The exchange polynomial does not involve the variable at $k\), so the two least-exponent evaluations have coordinates $e_k\) and $-e_k\) in $t\), respectively. Hence
\[ \theta=\deg_\lambda+|\alpha|\Delta_y . \]
Since $\theta(b)=v(b)>0\) and $\deg_\lambda b=0\), we must have $y=x_j\) for some $m_j>0\). In $p\) this gives $z=|\alpha|Be_j\).

\emph{Mutations away from the proportional columns.}
Let $P\) consist of the mutable indices $l\) with $Be_l=c_l z\) for some $c_l>0\). The preceding argument shows that a mutation path avoiding $P\) has no cancellation. Otherwise one of the two variables exchanged at the first cancellation would be an $x_j\) with $j\in P\), although all these variables stay fixed in both charts.

For $l\in P\), $w-e_l/c_l\) is a full grading trivial on frozen variables. Thus $m_l=c_l v(b)>0\), whence $\sum_{l\in P}c_lw_l\le1\). Redden the complement of $P\) by~\eqref{eq:enough-projection}. For each mutable $i\notin P\) some terminal variable $y_i\) has a term $x^r\) of exponent $-e_i\) on the mutable complement, by the terminal degree matrix and the separation formula~\cite[Corollary~6.3]{FZ}.

Fix $j\in P\). We have $r_l=(c_l/c_j)r_j\) for $l\in P\). Indeed $e_l-(c_l/c_j)e_j\) is a grading, so the difference is constant over all terms of $y_i\). The least exponents at $x_l\) and $x_j\) both vanish by~\cite[Theorem~6.3(ii)]{CaoLiPairs}, since $y_i\) occurs in a cluster with $x_l,x_j\) and is distinct from them. In particular $\Delta_{x_j}(y_i)=0\). Using $w=(w-e_j/c_j)+e_j/c_j\) gives
\[ 0\le v(y_i)=\theta(y_i)=\deg_{w-e_j/c_j}y_i =-w_i+\frac{r_j}{c_j}\left(\sum_{l\in P}c_lw_l-1\right)\le-w_i. \]
Hence $S\subseteq P\). Proportionality makes the vertices of $P\) pairwise nonadjacent. At each $j\in S\) both exchange terms have order zero, so $w_j>0\) forces cancellation. By Lemma~\ref{lem:cancel}, $w_j=1\) and the replacement has order zero.

After these commuting mutations all chart variables are units at $v\). Since each torus ring is a localization of the upper cluster algebra, the valuation ring is the local ring at a height-one center on that algebra. Inverting the new chart variables preserves this center and its local ring. There are finitely many choices of $S\), and in each resulting torus ring $b\) has only finitely many irreducible factors.
\end{proof}

For an affine component $D\) of $C_I\), let $\mathscr D_D\) be the set of height-one primes of $A_I\) containing every $x_i\), $i\in D\). We call the members of $\mathscr D=\bigcup_D\mathscr D_D\) the \emph{missing divisors}. Choose the common chart $p\) of Theorem~\ref{thm:gluing-all} containing the pure factors of the raised monomials $H_f\). Write $t_j\) for its variables, to distinguish them from the newly mutable variables $x_i\) of the paired charts. Let $P_D\) be the intersection of the mutable supports of $H_f\) for $f\in D\).

\begin{theorem}[Divisorial criterion]\label{thm:missing-divisors}
The set $\mathscr D\) is finite. Each $(A_I)_{\mathfrak p}\), $\mathfrak p\in\mathscr D\), is a discrete valuation ring with normalized order $v_{\mathfrak p}\), and
\[ A_I=\{u\in\mathcal N_I:v_{\mathfrak p}(u)\ge0\text{ for every }\mathfrak p\in\mathscr D\}. \]
For each $\mathfrak p\) there is an element of $\mathcal N_I\) with a simple pole at $\mathfrak p\) satisfying all the other inequalities.

\Needspace{11\baselineskip}
Fix two distinct colors $i,h\in D\). To find the orders for $\mathscr D_D\), take each nonempty $S\subseteq P_D\) for which the columns $Be_j\), $j\in S\), are nonzero positive multiples of one another in $p\). For each common irreducible factor $\phi\) of the exchange binomials at $S\) in $\Bbbk[t_j^{\pm1}:j\notin S]\), define
\begin{equation}\label{eq:chart-order}
 v_{S,\phi}\Bigl(\sum_\nu t_S^\nu f_\nu(t_{V\setminus S})\Bigr)
   =\min_{\nu:\,f_\nu\ne0}\Bigl(\sum_{j\in S}\nu_j+\operatorname{ord}_\phi f_\nu\Bigr)
\end{equation}
on nonzero Laurent polynomials and extend by subtraction to fractions. Keep precisely the pairs for which $v_{S,\phi}(x_i)\) and $v_{S,\phi}(x_h)\) are positive. These give all the orders for $D\), without repetition up to associates of $\phi\). At each such divisor the orders of the $x_j\), $j\in D\), are a positive integer multiple of the primitive comark vector.
\end{theorem}

\begin{proof}
Let $T\) run over the sets consisting of one color from each affine component and no other colors. The complements $I\setminus T\) have finite type and their union is $I\), since every affine component has at least two colors. By Proposition~\ref{thm:affine-localization},
\[ \mathcal N_I=\bigcap_T\mathcal N_{I\setminus T}=\bigcap_T A_I[x_T^{-1}]. \]
At a pole of $u\in\mathcal N_I\) on a cluster torus, every $x_T\) must vanish. Hence all $x_i\) in some affine component vanish there, for otherwise one could choose a nonvanishing variable in each component. Polynomial frozen orders are nonnegative in a paired chart. Thus the asserted intersection follows once we identify the local rings.

\emph{Centers of height one.}
Take $\mathfrak p\in\mathscr D\) and a corresponding component $D\). For every $j\in I\) choose $i\in D\) different from $j\). The derivation $Z_j\) kills $x_i\), so it preserves $\mathfrak p\). Indeed in $(A_I)_{\mathfrak p}\) the radical of $(x_i)\) is the maximal ideal, by height one. In characteristic zero the radical of a stable ideal is stable. If $a^n\) belongs to the ideal, differentiating $n\) times gives $n!(Z_j a)^n\) modulo the radical.

For $f\in D\) write $H_f=L_fR_f\) for the splitting. By Lemma~\ref{lem:aff-path}, $L_f\) is obtained from $x_{\sigma_Y^{-1}(f)}\) by maximal left raises, where $Y\) is the right factor. These are divided derivatives for the intrinsic raises by Proposition~\ref{prop:classical-joined-action}, so $L_f,H_f\in\mathfrak p\). Also $H_f\) has degree zero. In each sink chart the frozen row forces the boundary monomial to have degree zero, so every raise preserves the degree of the initial frozen variable.

No polynomial frozen variable belongs to $\mathfrak p\). Indeed such a variable generates a prime ideal, since divisibility in $A_I\) is equivalent to positive frozen order, and each $x_i\) has frozen order zero. Delete the frozen factors of $H_f\) in $p\) to obtain a monomial $b\in\mathfrak p\) of degree zero. By Lemma~\ref{lem:degree-zero-charts} only finitely many torus divisors have positive order on $b\). Denote their centers by $\mathfrak q\) and their orders by $v_{\mathfrak q}\). Then
\[ \prod_{\mathfrak q}\mathfrak q^{\,v_{\mathfrak q}(b)}\subseteq b A_I . \]
Indeed dividing any element of this product by $b\) gives nonnegative orders at all torus divisors and polynomial frozen variables. Thus $\mathfrak p\) contains one of the $\mathfrak q\) and equals it by height one. This identifies the local ring without a Noetherian hypothesis on $A_I\).

Apply Lemma~\ref{lem:degree-zero-charts} to each $H_f\), $f\in D\), at this same order. Its positive support $S\) in $p\) lies in $P_D\), the indicated columns are positively proportional, and mutating $S\) exhibits the divisor on the resulting torus. This already proves finiteness.

\emph{Orders along a component.}
Suppose a torus order $v\) is positive on $x_i\) for some $i\in D\) and on $x_h\) for some $h\in I\setminus\{i\}\). Its center is stable under every $Z_j\) by the same radical argument. Thus $v(Z_j a)\ge v(a)\) for nonzero $a\in A_I\), since the derivation preserves all powers of the maximal ideal in the discrete valuation ring. Write $n_j=v(x_j)\) for $j\in D\). For $j\in D\) with $n_j>0\), take the grading $\kappa\) in paired $j\)-sink charts. Lemma~\ref{lem:exchange-divisor} gives $\kappa_{s_j}=\min\{n_j,v(Z_j x_j)\}=n_j\).

As in the proof of Proposition~\ref{thm:affine-localization}, the vector $(\kappa_{s_i}/d_{s_i})_{i\in I}\) lies in $\ker\gamma_I\subseteq\ker C_I\). Thus on $D\) the vector $(\kappa_{s_i})\) is proportional to the comarks $(k_i)\), since symmetrization takes the right null vector to a left null vector. Consequently
\[ n_i\ge\kappa_{s_i}=n_j k_i/k_j \qquad (i,j\in D,\ n_j>0). \]
Thus every order on $D\) is positive. Interchanging the indices now gives equality, and primitivity makes the common multiple an integer.

\emph{Calculation in the splitting chart.}
For any $S\) in the statement the vertices are pairwise nonadjacent. Their exchanges $t_jt'_j=p_j\) use only variables off $S\) on the right. Each $p_j\) is squarefree in that Laurent ring. Indeed, up to a unit it is $1+t^{B_j}\) with nonzero row $B_j\), and a logarithmic partial derivative in a direction where $B_j\) is nonzero is a unit in characteristic zero.

For the positive support $S\) of a missing order $v\), $v(t_j)=1\) and $v(t'_j)=0\) for $j\in S\) by Lemma~\ref{lem:degree-zero-charts}. The divisor on the mutated torus is therefore given by a common irreducible factor $\phi\) of the $p_j\). Conversely each such $\phi\) stays prime on that torus. Substituting $t_j=p_j/t'_j\) gives~\eqref{eq:chart-order}, since each $p_j\) has order one and the $t'_j\) remain algebraically independent modulo $\phi\). The values on the $t_j\) recover $S\), and restriction to the Laurent ring off $S\) recovers $\phi\) up to a unit. The two-color test just proved selects exactly the orders for $D\).

\emph{A simple pole.}
Fix $\mathfrak p\in\mathscr D_D\) and the monomial $b\) above. Choose $j\) in its positive support $S\) and, for each other torus center $\mathfrak q\) over $b\), choose $a_{\mathfrak q}\in\mathfrak q\setminus\mathfrak p\). Then
\[ u=\frac{t_j^{\,v_{\mathfrak p}(b)-1}}{b} \prod_{\mathfrak q\ne\mathfrak p}a_{\mathfrak q}^{\,v_{\mathfrak q}(b)} \]
has order $-1\) at $\mathfrak p\) and nonnegative order at all other torus divisors and all polynomial frozen variables. Thus $x_i u\in A_I\) for every $i\in D\). In particular $x_Tu\in A_I\) for every $T\), proving $u\in\mathcal N_I\). Its positive powers have distinct pole orders and are linearly independent modulo $A_I\).
\end{proof}

The obstruction can also be read from a single principal ideal in each affine component. Write $\mathfrak p^{(m)}=A_I\cap\mathfrak p^m(A_I)_{\mathfrak p}\) for a symbolic power.

\begin{corollary}\label{cor:boundary-primality}
Fix $i\) in an affine component $D\). Let $\mathfrak q_i\) be the contraction of $(x_i)\) after inverting all $x_h\), $h\in I\setminus\{i\}\). Then $\mathfrak q_i\) is prime and
\[ (x_i)=\mathfrak q_i\cap\bigcap_{\mathfrak p\in\mathscr D_D} \mathfrak p^{(v_{\mathfrak p}(x_i))}. \]
For any $h\in D\setminus\{i\}\), the following conditions are equivalent.
\begin{enumerate}
\item $\mathscr D_D=\varnothing\).
\item $x_i\) is prime in $A_I\).
\item $(x_i)\cap(x_h)=(x_i x_h)\) in $A_I\).
\end{enumerate}
In particular $A_I=\mathcal N_I\) if and only if one chosen $x_i\) in each affine component is prime in $A_I\).
\end{corollary}
\begin{proof}
Take $T=I\setminus\{i\}\). Proposition~\ref{thm:affine-localization} identifies $A_I[x_T^{-1}]\) with $A_1[x_T^{-1}]\otimes A_2\) by a substitution fixing $x_i\). The left frozen order shows that $A_1[x_T^{-1}]/(x_i)\) embeds by reduction in a chart into the rational function field of the remaining left variables. The right variables are algebraically independent over this field, so tensoring the quotient with $A_2\) still gives a domain. Thus $\mathfrak q_i\) is prime and $x_h\notin\mathfrak q_i\) for $h\in T\).

To test $a\in A_I\) for divisibility by $x_i\), consider $a/x_i\). It has no polynomial frozen pole. Membership of $a\) in $\mathfrak q_i\) excludes poles where $x_T\) is a unit. At any remaining pole both $x_i\) and some $x_h\), $h\in T\), vanish. The proof of Theorem~\ref{thm:missing-divisors} places its center in $\mathscr D_D\), even if $h\) lies outside $D\). The symbolic powers impose exactly the remaining orders, proving the formula.

It follows that (1) implies (2), and (2) implies (3) since $x_h\notin\mathfrak q_i\). If there is a missing divisor in $D\), its simple pole $u\) gives $x_i x_h u\in(x_i)\cap(x_h)\) but $x_i x_h u\notin(x_i x_h)\). This proves the converse.
\end{proof}

We illustrate the criterion in Figure~\ref{fig:gr24-join}. Write $v=Y_U=bdU\), $x_a=a,x_b=b,x_c=c,x_d=d\) and
\[ (L_a,L_b,L_c,L_d)=(Y_c,Y_b,Y_a,Y_d)=(aC,dB,cA,bD). \]
Mutating the four sides gives $x_i x_i'=uL_i+v\). The rows at $u,v\) are now opposite, with common exchange polynomial $W=a'c'+b'd'\). Mutate both diagonals to $u'=W/u,\ v'=W/v\). The next exchanges at the sides give
\[ x_i'x_i''=u'+L_i v',\qquad G:=\frac{x_i''}{x_i}=\frac{W}{uv}=\frac{u'v'}{W}. \]
In the torus just before these last four exchanges, $W\) is irreducible since it is linear in $a'\) with unit coefficients. Every $x_i=W(u'+L_i v')/(x_i'u'v')\) vanishes along $W=0\), where $G\) has a simple pole. In particular $ab''=ba''\) belongs to $(a)\cap(b)\) but not to $(ab)\).

To see uniqueness, let $\nu\) be the order at any missing divisor. Its center is stable under the raises by the proof of Theorem~\ref{thm:missing-divisors}. Thus $\nu(u)>0\) since $u=Z_b b\), and $\nu(W)>0\) since $W=uu'\). Consider the chart just after the first four mutations. Each frozen vertex $L_i\) is adjacent only to $x_i'\), so every grading of the full matrix vanishes on the four $x_i'\). By Lemma~\ref{lem:corner}, a positive order on $x_i'\) requires cancellation there. The four rows are distinguished by their frozen entries, so at most one can cancel by Lemma~\ref{lem:cancel}. If exactly one $x_i'\) had positive order, the two terms of $W\) would have different orders with minimum zero. Hence all four $x_i'\) have order zero. Now $v=x_i x_i'-uL_i\) has positive order, and cancellation at $u\) gives $\nu(W)=1\) by Lemma~\ref{lem:cancel}. Both $u'\) and $v'\) therefore have order zero. This places the divisor on the torus above and identifies it with $W=0\).

The ratio $G\) is invariant under the derived affine Lie algebra. Indeed the two Pl\"ucker relations give
\[ G=\frac Aa+\frac Bb+\frac Cc+\frac Dd+\frac{uH}{bd}+\frac{hU}{ac}. \]
By Example~\ref{ex:gr24-classical-obstruction} and Proposition~\ref{prop:classical-joined-action}, $G\) has weight zero and
\[ Z_a G=H\left(\frac1a+\frac{c}{bd}-\frac{hu}{abd}\right)=0. \]
Cyclic rotation gives the other three identities. For each color $i\), choose $j\ne\sigma_1(i)\). The lower string length of $x_j\) is zero by the tensor rule for $g(x_j)\otimes 1\). Thus the lowering derivation $F_i\) kills $x_j\) and acts locally nilpotently on $G=x_j''/x_j\). For the largest $n\) with $F_i^n G\ne0\), the $\mathfrak{sl}_2\) relations give $0=Z_iF_i^{n+1}G=-n(n+1)F_i^n G\). Hence $F_i G=0\).

\section{Examples}\label{sec:examples}

\subsection{Two flags for \texorpdfstring{$\mathrm{SL}_3\)}{SL(3)}}\label{sec:flags}

We compute the substitution of Section~\ref{sec:classical-tensor} for two flags and use it to find the coupled theta basis of a two-dimensional highest-weight space.

\subsubsection{The two selected colors}

Let $G=\mathrm{SL}_3(\mathbb C)\) and let $U\) be its upper unitriangular subgroup. Write $X=G/U\). Write $e_{ij}\) for the matrix units. The raising derivations $D_1,D_2\) differentiate left multiplication by $1+t e_{21},1+t e_{32}\), respectively. The elementary matrices $e_{12},e_{23}\) give the corresponding lowering derivations.

For $gU\in X\), let $a,b,c\) be the entries of the first column of $g\).
Let $p,h,r\) be the minors of its first two columns on row sets $12,13,23\),
respectively. The first column and the exterior product of the first two
columns give a vector and a two-vector, both nonzero, whose exterior product
vanishes. Thus $X\) is the open subset of the incidence quadric $bh=ar+cp\)
where both are nonzero. The quadric is normal and the complement has
codimension two. Hence the six functions generate $\mathbb C[X]\), with
$bh=ar+cp\) as their only relation.

The initial seed has one mutable vertex, at $b\), with incoming arrows from
$a,r\) and outgoing arrows to $c,p\). Mutation replaces $b\) by $h\).
Take a monomial order in which $bh\) leads the relation. The monomials
that are not divisible by $bh\) form a basis, and they are precisely the
cluster monomials in the two charts.

We select the raising vertices $r,c\) on $X\). The nonzero derivatives on the six generators are
\[ D_1b=a,\qquad D_1r=h,\qquad D_2c=b,\qquad D_2h=p. \]
The sink monomials for the selected raising vertices $r,c\) are $h,b\), respectively. Each has upper string length one in the other color, so the selected diagram is $A_2\). In the $h\)-chart the degree of $b\) is $e_a+e_r-e_h\), and the degree of $h\) in the $b\)-chart is $e_c+e_p-e_b\). The exact-pair identities of Section~\ref{sec:boundary} therefore give $a,p\) as the respective source partners of $r,c\).

Write $A,B,C,P,H,R\) for the corresponding functions on the second flag. We glue along the two colors $J=\{1,2\}\), matching $r,c\) with $R,C\), respectively. Each factor matrix has full row rank. Thus the regular theta functions span the factor algebras by~\cite[Proposition~1.3]{FeiTheta} and the glued algebra by Theorem~\ref{thm:partial-affine-tensor}.

For a right seed variable $z\), let $Y_z\) denote the corresponding variable after amalgamation. In the $B\)-chart the right source monomials at $A,P\) have degrees $e_B\) and $e_C+e_P-e_B\). The corresponding covectors in~\eqref{eq:shear} are $e_A^*\) and $e_B^*+e_P^*\). For the second, $B=(AR+CP)/H\) has greatest $P\)-exponent one in the $P\)-source chart. Among the frozen variables, only $P\) has a nonzero value under this covector. The two left coordinates recovered from a degree $\ell\) are therefore
\[ x_r=\ell_r+y_A,\qquad x_c=\ell_c+y_B+y_P,\qquad y=\ell|_{V_2}. \]
The glued variables $Y_R,Y_C\) have partners $a,p\) by Theorem~\ref{thm:recognition}. In the chart with $b,Y_B\) the exchanges at $r,c\) are
\[ r r'=bY_A+pY_B,\qquad c c'=Y_B+bY_C. \]

\subsubsection{The substitution on the second flag}

After the torus identification~\eqref{eq:shear}, $P_J^{-1}\) fixes the left functions. On the open set $rc\ne0\) it sends a right flag $x\) to $nx\), where
\[ n=\begin{pmatrix}1&-h/r&p/r\\0&1&-b/c\\0&0&1\end{pmatrix}. \]
Indeed, set $u_i=e_{i+1,i}\), $h_i^0=e_{ii}-e_{i+1,i+1}\), and $(\beta_1,\beta_2)=(h/r,b/c)\). The derivatives in the left factor and the relation $bh=ar+cp\) give $D_i^{(1)}n+nu_i=(u_i-\beta_i h_i^0)n\). This is the intertwining equation of Proposition~\ref{prop:classical-joined-action} on the first column, and it also holds for the induced action on its exterior square representation. Since $Y_A=rA\), $Y_B=cB\), and $Y_P=cP\) in factor coordinates, their images are
\[ P_J^{-1}(Y_A)=rA-hB+pC,\quad P_J^{-1}(Y_B)=cB-bC,\quad P_J^{-1}(Y_P)=cP-bH+aR. \]
The images of $Y_C,Y_R\) are $C,R\). Substituting into the exchanges at $r,c\) gives $P_J^{-1}(r')=bA-aB\) and $P_J^{-1}(c')=B\).

We can now identify the crystal element represented by $r'\). In the reference chart the positive part of the row at $r\) is $e_b+e_{Y_A}\), so
\[ g(r')=e_b+e_{Y_A}-e_r,\qquad \Phi_J(g(r'))=(e_b,e_A). \]
The two upper lengths of $b\) are $1,0\), and $A\) is highest with lower lengths $1,0\). Thus the tensor rule gives a highest element, with equality in the comparison in both colors. The term $b\otimes A\) in $P_J^{-1}(r')\) has the prescribed leading right weight. The correction $-a\otimes B\) cancels its nonzero derivative under $D_1\).

\subsubsection{A multiplicity space of dimension two}
\label{sec:adjoint-multiplicity}

Give $a,b,c\) degree $(1,0)\) and $p,h,r\) degree $(0,1)\). The degree-$(1,1)\) part of $\mathbb C[X]\) is the adjoint module $V(\lambda)\), where $\lambda=\omega_1+\omega_2\) and $\omega_1,\omega_2\) are the fundamental weights of $\mathfrak{sl}_3\). Its theta basis is
\[ ap,\ ah,\ ar,\ bp,\ br,\ cp,\ ch,\ cr. \]
The relation $bh=ar+cp\) eliminates the ninth product. The highest vector is $ap\), and the zero-weight theta functions are $ar\) and $cp\). Their upper string lengths in the two selected colors are $(1,0)\) and $(0,1)\), respectively.

In the tensor square, a highest crystal element of weight $\lambda\) must have right factor $AP\) and left factor of weight zero. Both $ar\otimes AP\) and $cp\otimes AP\) satisfy the tensor highest-weight inequalities. Their inverse images under the shear are the two points counted by Corollary~\ref{tensor:highest-weight-fiber}, giving $c_{\lambda\lambda}^{\lambda}=2\). We compute their coupled theta functions directly in the glued seed.

Write $d=Y_B\). The mutable vertices are $b,r,c,d\). The arrows incident to them are
\[
\begin{gathered}
 r\longrightarrow b\longrightarrow c\longrightarrow d\longrightarrow r,\\
 a\longrightarrow b,\qquad b\longrightarrow p\longrightarrow r,
 \qquad r\longrightarrow Y_A\longrightarrow d,\qquad Y_R\longrightarrow d,\\
 d\longrightarrow Y_C\longrightarrow c,\qquad d\longrightarrow Y_P.
\end{gathered}
\]
Let $d_{rcd}\) be the variable at $d\) after mutations at $r,c,d\), in that order, and let $c_{brc}\) be the variable at $c\) after mutations at $b,r,c\). In the reference chart, the corresponding points of the glued crystal have coordinates
\[ g_1=e_a-e_c+e_{Y_A}+e_{Y_P},\qquad g_2=e_p-e_r+e_{Y_A}+e_{Y_P}. \]
Tropical mutation along the respective words takes these vectors to
$e_a+e_{Y_A}+e_d\) and $e_p+e_{Y_P}+e_c\). Hence
\[ \vartheta_{g_1}=aY_A d_{rcd},\qquad \vartheta_{g_2}=pY_P c_{brc}. \]
Both expressions are cluster monomials because the first two factors in each product are frozen. The mutation sequence at $r,c,d\) ends with the exchange
\[ d\,d_{rcd}=Y_Pc'+Y_Rr'. \]
The right-hand side maps under $P_J^{-1}\) to $P(cB-bC)\), by $BH=AR+CP\), so $P_J^{-1}(d_{rcd})=P\). For the sequence at $b,r,c\), let $r_{br}\) be the variable at $r\) after the first two mutations. The last two exchanges are
\[ r\,r_{br}=cY_A+dh,\qquad c\,c_{brc}=r_{br}+aY_C. \]
Their inverse images give $P_J^{-1}(r_{br})=cA-aC\) and $P_J^{-1}(c_{brc})=A\). The coupled theta functions are therefore
\[
\begin{aligned}
 C_{ar,AP}&=ar\otimes AP-ah\otimes BP+ap\otimes CP,\\
 C_{cp,AP}&=cp\otimes AP-bp\otimes AH+ap\otimes AR.
\end{aligned}
\]
The terms of right weight $\lambda\) are $ar\otimes AP\) and $cp\otimes AP\), respectively, each with coefficient one. All other right weights are strictly lower. In the first vector the first two terms cancel under $D_1\) and the last two under $D_2\). In the second vector these roles are reversed. Thus we obtain two highest vectors, and their distinct leading terms prove linear independence.

\subsection{The Grassmannian pair \texorpdfstring{$\operatorname{Gr}(2,6)\times\operatorname{Gr}(3,6)\)}{Gr(2,6) x Gr(3,6)}}\label{sec:grass-six}

Write $\widehat{\operatorname{Gr}}(k,6)\) for the affine Pl\"ucker cone over $\operatorname{Gr}(k,6)\). We use its homogeneous coordinate ring, in which every Pl\"ucker coordinate has degree one. Write $p_I\) and $q_K\) for the minors on column sets $I,K\) of sizes two and three, with columns always ordered increasingly. Index colors by $\mathbb Z/6\mathbb Z\), with $6=0\). The frozen variable of color $i\) for $\operatorname{Gr}(k,6)\) is the \emph{cyclic interval minor} on $\{i+1,\ldots,i+k\}\). Write $x_i\) for $k=2\) and $z_i\) for $k=3\), so $x_0=p_{12}\) and $z_0=q_{123}\).

We use the \emph{rectangular seed}~\cite{Scott,FeiI}. Its upper cluster algebra with polynomial frozen variables is the homogeneous coordinate ring. Indeed, the affine cone is normal and the charts used in the proof of~\cite[Theorem~3]{Scott}, with only the mutable variables inverted, cover it outside a set of codimension at least two. A rectangle of width $1\le a\le6-k\) and height $1\le b\le k\) carries the minor on
\[ \{1,\ldots,k-b\}\cup\{k-b+a+1,\ldots,k+a\}. \]
The empty rectangle carries the minor on $\{1,\ldots,k\}\). The rectangles with $a<6-k\) and $b<k\) in the grid are mutable. Draw arrows one step east, south and northwest, and one arrow from the empty rectangle to $(1,1)\). Omit arrows between frozen vertices.

\subsubsection{Boundary colors and the five-color gluing}

In color $i\), the raising derivation replaces $i+1\) by $i\) in a minor containing $i+1\) and not $i\), and vanishes on the other minors. Lowering reverses this replacement. For $1\le i\le5\), this is the derivative at $t=0\) of adding $t\) times column $i\) to column $i+1\). For color $0\), add $(-1)^{k-1}t\) times column $6\) to column $1\). The sign compensates for reordering the columns. In the rectangular seed the frozen variable of color $1\) is a sink with one mutable neighbor. Its sink monomial is $p_{13}\) or $q_{134}\), respectively, and the indicated column operation fixes the other seed variables. Cyclic rotation gives the other sink charts. The source partner of color $i\) has color $i-k\), whose interval ends at $i\), so lowering acts nontrivially on its minor. Exactness follows from the boundary calculation for the rectangular seed~\cite[\S10.4, Proposition~10.9]{FeiI}. The two boundary diagrams have type $A_5^{(1)}\). The mutable types are $A_3\) and $D_4\), so both factors admit reddening~\cite{Scott,KellerGreen}.

We match equal colors. Rotating or reflecting one six-cycle composes the
matching with a diagram automorphism. Every proper subset of the six
colors has finite Cartan type. Up to rotation, the maximal choice is
$J=\{1,\ldots,5\}\), with color $0\) left unglued. The resulting seed has
twelve mutable and seven frozen vertices. Figure~\ref{fig:grass-six-mutable}
shows how leaving color $0\) unglued changes the arrows. Let $f_i\) be the right frozen vertices after amalgamation and $p_0\) the surviving left vertex carrying $p_{12}\). The factor partner permutations are $i\mapsto i-2\) and $i\mapsto i-3\), so Theorem~\ref{thm:recognition} gives the pairs
\[
\begin{array}{c|ccccc}
\text{raising vertex}&f_1&f_2&f_3&f_4&f_5\\
\text{source partner}&f_2&p_0&f_4&f_5&f_0
\end{array}
\]
Thus $f_0\) supplies lowering for color $5\). As a raising vertex, $f_0\) has no exact partner because its neighbors $1,5\) are selected (Proposition~\ref{prop:right-boundary-cartan}). For a regular tropical point $g\) with $\Phi_J(g)=(u,v)\), formulas~\eqref{eq:min-order} and~\eqref{eq:marked-tensor-orders} give
\[ \nu^J_{f_{i-3}}(g)=\min\{\nu_i^1(u),\nu_{i-3}^2(v)\}\quad(i\in J),\qquad \nu^J_{p_0}(g)=\nu_0^1(u),\qquad \nu^J_{f_3}(g)=\nu_3^2(v). \]

A right seed minor $q_K\) has lower string length one in color $j\) precisely when $j\in K\) and $j+1\notin K\). Hence its variable in the amalgamation is $Y_K=q_K\prod_{j\in J:\,j\in K,\,j+1\notin K}x_j\) in factor coordinates. For example, at color $1\) the left mutable minors in the rectangular chart are $p_{13},p_{14},p_{15}\) and the right ones are $q_{124},q_{125},q_{134},q_{145}\). The exchange at $s_1\) is
\[ x_1 x'_1=p_{13}Y_{234}+Y_{134},\qquad Y_{234}=x_4q_{234},\qquad Y_{134}=x_1x_4q_{134}. \]
Rotating the two factor charts gives paired sink charts for the other colors, with the product defining $Y_K\) still taken over the fixed set $J\).

This example illustrates the case $\sigma_2(J)\ne J\) of Proposition~\ref{thm:finite-gluing-reddening}. Take $d=3\), so $\sigma_2(d)=0\) lies outside $J\). The lowest minor $z_3=q_{456}\) has all selected lower lengths zero. Thus $Y_{456}\) represents $1\otimes g(z_3)\). The maximal raises
\[ 3,2,1,\ 4,3,2,\ 5,4,3 \]
replace $4,5,6\) successively by $1,2,3\) and give the highest minor $z_0=q_{123}\) on the right. The left entry stays the unit. Thus the raised monomial has degree $e_{f_0}-e_{s_3}\) in the paired chart, even though $0\) is unselected.

Write $\Sigma^J\) for this five-color amalgamation.

\begin{proposition}\label{prop:grass-classical}
The algebraic tensor factorization map gives a bidegree-preserving isomorphism
\[ P_J:\mathbb C[\widehat{\operatorname{Gr}}(2,6)]\otimes \mathbb C[\widehat{\operatorname{Gr}}(3,6)] \xrightarrow{\sim}\mathcal U(\Sigma^J). \]
The coupled theta basis is perfect for the selected $A_5\)-colors and has the leading tensor prescribed by $\Phi_J\).
\end{proposition}

\begin{proof}
For each mutable row $(a,b)\) of the exchange matrix, choose the column $(a+1,b+1)\) immediately southeast. The corresponding matrix entry is a unit, and all other neighboring rectangles have smaller coordinate sum than this one. Ordering by $a+b\) therefore gives a triangular minor of determinant $\pm1\).

Thus the regular theta functions span both factor upper cluster algebras by~\cite[Proposition~1.3]{FeiTheta}. Each raising derivation preserves Pl\"ucker degree, so the raising shifts have degree zero for the two separate gradings. Theorem~\ref{thm:partial-affine-tensor} gives the bigraded isomorphism and carries the tensor product of the middle algebras onto the glued middle algebra. The basis assertions follow from Theorem~\ref{thm:filtered-rsk} and Proposition~\ref{prop:coupled-perfect}.
\end{proof}

Every proper subset of the six colors has finite Cartan type, so the same comparison applies. The selected colors act by intrinsic boundary derivations and the other colors by transport of the diagonal action.

\subsubsection{Pl\"ucker coordinates and highest vectors}

Represent points of the two affine cones by matrices with columns $u_j\in\mathbb C^2\) and $w_j\in\mathbb C^3\), respectively. Write $[i,j]=\det(u_i,u_j)\) and extend the lists by $u_7=-u_1\) and $w_7=0\). Then $[j+1,j+2]=x_j\) for $1\le j\le5\). Where these minors are nonzero, define $\beta_j=[j,j+2]/x_j\) and $\gamma_j=[j,j+1]/x_j\). We will use the columns
\[ w'_j=w_j-\beta_j w_{j+1}+\gamma_j w_{j+2}\quad(1\le j\le5),\qquad w'_6=w_6. \]
After the torus identification~\eqref{eq:shear}, $P_J^{-1}\) fixes the left minors and replaces the columns $w_j\) by $w'_j\) in the right minors.

To verify the substitution, let $D_i\) be the diagonal raising derivation obtained by adding column $i\) to column $i+1\) infinitesimally. Each entry of $x_jw'_j\) is a determinant on columns $j,j+1,j+2\), formed from the two left rows and one right row. For $j=i\), its derivative vanishes and $D_i x_i=\beta_i x_i\), so $D_iw'_i=-\beta_i w'_i\). For $j=i+1\le5\), differentiation replaces the first column of the determinant by column $i\). The identity $u_i-\beta_i u_{i+1}+\gamma_i u_{i+2}=0\) then gives $D_iw'_{i+1}=w'_i+\beta_i w'_{i+1}\). For $i=5\), the latter formula follows from $w_5=w'_5+\beta_5 w'_6\). For $j=i-1\), the derivatives of the numerator and denominator both
vanish because the differentiated determinant has a repeated column.
The remaining columns outside $j\in\{i,i+1\}\) are unchanged.
These identities give the intertwining equations of
Proposition~\ref{prop:classical-joined-action}. The column substitution belongs
to the selected negative unipotent subgroup over the left field. Uniqueness in
Lemma~\ref{lem:finite-gauge-matrix} therefore identifies it with $P_J^{-1}\).

In factor coordinates, the variable at $f_0\) is $Y_{123}=p_{45}q_{123}\). To compute its inverse image, stack the two left rows above the three right rows and take the determinant on the first five columns. For $j=1,2,3\), in that order, subtract $\beta_j\) times column $j+1\) and add $\gamma_j\) times column $j+2\) to column $j\). The first two entries in each modified column vanish. Expansion in the first two rows gives
\[ P_J^{-1}(Y_{123})=p_{45}\det(w'_1,w'_2,w'_3)=\sum_{1\le a<b\le5}(-1)^{a+b+3}p_{ab}\,q_{\{1,\ldots,5\}\setminus\{a,b\}}. \]
The determinant is a polynomial in the Pl\"ucker coordinates, so this inverse image is regular along all five left divisors $x_i=0\), $i\in J\). The term $p_{45}\otimes q_{123}\) has coefficient one. Every other triple comes from $123\) by increasing at least one index, so its right weight is strictly lower. This is the coupled highest vector with leading tensor $p_{45}\otimes q_{123}\) from Theorem~\ref{thm:filtered-rsk} and Corollary~\ref{cor:coupled-highest}.

In Pl\"ucker bidegree $(1,1)\), the classical finite-type tensor product is $\bigwedge^2\mathbb C^6\otimes\bigwedge^3\mathbb C^6\). A highest element of the tensor product crystal must have right factor $q_{123}\). Its only nonzero lower string length in the selected colors is one in color $3\). By Corollary~\ref{tensor:highest-weight-fiber}, a left minor $p_I\) can therefore be raised only in color $3\). Equivalently, $i+1\in I\) implies $i\in I\) for $i=1,2,4,5\). Thus $I\) consists of initial segments of $\{1,2,3\}\) and $\{4,5,6\}\) with total size two. This gives $p_{12},p_{14},p_{45}\). The highest weights are therefore $\omega_2+\omega_3,\omega_1+\omega_4,\omega_5\), each with multiplicity one, where $\omega_i\) denotes the $i\)-th fundamental weight of $\mathfrak{sl}_6\). The Weyl dimension formula gives dimensions $210,84,6\), respectively, with sum $\binom62\binom63=300\).

The three coupled highest vectors in this bidegree are
\[
\begin{aligned}
 &p_{12}\otimes q_{123},\\
 &p_{14}\otimes q_{123}-p_{13}\otimes q_{124}
                          +p_{12}\otimes q_{134},\\
 &\sum_{1\le a<b\le5}(-1)^{a+b+3}
        p_{ab}\otimes q_{\{1,\ldots,5\}\setminus\{a,b\}}.
\end{aligned}
\]
Each is killed by the five diagonal raising derivations. In the middle vector, the first two terms cancel in color $3\), and the last two in color $2\). In the last vector, the derivative in color $i\) cancels in pairs indexed by the two ways of distributing $i,i+1\) between the left and right minors. The leading tensors are, respectively, $p_{12}\otimes q_{123}\), $p_{14}\otimes q_{123}\), and $p_{45}\otimes q_{123}\). Since the corresponding highest lines have multiplicity one, the leading-term normalization in Theorem~\ref{thm:filtered-rsk} identifies these vectors with the coupled theta functions.

\subsubsection{Gluing all six colors}\label{sec:grass-six-full}

We now exhibit a cluster variable representing $1\otimes g(z_5)\), where $z_5=q_{126}\). We apply Lemma~\ref{lem:symmetric-join} to the two rectangular seeds. We first determine the entries $K_{ij}\) between frozen vertices in each factor. In cyclic order starting at $i=0\), the six values of $2K_{i,i+1}\) are
\[
\begin{array}{c|rrrrrr}
 k=2&-1&1&1&1&-1&1\\
 k=3&-1&1&1&-1&-1&1
\end{array}
\]
Skew-symmetry gives the reverse entries. All other entries vanish. To compute these values, note that on the mutable vertices $g(M_i)\) is the negative of the exchange vector at the frozen vertex $i\). Its leading Laurent monomial has nonnegative frozen exponents because $M_i\) is regular. The $i\)-th entry is zero in a sink chart for $i\) and remains zero by~\eqref{eq:tropical}, since $g(M_i)_u=-b_{iu}\) has the same weak sign as $b_{ui}\) at any mutable vertex $u\). For $j\ne i\), the proof of Lemma~\ref{lem:transport} gives $g(M_i)_j+g(M_j)_i=-c_{ij}\). Thus only the two neighbors of $i\) can contribute. The content of a minor records its column multiplicities. The two neighboring intervals have distinct indicator vectors of the same nonzero coordinate sum, so their contents are linearly independent. Subtracting the known mutable contribution from the content of the raised interval determines both frozen entries. The exchange matrix entries from $s_i\) to $s_{i+1}\) are consequently $(-1,1,1,0,-1,1)\).

Figure~\ref{fig:grass-six-mutable} shows the full ice quiver. The left vertices $1,2,3\) are ordered by increasing rectangle width. The right rectangles $(1,1),(1,2),(2,1),(2,2)\) are numbered $10,11,12,13\), respectively. To obtain the right chart used in the amalgamation, mutate at $13,10,11,12,13\) and interchange the vertex labels $10\) and $13\). By~\eqref{eq:tropical} this takes the four negative mutable coordinate vectors to the four positive ones in the original order, giving $t_2\rightsquigarrow v_2\) as in Lemma~\ref{lem:symmetric-join}. The arrows incident to $f_0,\ldots,f_5\) follow from the exchange rows in this right chart and the right coordinates $e_{f_{i-3}}-g(N_i)\) of the rows at $s_i\) in~\eqref{eq:attachment}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[crystal quiver,x=1.08cm,y=.91cm]
  \node[q left] (g1) at (-3.68,2.44) {$1\)};
  \node[q left] (g2) at (0,3.06) {$2\)};
  \node[q left] (g3) at (3.68,2.44) {$3\)};
  \foreach \v/\x/\y in {4/-5.33/1.04,5/-3.15/.64,6/-1.10/.14,
                        7/1.10/.14,8/3.15/.64,9/5.33/1.04}
    \node[q seam] (g\v) at (\x,\y) {$\v\)};
  \node[q right] (g13) at (0,-1.39) {$13\)};
  \node[q right] (g11) at (-2.36,-1.64) {$11\)};
  \node[q right] (g12) at (2.36,-1.64) {$12\)};
  \node[q right] (g10) at (0,-3.48) {$10\)};
  \foreach \i/\x/\y in {0/-4.64/-1.92,1/2.10/-2.91,2/5.04/-1.92,
                         3/0/-.44,4/-3.38/-.44,5/-.67/-2.51}
    \node[q right frozen] (f\i) at (\x,\y) {$f_{\i}\)};
  \foreach \u/\v in {1/5,6/1,3/9,3/7,8/3,4/1,5/6,6/7}
    \draw[q left edge] (g\u) -- (g\v);
  \draw[q left edge] (g1) .. controls (-2.50,2.85) and (-1.28,3.06) .. (g2);
  \draw[q left edge] (g2) .. controls (1.28,3.06) and (2.50,2.85) .. (g3);
  \draw[q left edge] (g2) .. controls (-.51,2.24) and (-.95,1.24) .. (g6);
  \draw[q left edge] (g7) .. controls (.95,1.24) and (.51,2.24) .. (g2);
  \draw[q left edge] (g5) .. controls (-3.91,.68) and (-4.63,.81) .. (g4);
  \draw[q left edge] (g9) .. controls (4.63,.81) and (3.91,.68) .. (g8);
  \draw[q left edge] (g9) .. controls (4.55,5.05) and (-4.55,5.05) .. (g4);
  \foreach \u/\v in {13/6,6/11,8/12}
    \draw[q joint edge] (g\u) -- (g\v);
  \draw[q joint edge] (g11) .. controls (-2.51,-.89) and (-2.83,-.14) .. (g5);
  \draw[q joint edge] (g12) .. controls (3.52,-1.06) and (4.49,-.13) .. (g9);
  \draw[q joint edge] (g13) .. controls (1.16,-1.04) and (2.29,-.43) .. (g8);
  \draw[q joint edge] (g7) .. controls (.93,-.40) and (.46,-1.02) .. (g13);
  \draw[q joint edge] (g4) .. controls (-4.60,-1.44) and (-2.92,-2.94) .. (g10);
  \foreach \u/\v in {g10/g12,g11/g13,g12/g13,g13/g10,f4/g11,g12/f1,f2/g12,g13/f3}
    \draw[q right edge] (\u) -- (\v);
  \draw[q right edge] (g10) .. controls (-1.69,-2.78) and (-2.12,-2.34) .. (g11);
  \draw[q right edge] (g10) .. controls (-1.45,-3.53) and (-3.22,-2.99) .. (f0);
  \draw[q right edge] (f1) .. controls (1.56,-3.20) and (1.41,-3.39) .. (g10);
  \draw[q right edge] (f5) .. controls (-.65,-2.84) and (-.35,-2.94) .. (g10);
  \draw[q right edge] (g11) .. controls (-1.87,-1.83) and (-1.39,-2.10) .. (f5);
  \foreach \u/\v in {f0/g4,g5/f4,f3/g7,g9/f2}
    \draw[q boundary edge] (\u) -- (\v);
\end{tikzpicture}
\caption{The ice quiver obtained by gluing all six Grassmannian colors. The newly mutable vertices $4,\ldots,9\) have colors $0,\ldots,5\). For the five-color gluing, replace $4\) by the left frozen vertex $p_0\) and keep only $p_0\to1\) at that vertex.}
\label{fig:grass-six-mutable}
\end{figure}

Let $\ell=\Phi^{-1}(0,g(z_5))\). Since $s_2\) is vertex $6\) and $\sigma_2(2)=5\), the coordinates of $\ell\) in the chart of Figure~\ref{fig:grass-six-mutable} are $e_{f_5}-e_6\). Apply the mutation word $8,5,6,1,11,13,7,5,2,3,6\). By~\eqref{eq:tropical} the coordinates change only at steps $3,7,8,11\), taking the successive values
\[ e_{f_5}+e_6-e_5-e_7,\qquad e_{f_5}+e_7-e_5,\qquad e_5+e_7-e_6,\qquad e_6. \]
Thus the variable $v\) at vertex $6\) in the final chart has $g(v)=\ell\) and represents $1\otimes g(z_5)\). This verifies the monomial hypothesis of Proposition~\ref{prop:aff-red} with $D=\{2\}\) and no maximal raises. The five remaining colors have finite type. The partner permutation of the full gluing is $i\mapsto(i-2)-3=i+1\) modulo six.

Finally we compute the rank. For $k=2,3\) give a minor on a column set $L\) the content $\sum_{\ell\in L} e_\ell\in\mathbb Z^6\). Content is homogeneous for every exchange, and the contents of all $k\)-subsets span $\mathbb Q^6\) over $\mathbb Q\), since their differences span the hyperplane of coordinate sum zero. Every such minor occurs in a seed~\cite{Scott}. The grading space over $\mathbb Q\) has dimension six by the triangular minor in the proof of Proposition~\ref{prop:grass-classical}, so content identifies the rationalized exchange grading group with $\mathbb Q^6\).

For $1\le i\le5\) let $\alpha_i=e_i-e_{i+1}\) and set $\alpha_0=e_6-e_1\). By Proposition~\ref{prop:grading}, the new rows have classes $(-\alpha_i,\alpha_i)\) modulo the original mutable rows. Their only relation up to scalar is the sum over the six colors, corresponding to the affine null vector. Formula~\eqref{eq:joined-exchange-rank} gives exchange rank $7+6-1=12\) for thirteen mutable vertices. For the five-color gluing the five classes are independent, giving full row rank twelve. Theorem~\ref{th:freeze} applies to both gluings.

\subsubsection{The six-color substitution}

Write $I=\mathbb Z/6\mathbb Z\), $A_1=\mathbb C[\widehat{\operatorname{Gr}}(2,6)]\) and $A_2=\mathbb C[\widehat{\operatorname{Gr}}(3,6)]\). Although the new rows satisfy a positive relation modulo the original rows, we will prove $A_I=\mathcal N_I\). We extend the column substitution to all six colors and compute the image of $v\).

Replace the convention $w_7=0\) by periodicity. Extend the two lists by $u_{j+6}=-u_j\) and $w_{j+6}=w_j\). Write $R_I=A_1[x_i^{-1}:i\in I]\otimes A_2\). For every $j\) modulo six use
\[ w'_j=w_j-\beta_j w_{j+1}+\gamma_j w_{j+2},\qquad \beta_j=\frac{[j,j+2]}{[j+1,j+2]},\qquad \gamma_j=\frac{[j,j+1]}{[j+1,j+2]}. \]
Let $\Theta\) fix the left minors and substitute $w'_j\) for $w_j\) in the right minors. Let $B_0\) be the $6\times6\) matrix of this change on the transpose of each row of the right matrix. We claim that $\det B_0=4\). Indeed
$T_j=\left(\begin{smallmatrix}\beta_j&-\gamma_j\\1&0\end{smallmatrix}\right)\)
takes the pair $(u_{j+1},u_{j+2})\), stacked as rows, to $(u_j,u_{j+1})\). Hence $T_1\cdots T_6=-I_2\) by antiperiodicity and independence of consecutive columns. The cyclic system with rows
$(a_j,b_j)^{\mathsf T}-T_j(a_{j+1},b_{j+1})^{\mathsf T}\)
has determinant $\det(I_2-T_1\cdots T_6)=4\) by successive elimination. Eliminating the $b_j\) first leaves $B_0\), proving the claim. By Cauchy--Binet the substitution is an automorphism of $R_I\).

On the representing matrices the determinant calculation of the five-color case now gives
\[ D_iw'_i=-\beta_i w'_i,\qquad D_iw'_{i+1}=w'_i+\beta_i w'_{i+1},\qquad D_iw'_j=0\quad(j\ne i,i+1). \]
At color zero the infinitesimal additions are $-u_6\) to $u_1\) and $w_6\) to $w_1\), as required. Thus $\Theta Z_i=D_i\Theta\) for all $i\), where $Z_i\) is intrinsic and $D_i\) diagonal. The diagonal pole calculation in the proof of Theorem~\ref{thm:partial-affine-tensor} uses only the individual sink charts and local nilpotence on the tensor product. It gives $\Theta(\mathcal N_I)=A_1\otimes A_2\).

By polynomial freezing $\Theta(A_I)\) contains $A_1\otimes1\). We claim that
\[ \Theta(v)=4(1\otimes q_{126}). \]
Indeed the shear gives $v\) bidegree $(0,1)\) and total content $e_1+e_2+e_6\). The substitution preserves both, since $\beta_j,\gamma_j\) have contents $e_j-e_{j+1},e_j-e_{j+2}\). As $\Theta(v)\in A_1\otimes A_2\), it equals $c(1\otimes q_{126})\) for some scalar $c\).

In the chart of Figure~\ref{fig:grass-six-mutable}, $Y_{126}=x_2q_{126}\) is the variable at $f_5\). Thus $q_{126}=Y_{126}/x_2\) has exponent vector $e_{f_5}-e_6\), and the initial term of the principal lift of $v\) contributes one to its coefficient. No other term has this exponent. Indeed the eleven mutations avoid vertex $4\), so its auxiliary variable never occurs, and the remaining twelve exchange rows are independent by the five-color rank calculation. On the other hand, in $c\Theta^{-1}(q_{126})\) only $q_{126}\) has this right content, since the left coefficients have right content zero. Its coefficient is
\[ c\det (B_0^{-1})_{126,126} =c\,\det (B_0)_{345,345}/\det B_0=c/4 \]
by the complementary minor identity, since the indicated submatrix of $B_0\) is unitriangular. Hence $c=4\).

The image $\Theta(A_I)\) is stable under the diagonal raises by the intertwining equations. On the pure right minors these act on the right alone and generate $\mathfrak{sl}_6\), since brackets along the cycle give all off-diagonal matrix units. Irreducibility now gives all right minors from $q_{126}\). Thus $\Theta(A_I)=A_1\otimes A_2=\Theta(\mathcal N_I)\). By Corollary~\ref{cor:boundary-primality} all six newly mutable variables are prime in $A_I\).

\appendix

\section{A classical criterion for integrable extensions}\label{app:classical-extension}

The following criterion constructs the lowering operators needed for the coefficient extensions in Sections~\ref{sec:classical-tensor} and~\ref{sec:finiteness}. It allows infinite-dimensional weight spaces.

\begin{lemma}\label{lem:classical-extension-criterion}
Work over a field of characteristic zero. Let $C=(c_{ij})_{i,j\in I}\) be a symmetrizable generalized Cartan matrix. Write $\alpha_j=(c_{ij})_{i\in I}\) in simple coroot coordinates and let $M=\bigoplus_{\lambda\in\mathbb Z^I} M_\lambda\) be a graded vector space. Suppose the locally nilpotent operators $E_i\) have degrees $\alpha_i\) and satisfy the positive Serre relations. Write $h_i\)
for the corresponding coroot operators and
$M_{i,m}=\bigoplus_{\lambda:\lambda_i=m}M_\lambda\).
The derived Kac--Moody algebra $\mathfrak g'(C)\) acts integrably on $M\) with these raising and
coroot operators if and only if
\[ E_i^r:M_{i,-r}\longrightarrow M_{i,r} \quad\text{is an isomorphism for every }i\text{ and }r\geq1. \]
The extension is unique. Every weight-preserving map commuting with
the raising operators between two such modules also commutes with
their lowering operators.
\end{lemma}
\begin{proof}
Necessity follows on each finite-dimensional $\mathfrak{sl}_2\)-string.
For sufficiency, we first fix one color, omit its index, and consider
the operators $E,h\), with $[h,E]=2E\).
For $r>0\), injectivity of $E^r\) on $M_{-r}\) rules out a nonzero
highest vector of weight $-r\).

For $\ell\ge0\) let $H_\ell=\ker E\cap M_\ell\). For each $u\in H_\ell\) there is a unique $v_u\in M_{-\ell}\) with $E^\ell v_u=u\). We claim that the strings $v_u,Ev_u,\ldots,E^\ell v_u\), for $u\) in a basis of each $H_\ell\), form a basis of $M\).

Indeed, for nonzero $w\in M_m\) take $N\) maximal with $E^Nw\ne0\) and set $\ell=m+2N\). If $m<0\), injectivity of $E^{-m}\) gives $N\ge -m\), so in all cases $\ell\ge N\). We have $u=E^Nw\in H_\ell\), and $w-E^{\ell-N}v_u\) is killed by $E^N\). Induction on $N\) proves spanning, since $u\mapsto v_u\) is linear. In a finite relation of fixed weight, apply the largest power of $E\) that is nonzero on any term. The surviving terms are distinct highest basis vectors, so their coefficients vanish. Repetition proves independence.

Define $Fv_u=0\) and $F(E^jv_u)=j(\ell-j+1)E^{j-1}v_u$ for $1\le j\le\ell$.
This gives the rank-one relations and a locally nilpotent $F\). In any integrable extension the lowest vector mapping to $u\) under $E^\ell\) must be $v_u\), so the formula on its string forces uniqueness. A weight-preserving map commuting with $E\) commutes with the inverses of the indicated powers of $E\), hence also with $F\).

Apply this construction to every color. Since $E_i^r\) is homogeneous for the full weight grading, its inverse between the indicated spaces has the opposite degree. The formula on strings gives $F_i\) degree $-\alpha_i\).
Fix $i\ne j\) and a finite-dimensional submodule $V\) for the $\mathfrak{sl}_2\) of color $i\). By local finiteness we can choose another such submodule $W\) containing $E_j(V)+F_j(V)\). In $\operatorname{Hom}(V,W)\), the restriction of $E_j\) has weight $c_{ij}\le0\) and is killed by $(\operatorname{ad}E_i)^{1-c_{ij}}\) by the positive Serre relation. A vector of weight $-a\) killed by $E^{a+1}\) in a finite-dimensional $\mathfrak{sl}_2\)-module is lowest. Thus $[F_i,E_j]=0\) on $V\), hence on $M\). Interchanging $i,j\) gives $[E_i,F_j]=0\). Now $F_j|_V\) is highest of weight $-c_{ij}\), which gives $(\operatorname{ad}F_i)^{1-c_{ij}}F_j=0\). This proves all the Chevalley--Serre relations. Integrability, uniqueness and functoriality follow from the rank-one construction.
\end{proof}

\section{Leading terms and uniqueness in finite type}

\subsection{The induced valuation}

Assume that $C_J\) has finite type. We refine the right-weight filtration to a monomial valuation. Fix paired charts with exponent lattices $M_1,M_2\) for the factors. Choose an integral linear functional $h\) on right weights with $h(\alpha_j)>0\) for $j\in J\). Order $M_1\oplus M_2\) first by increasing $-h(\wt_J^2)\) and then by any translation-invariant total lattice order. Order the glued exponent lattice by transporting this order through $\Phi_J\). For a nonzero Laurent polynomial, let $\nu_\otimes,\nu_J\) denote its least exponent in the respective orders and $\operatorname{lc}_\otimes,\operatorname{lc}_J\) its coefficient at that exponent. These functions extend to nonzero rational functions by subtracting exponents and dividing coefficients.

\begin{corollary}\label{cor:filtered-rsk-valuation}
For every nonzero $f\) in the factor product field,
\[ \nu_J(P_J f)=\Phi_J^{-1}\bigl(\nu_\otimes(f)\bigr),\qquad \operatorname{lc}_J(P_J f)=\operatorname{lc}_\otimes(f). \]
Suppose also that each factor chart admits a linear functional strictly positive on every vector $-B^a_{k,*}\), for $k\in U_a\). The order can then be refined at each fixed value of $h\) so that the least exponent of each regular theta function $\vartheta_g\) is the coordinate vector of $g\) in the chosen chart, with coefficient one. With this order,
\[ \operatorname{gr}_{\nu_J}\operatorname{Mid}_J \ \simeq\ \Bbbk[\Th(\Sigma_1)]\otimes\Bbbk[\Th(\Sigma_2)], \]
where the two semigroups use addition of exponents in the chosen charts. This is a finitely generated normal affine semigroup algebra. Under the same positivity hypothesis, all three regular middle algebras equal their upper cluster algebras.
\end{corollary}

\begin{proof}
The substitution fixes the left variables and sends each right variable to itself plus terms of strictly lower right weight by Theorem~\ref{thm:filtered-rsk}. Those terms have larger value, so each chart variable satisfies the two formulas. Multiplicativity extends them to Laurent monomials. Distinct monomials have distinct values because $\Phi_J\) is unimodular. Taking finite sums and then quotients proves the field assertion.

Among exponents with the same value of $h\), order first by the sum of the two strictly positive functionals and then lexicographically. In a factor theta expansion each nonconstant term of the principal polynomial shifts the initial exponent by a nonempty sum of negative exchange rows. These shifts have weight zero and strictly positive value under the corresponding functional. Thus the initial exponent is least and has coefficient one. The leading-term formula in Theorem~\ref{thm:filtered-rsk} gives the same assertion in the glued chart.

In any finite theta expansion the least of these distinct exponents is the value of the sum. Each nonzero graded component for the valuation is one-dimensional, and multiplication adds exponents and multiplies leading coefficients. The shear identifies the value semigroup with $\Th(\Sigma_1)\times\Th(\Sigma_2)\). Each factor consists of the lattice points of a rational polyhedral cone~\cite[Corollary~3.2]{FeiTheta}, and so does their product. Thus the semigroup is saturated and finitely generated by Gordan's lemma. Finally, strict positivity gives $\operatorname{Mid}_a=A_a\) for each factor~\cite[Proposition~1.3]{FeiTheta}. Theorem~\ref{thm:partial-affine-tensor} then gives $\operatorname{Mid}_J=A_J\).
\end{proof}

\subsection{Uniqueness of the filtered substitution}

In the field coordinates of the shear, write $K=\Frac A_1\) and let $K A_J\) be the algebra generated by $K\) and $A_J\). By~\eqref{eq:upper-localization} it equals $K\otimes A_2\). Let $H_J=2\rho^\vee\) be the sum of the positive coroots of $\g_J\), so $\alpha_i(H_J)=2\) for $i\in J\). An element of right weight $\mu\) has \emph{right $H_J\)-degree} $\mu(H_J)\), and $K\) has degree zero. In a paired chart the leading component of a nonzero Laurent polynomial is its component of greatest right $H_J\)-degree. Multiplicativity extends this definition to rational functions by taking quotients. Both $P_J\) and $P_J^{-1}\) preserve the leading component, since their nonconstant terms lower the right weight.

Fix a right chart and let $V\subseteq\operatorname{Mid}_2\) be the $\mathfrak g_J\)-submodule generated by its variables. It is finite-dimensional by integrability in finite type. Write $V^{\mathfrak n^-}\) for the simultaneous kernel of the simple lowering operators on $V\).

\begin{proposition}\label{prop:filtered-rsk-uniqueness}
Let $\Theta\) be a $K\)-field embedding of the product field into itself satisfying $Z_i\Theta=\Theta D_i\) for $i\in J\). Suppose it preserves the leading right $H_J\)-component of every variable in the chosen right chart. Then $\Theta=P_J\) if and only if $\Theta(V^{\mathfrak n^-})\subseteq K A_J\).

Equality also holds if there is a family of right charts whose rings $L\), with only mutable variables inverted, have intersection $A_2\), and $\Theta(y)\in K\otimes L\) for every variable $y\) of every chart in that family.
\end{proposition}

\begin{proof}
The substitution $P_J\) preserves $K\otimes A_2\), so it satisfies the condition on $V^{\mathfrak n^-}\). Conversely, set $F=P_J^{-1}\Theta\). It fixes $K\), commutes with the $D_i\) and preserves the leading components of the right chart variables. The leading terms of distinct Laurent monomials in these variables are linearly independent over $K\). Hence $F\) preserves the leading component of every Laurent polynomial and therefore of every rational function.

For an indeterminate $z\), let $\sigma_z\) multiply homogeneous elements of right degree $n\) by $z^n\), and extend $F\) by fixing $z\). The leading-component condition gives $F_z=\sigma_z^{-1}F\sigma_z\) regular at $z=0\), with value the identity. Suppose $F\ne\mathrm{id}\). Among the chosen chart variables $y\) moved by $F\), let $d>0\) be the least order at zero of $F_z(y)-y\). Every nonzero denominator has nonzero image at $z=0\), so expansion of rational functions gives
$F_z=\mathrm{id}+z^d\partial+O(z^{d+1})$
on the whole field. Comparing products shows that $\partial\) is a nonzero $K\)-derivation. The identity $\sigma_t^{-1}F_z\sigma_t=F_{zt}\) gives $\partial\) degree $-d\).

Since $F\) commutes with $D_i\), the map $F_z\) commutes with $\sigma_z^{-1}D_i\sigma_z=D_i^{(1)}+z^{-2}D_i^{(2)}\). Comparing coefficients of $z^{d-2}\) gives $[\partial,D_i^{(2)}]=0\). We show that either hypothesis in the proposition forces $\partial(V)\subseteq K\otimes A_2\).

Suppose first that $\Theta(V^{\mathfrak n^-})\subseteq K A_J\). Since $P_J^{-1}\) preserves $K A_J\), we have $F(V^{\mathfrak n^-})\subseteq K\otimes A_2\). The right raising operators generate $V\) from $V^{\mathfrak n^-}\), and on $V\) they agree with the diagonal raising derivations. These commute with $F\) and preserve $K\otimes A_2\), giving $F(V)\subseteq K\otimes A_2\). For homogeneous $b\in V\), $\partial b\) is the component of $F(b)\) of degree $\deg_{H_J}b-d\), as required.

Alternatively, assume the chart condition. Each chart ring $L\) is graded by right $H_J\)-degree because its variables are homogeneous. For a variable $y\) of this chart, $\Theta(y)\in K\otimes L\) by hypothesis and $P_J(y)\in K\otimes L\) because the right group action preserves $K\otimes A_2\). Since $\Theta=P_JF\), we have
\[ \sigma_z^{-1}(\Theta-P_J)\sigma_z =(\sigma_z^{-1}P_J\sigma_z)(F_z-\mathrm{id}). \]
The coefficient of $z^d\) in $\sigma_z^{-1}(\Theta-P_J)\sigma_z(y)\) is $\partial y\), since $\sigma_z^{-1}P_J\sigma_z\) has constant term the identity. This gives $\partial y\) as the component of $\Theta(y)-P_J(y)\) of degree $\deg_{H_J}y-d\), so $\partial y\in K\otimes L\). The Leibniz rule, with $\partial(y^{-1})=-y^{-2}\partial y\) for mutable variables, gives $\partial(K\otimes L)\subseteq K\otimes L\). Expanding in a $\Bbbk\)-basis of $K\) shows that these scalar extensions intersect in $K\otimes A_2\). Hence the chart condition also gives $\partial(V)\subseteq K\otimes A_2\).

The action on the right factor is locally finite, so $K\otimes A_2\) contains a finite-dimensional $\mathfrak g_J\)-submodule $W\) over $K\) containing $\partial(V)\). Extend $\partial|_V\) $K\)-linearly to an element of $\operatorname{Hom}_K(K\otimes V,W)\). The simple raising operators annihilate this element under the Hom action, and its $H_J\)-degree is $-d\). The common kernel of the simple raising operators has dominant weights, which are nonnegative on $H_J\). Thus $\partial|_V=0\), contrary to the choice of $d\).
\end{proof}

\section*{Declaration of generative AI and AI-assisted technologies}
The author used ChatGPT 6.0 pro to explore proof arguments and revise the exposition. The author takes full
responsibility for the mathematical content.

\end{document}